\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem,tikz,array}
\usepackage{titlesec}
\titlespacing*{\section}{0pt}{2ex plus .5ex minus .2ex}{.8ex}
\titlespacing*{\subsection}{0pt}{1.6ex plus .4ex minus .2ex}{.5ex}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usetikzlibrary{positioning,arrows.meta}
\setlist{itemsep=1.5pt,topsep=4pt}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}\newtheorem{prop}[thm]{Proposition}\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newcommand{\R}{\mathbb R}\newcommand{\E}{\mathbb E}\newcommand{\one}{\mathbf 1}
\newcommand{\tr}{\operatorname{Tr}}\newcommand{\diag}{\operatorname{diag}}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}\newcommand{\op}{\mathrm{op}}\newcommand{\F}{\mathrm F}
\newcommand{\OPT}{\operatorname{OPT}}
\newcommand{\smalltitle}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\renewenvironment{abstract}{\begin{list}{}{\setlength{\leftmargin}{.05\textwidth}\setlength{\rightmargin}{.05\textwidth}}\item[]\begin{center}\textbf{Abstract}\end{center}\ignorespaces}{\end{list}}
\title{Degree-Four Certification for Random Subspaces\\and Spectral Objectives}
\author{Hossein Esfandiari\\Google Research\\\texttt{esfandiari@google.com}
	\and
	Mohammad Hajiaghayi\\Google Research \& University of Maryland, College Park\\\texttt{hajiagha@umd.edu}}\date{}
\newcommand{\G}{\mathcal G}\newcommand{\He}{\operatorname{He}}
\newcommand{\dd}{\mathrm d}\newcommand{\opnorm}[1]{\norm{#1}_{\op}}
\begin{document}
	
	\maketitle
\begin{abstract}
How large must a random subspace be before degree-four sum of squares fails to certify that it is far from the Boolean cube? Write $n$ for the ambient dimension and $p$ for the dimension of a uniform random subspace. The true maximum squared projection of a normalized sign vector tends to $2/\pi$ for $p=o(n)$. We locate the transition for degree four at $n^{1/3}$ up to logarithmic factors. Below it the relaxation certifies at most $(3+\sqrt3)/6+o(1)$. Above it the value approaches one even with every affine-square multiplier on the objective. Between the cube-root and square-root scales the expected-objective loss is $\sqrt{n/p^3}$ up to logarithmic factors. In this range with logarithmic separation from both endpoints, the best loss with multipliers in our specified family of residual moments is $(n/p^3)^{1/3}$ up to logarithms. This remains true when mixing with an arbitrary degree-four Boolean pseudoexpectation of at most half the final weight.

We then study spectral objectives by charging both the depth of a spectral prefix and the loss outside it. For depths proportional to the relative rank raised to a fixed power $\gamma$ between zero and one, the expected-objective loss is $n^{-\gamma/(\gamma+3/2)}$ below exponent one half and $n^{-\gamma/2}$ at and above it, up to logarithms. In the latter regime the multiplier formulation has the same rate. We give a criterion that also handles profiles crossing the square-root growth rate. The spectral results hold simultaneously for ordered depths chosen after seeing the frame, under Haar measure and after fixed Gaussian smoothing with bounded low-degree advantage.

\end{abstract}
\section{Introduction}
A random subspace of a high-dimensional Euclidean space usually contains no Boolean vector. Exact noncontainment, however, is weaker than a quantitative statement that every Boolean vector lies a substantial distance from the subspace. This distinction matters for semidefinite relaxations: a relaxation may satisfy all low-degree consequences of the Boolean equations while placing nearly all its second moment inside the subspace. The central question is therefore how the quality of a low-degree distance certificate changes with the subspace dimension.

Degree-four sum of squares is a natural setting for this question. It strengthens the basic semidefinite relaxation by enforcing consistency among fourth moments, while retaining a polynomial-size moment matrix. A second-moment matrix can be approximately supported on a random subspace after diagonal normalization. Fourth moments must also satisfy identities obtained by rearranging four commuting variables. These identities impose constraints that are invisible to the ordinary spectral bound.

\paragraph{The projector problem.} We identify a transition in that certification power. For ambient dimension $n$ and subspace dimension $p$, the transition occurs at the cube-root scale, with logarithmic uncertainty in its location. Below that scale, degree four certifies a fixed positive separation from the Boolean cube. Above it, degree-four pseudoexpectations place almost all their second moment inside the subspace. We prove the latter assertion both for the usual expected-objective relaxation and for the stronger formulation imposing the objective inequality after multiplication by the square of every affine linear form. The distinction between these formulations is essential to the quantitative analysis.

The actual optimum behaves differently. In every sublinear-dimensional regime it converges to $2/\pi$. Thus a near-unit relaxation value above the transition is an integrality gap of fixed size, rather than evidence of genuine nearby Boolean vectors. Between the cube-root and square-root dimensions, we determine the expected-objective loss up to logarithmic factors. Its dimension dependence identifies the scale that a feasible moment construction must attain, instead of merely identifying one regime where certification fails.

The proof decomposes the third tensor power of a spherical vector into a linear component and a component with zero traces. Below the transition, sufficiently many independent samples make the empirical covariance on the component with zero traces close to its population value. The Boolean identities then yield incompatible estimates for one fourth-order correlation when the relaxed projection is too large. Above the transition, we use the same structure constructively: a residual outside the subspace permits the Boolean equations to hold, while two compatible Gram matrices ensure positivity of the fourth moments. This explains the cube-root scale within a concrete random-geometric problem.

The closest earlier distance result is the degree-four construction of Mohanty, Raghavendra, and Xu~\cite[Theorem~1.6]{mrx}, which attains a near-unit projection value for dimensions above the ambient dimension to the power $0.99$. Our analysis reaches the cube-root scale and supplies a converse below it. This comparison fixes the sum-of-squares degree and the projection objective. Higher-degree results for exact Boolean containment~\cite{gj} address a stronger feasibility requirement in a different dimension regime. Section~\ref{sec:related} places these results, and the nearby random-geometry questions, in a common notation.

\paragraph{From projectors to spectral objectives.}
View the complementary projector as a two-level cost: the selected subspace has depth zero and every orthogonal direction has depth one. For a general ordered list of spectral depths, truncation at a prefix replaces the first part of the list by its largest depth and the rest by the maximum depth. A projector construction then pays the prefix depth plus the cost of its residual moments. The converse must remember where those moments can go. It compares the depth of each later block with the square root of its dimension. We prove matching expected-objective rates for power laws and for ordered profiles with controlled growth on either side of the square-root law. A general converse retains the depths of all later blocks, rather than replacing them by one exponent. The proof uses a second exchange of fourth-moment indices to control interactions between spectral scales. Exact support near square-root dimension supplies the matching multiplier-constrained construction in the faster-growth regime.

The unresolved questions remain quantitative: the critical cube-root window, the optimal low-dimensional constant, and the localized loss for slower spectral profiles. The obstruction in Proposition~\ref{prop:mix} explains one difficulty. A small admixture of independent signs costs little in expectation, yet a multiplier in the residual space detects a loss bounded away from zero. Proposition~\ref{prop:positive-repair} goes further. Within the stated family of moments, no positive correction of at most half the final weight improves the multiplier construction by more than logarithmic factors. The proof estimates the total negative trace left after removing both Gram terms. For spectral profiles, Corollary~\ref{sp:crossing} shows that the minimum depth divided by square-root rank on a tail can be decisive even when the profile has no single growth exponent. Its angular comparison and exact-support inputs are proved in the appendices.

\section{Model and main results}\label{c:main}
Throughout, $n$ is the ambient dimension and $p$ is an integer between one and $n$. Limits are taken as $n$ tends to infinity, with $p$ allowed to depend on $n$. A statement holds with high probability if its probability tends to one. Vector norms are Euclidean, tensor inner products are Frobenius inner products, and matrix norms are operator norms. The identity matrix is $I$, with its dimension determined by its space. The symbol $\preceq$ denotes positive-semidefinite order, so its comparison means that the matrix difference is positive semidefinite. The indicator of an event is $\one$. Positive absolute constants denoted by $c,C$, including subscripted variants, may change between estimates; fixed named exponents retain their assigned values. Row indices range over the ambient coordinates unless a different range is specified. Vanishing errors in the arguments below are uniform over feasible pseudoexpectations on the stated random event.

For nonnegative quantities, the notation $\lesssim_{\log}$ denotes an upper bound up to an absolute fixed power of $\log n$, and $\asymp_{\log}$ denotes this comparison in both directions. These conventions suppress only logarithmic factors.

Let $P$ be the orthogonal projector onto a Haar-uniform $p$-dimensional subspace of $\R^n$. Let $x$ be the column vector of formal real indeterminates $x_1,\ldots,x_n$. A degree-four Boolean pseudoexpectation is a real linear functional $\ell$ on polynomials in these variables of total degree at most four satisfying the following conditions. In this definition, $q$ and $r$ denote real polynomials and $i$ denotes an ambient coordinate:
\[
 \ell(1)=1,\qquad \ell(q^2)\ge0\quad(\deg q\le2),\qquad
 \ell((x_i^2-1)r)=0\quad(\deg r\le2).
\]
These conditions impose normalization, positivity on squares through degree four, and the Boolean equations with every multiplier of degree at most two.

Define $B_4(P)$ as the maximum of $\ell(x^\top Px/n)$ over these functionals. Define $B_4^{\rm loc}(P)$ as the supremum of real numbers $b$ for which one such functional also satisfies
\[
 \ell((x^\top Px/n-b)q^2)\ge0\qquad(\deg q\le1).
\]
Thus the objective inequality holds after multiplication by the square of every affine linear form. Both formulations bound the true maximum normalized squared projection of a Boolean vector. Evaluation at a single Boolean vector is an admissible functional, including for every affine linear multiplier. Conversely, positivity of a pseudoexpectation is required only for the indicated low-degree squares; no probability measure representing all its moments is assumed. They obey
\[
 B_4^{\rm loc}(P)\le B_4(P)\le1.
\]
The first inequality follows by taking the constant multiplier in the objective constraint with multipliers. The second follows because the quadratic form of $I-P$ is a sum of squares of linear forms and Boolean normalization fixes the total squared length at $n$. Both optima are attained. Indeed the moment matrix on monomials of degree at most two has unit diagonal by the Boolean equations. Positivity bounds all its entries in absolute value by one. The moment conditions are closed, so the feasible moment set is compact. The multiplier constraints are closed jointly in the moments and the threshold, which can be restricted to the interval between the extreme eigenvalues by the same sum-of-squares comparison. This also proves attainment for the symmetric objectives used below.

\begin{thm}[Transition at dimension $n^{1/3}$]\label{c:threshold}
There is an absolute constant $C$ such that the following statements hold with probability tending to one.
\begin{align*}
 p\le n^{1/3}/(\log n)^C\quad &\Longrightarrow\quad
       B_4(P)\le (3+\sqrt3)/6+o(1),\\
 p\ge n^{1/3}(\log n)^C\quad &\Longrightarrow\quad
       B_4^{\rm loc}(P)\ge 1-o(1).
\end{align*}
The first dimension inequality specifies the low-dimensional range; its value bound is the certificate in Section~\ref{sec:certificate}. The second dimension inequality specifies the high-dimensional range; its value bound follows from the moment construction and estimate with multipliers in Sections~\ref{c:construct}--\ref{sec:localizing}.
More precisely, there is an absolute logarithmic exponent $C'$, smaller than $C$, such that for $n^{1/3}(\log n)^C\le p\le\sqrt n$, whose lower endpoint gives vanishing residual and whose upper endpoint is the construction range, the loss in the second line can be taken to be at most $(\log n)^{C'} n^{1/3}/p$ as ensured by the parameter choice in the construction. In contrast, the true maximum over signs is $2/\pi+o(1)$ whenever $p=o(n)$, the sublinear-dimensional hypothesis of Proposition~\ref{prop:true}.
\end{thm}

Theorem~\ref{c:sep} determines the expected-objective loss in the intermediate regime. Certifying a fixed positive distance and certifying exact noncontainment are different tasks; the theorem concerns the former. The construction with multipliers retains every affine linear multiplier; testing only the constant multiplier would establish a weaker statement. The constant in the upper certificate is not claimed to be optimal.

\begin{prop}[Scope of the positive-correction obstruction]\label{c:positive-main}
Fix the exponents of Section~\ref{sec:parameters}, and suppose $n^{1/3}(\log n)^{C_*}\le p\le\sqrt n/(\log n)^{C_*}$, the logarithmically separated dimension range used in Theorem~\ref{c:sep}. Write $\rho_0=\sqrt{n/p^3}$ for the fluctuation scale. Let $\mathcal L$ be the specified uncorrected degree-four linear functional of Section~\ref{c:construct}, with parameters
\[
 (\log n)^J\rho_0\le\delta\le\tfrac12,\qquad M=(\log n)^{J_1}/\delta.
\]
The inequalities prescribe its residual scale, and the equality fixes its fourth-moment coefficient. For every normalized degree-four Boolean pseudoexpectation $\nu$ and every mixing weight $\lambda$ between zero and one, define
\[
 \ell=(\mathcal L+\lambda\nu)/(1+\lambda).
\]
This equality normalizes the positive correction. Let $b$ be a nonnegative loss. In the Haar subspace model, with high probability simultaneously for every such choice, feasibility with affine-square multipliers at threshold $1-b$ implies
\[
 b\gtrsim_{\log}\max\{\delta,\rho_0/\sqrt\delta\}\ge\rho_0^{2/3}.
\]
The first comparison is proved in Proposition~\ref{prop:positive-repair}; the second separates residual scales above and below the intersection of the two terms. The multiplier construction attains this rate up to logarithmic factors at $\delta=(\log n)^J\rho_0^{2/3}$, the residual scale selected in Section~\ref{sec:localizing}.
\end{prop}
The statement is optimality within this specified family of moments and positive corrections. It does not assert optimality over every feasible degree-four functional. Its uniformity over the correction is essential: changing the distribution of the added moments does not improve the rate of this repair method.

\paragraph{Spectral objectives.}
For a real symmetric matrix $A$, define $B_4(A)$ and $B_4^{\rm loc}(A)$ by replacing $P$ with $A$ in the two objective formulations above. Let $U$ be a Haar orthogonal matrix with columns $u_j$. Fix a real exponent $\gamma$ strictly between zero and one and define
\[
 A_\gamma=-\sum_{j=1}^n(j/n)^\gamma u_ju_j^\top.
\]
The columns of the frame occur in increasing order of depth. Define the exponent
\[
 \nu(\gamma)=\begin{cases}
 \gamma/(\gamma+3/2),&0<\gamma\le1/2,\\
 \gamma/2,&1/2\le\gamma<1.
 \end{cases}
\]
The equality defines the loss exponent. The first branch applies to exponents up to one half, and the second to exponents from one half to one. Both formulas agree at the common endpoint. Theorem~\ref{c:profilethm} proves
\[
 -B_4(A_\gamma)\asymp_{\log}n^{-\nu(\gamma)}.
\]
The comparison balances eigenspace depth with the residual construction below exponent one half, and uses exact support at square-root dimension at and above it. The converse controls interactions between different spectral scales by two exchanges of fourth-moment indices. At and above one half the same rate holds with every affine linear objective multiplier. Below one half the localized upper and lower rates remain different.

Theorem~\ref{sp:generaltheorem} extends this analysis to every ordered depth profile, uniformly over profiles chosen after the frame is observed. Corollaries~\ref{sp:crossing} and~\ref{sp:regularcor} give matching bounds for profiles that may change their growth rate and for profiles with controlled growth, respectively. The same conclusions hold for the specified smoothed eigenframe model; Section~\ref{sp:examples} gives a concrete non-Gaussian input with a complete moment-discrepancy calculation.

\paragraph{General profiles and the proof inputs.}
For ordered nonnegative depths $g$, Section~\ref{sp:general} defines three deterministic quantities: $\mathcal D_n(g)$ optimizes the two-block lower bound over prefix dimensions; $\mathcal U_n(g)$ minimizes the sum of prefix depth and expected residual cost, also permitting exact support; and $\mathcal U_n^{\rm loc}(g)$ uses the corresponding cost with affine-square multipliers. Theorem~\ref{sp:generaltheorem} places the expected loss between the first two quantities up to logarithmic factors and bounds the multiplier loss by the third. The crossing-profile corollary retains the minimum depth divided by square-root rank over an entire tail, so it applies beyond profiles described by a single power.

The two-index-exchange estimate and its extension down to the cubic-separator dimension condition are proved in Section~\ref{sp:frame} and its subsequent technical argument. The appended angular comparison and exact-support construction supply the other two inputs and retain their companion attribution. The exact-support theorem gives all row equations with quadratic multipliers and a nonnegative polynomial failure test. In the smoothed model these conclusions require the stated fixed smoothing correlation, bounded low-degree advantage, and input degree at least the integer part of the squared logarithm of the dimension; they do not assert universality for arbitrary entry distributions.

\section{Related work and distinctions between the models}\label{sec:related}
\paragraph{Boolean quadratic optimization.}
The relaxation of Goemans and Williamson~\cite{gw} replaces products of signs by inner products of unit vectors. Degree four adds consistent moments of four signs. These additional entries must satisfy both positivity and the identities obtained by permuting their indices. The lifting theorem of Mohanty, Raghavendra, and Xu~\cite[Theorem~1.2]{mrx} constructs degree-four moments from degree-two solutions. Their random-subspace application concerns the same normalized projector objective used here, but its near-unit guarantee applies in a substantially larger dimension regime. The proof in this paper instead uses the dimension of the symmetric cubic tensor space to identify the transition and the residual needed for fourth-moment positivity.

\paragraph{Exact support and growing degree.}
Ghosh, Jeronimo, Jones, Potechin, and Rajendran~\cite[Theorems~1.4 and~1.5]{gj} study planted affine planes and Boolean vectors in random subspaces. In our notation, for every fixed positive $\epsilon$, their random-subspace result applies when $p\ge n^{2/3+\epsilon}$, the dimension hypothesis of their theorem, and supplies value exactly one at a sum-of-squares degree that grows as a positive power of $n$. Their Gaussian affine-plane formulation imposes exact quadratic row equations. Our fixed-degree result permits a residual outside the subspace and quantifies its size. Exact support immediately gives value one with all affine linear multipliers, whereas a near-unit expected objective alone need not give the corresponding multiplier inequalities. This is why we distinguish $B_4$ from $B_4^{\rm loc}$. The accompanying manuscript~\cite[Degree-four planted affine planes]{companion} supplies exact degree-four support near square-root dimension; Section~\ref{c:profile} states the precise consequence used here.

\paragraph{Random spin-glass objectives.}
Mohanty, Raghavendra, and Xu~\cite{mrx}, and independently Kunisky and Bandeira~\cite[Corollary~2.2]{kb}, show that degree four asymptotically attains the spectral bound for the Sherrington--Kirkpatrick objective. A random projector isolates the eigenspace part of that phenomenon. For a general matrix, one must also pay for how far the chosen eigenvalues lie below the spectral edge. Our spectral comparison makes these two contributions explicit: the depth of the selected eigenspace and the moment mass outside it. A degree-four construction for a projector therefore does not by itself determine a rate for every spectral profile. The additional estimate needed for a matching spectral converse is stated separately.

\paragraph{Fourth moments on random subspaces.}
Barak, Brand\~ao, Harrow, Kelner, Steurer, and Zhou~\cite[Theorem~7.1]{bbhksz} analyze the degree-four tensor relaxation of the $2$-to-$4$ norm of random operators. Their near-exact regime corresponds to subspace dimension negligible compared with the square root of the ambient dimension. That problem bounds the fourth moment of every vector in a subspace; our problem maximizes a quadratic projection over Boolean vectors. The different feasible sets and objectives matter. In particular, fourth-moment concentration at the square-root scale does not contradict the cube-root transition here: our certificate also uses a cubic covariance and the Boolean relations linking the original variables to their projected component. Guruswami, Hsieh, and Raghavendra~\cite[Theorems~1 and~3.3]{ghr} obtain subexponential-time certificates beyond square-root dimension for the lower bound on the $\ell_1$ norm relative to the Euclidean norm, uniformly over a random subspace. Their dimension--runtime tradeoff concerns a different norm inequality and uses a growing matrix construction. It is compatible with the obstruction for the fixed degree-four Boolean projector relaxation studied here.

\paragraph{Ellipsoid fitting and second moments.}
There is a useful comparison with fitting an ellipsoid through Gaussian points. Such a fit specifies a positive semidefinite matrix whose quadratic evaluation is one on every sampled row. In the affine-plane formulation, this is precisely the second-moment part of the feasibility conditions. It does not specify consistent fourth moments. Bandeira, Maillard, Mendelson, and Paquette~\cite[Theorem~1.2]{bmmp} prove exact fitting for a sufficiently small constant times the squared dimension. Bandeira and Maillard~\cite[Theorems~1.3 and~1.4]{bm} identify the one-quarter transition for approximate fitting under fixed upper and lower bounds on the fitted matrix eigenvalues in the existence result, and a fixed upper bound in the obstruction. Recent work determines the exact-fitting threshold as well. De la Cerda, Potechin, Tulsiani, and Xu~\cite[Theorems~1.1 and~1.2]{cptx} establish the Gaussian threshold at one quarter of the squared dimension, up to a vanishing relative error. Koehler and Sohn~\cite[Theorem~1.2 and Corollary~1.3]{ks} prove a sharp exact-fitting threshold for independent centered, variance-one subgaussian coordinates with a common fourth moment greater than one; their Gaussian specialization gives the same one-quarter threshold. Misiakiewicz and Wen~\cite[Theorems~1.2 and~1.3]{mw2026} also prove the sharp Gaussian feasibility threshold and existence of well-conditioned fits below it. These results determine the quadratic scale and its leading constant for the weaker second-moment problem. They do not supply consistent fourth moments satisfying all the Boolean identities and positivity conditions required here. The additional construction is essential to the degree-four conclusion.

\paragraph{Random matrix estimates.}
The proof combines matrix concentration with the combinatorics of tensor contractions. Mohanty, Raghavendra, and Xu~\cite[Section~3]{mrx} analyze graphical matrices by methods beyond the direct trace-moment expansion. Ghosh et al.~\cite[Section~2.4]{gj} use weighted vertex separators to express norm bounds when the index sets have different sizes. Rajendran and Tulsiani~\cite[Sections~3 and~4]{rt} develop a recursive approach to polynomial random matrices using matrix Efron--Stein inequalities. We use the same separation of probabilistic and combinatorial tasks: Gaussian series estimates control each decoupled factor, while a small collection of explicit index graphs determines the dimension dependence. We give those graphs and their separator calculations in Section~\ref{c:tensors}; the foundational matrix inequalities are those in Tropp~\cite{tropp}.

\section{Our Approach and Techniques}
A degree-four pseudoexpectation defines a positive semidefinite bilinear form on polynomials of degree at most two. Different factorizations of one fourth-degree monomial therefore yield different matrix representations of the same scalar. The proof exploits this freedom while keeping every estimate within the seminorm of that bilinear form.

\subsection{The geometric representation}
Generate the subspace as the column span of a Gaussian $n$-by-$p$ matrix $G$ with independent standard Gaussian entries. Normalize its rows to unit vectors $v_i$, and let $V$ be the resulting row matrix. Concentration of the row lengths controls the change of the projection. This removes radial fluctuations from the tensor calculations and makes the population moments explicit.

Represent the subspace component by a formal vector $s$ of dimension $p$. The third tensor power of each $v_i$ has a trace component, determined by $v_i$, and a component with zero traces, denoted by $H_i$. The covariance of the latter has order $p^{-3}$. Thus the behavior of an empirical average of $n$ rows changes when the ambient sample size is comparable with the dimension of cubic tensors. This is the source of the cube-root threshold.

\subsection{The certificate}
Below the transition, the empirical cubic and quadratic covariance operators concentrate around their population values. Let $u$ denote the pseudoexpectation of the normalized squared length of the subspace component, and let $w$ denote its fourth moment. Positivity bounds the fourth moment below by the square of the second moment. The Boolean equations supply additional relations between the component and the original variables.

A fourth-order scalar correlation admits two estimates. One applies Cauchy--Schwarz to centered quadratic polynomials. The other uses the trace decomposition of the cubic tensor. Before a further Cauchy--Schwarz application, we exchange two commuting indices so that the empirical cubic covariance controls the required flattening. Combining the estimates gives the constant in Theorem~\ref{c:threshold}. Every feasible pseudoexpectation is controlled on the same random event, which is what makes the argument a certificate.

\subsection{The construction}
Above the transition, we define moments jointly for a spherical formal vector and a residual vector. The residual has a small second moment. Its mixed cubic moments cancel the cubic obstruction after trace removal. The Boolean equations determine every moment with a repeated residual index. Fourth moments with four distinct residual indices are chosen symmetrically to produce two positive Gram matrices after different contractions.

After eliminating the quadratic block orthogonal to the identity, one Gram term absorbs the correction to the residual-pair block. The other controls its coupling to the mixed block. Figure~\ref{fig:blocks} displays this decomposition. The same fourth moments must satisfy both requirements, which explains why compatibility of the two Gram representations matters. Random tensor contraction estimates control the remaining terms.

\begin{figure}[t]
\centering
\begin{tikzpicture}[>=Latex,box/.style={draw,rounded corners=2pt,text width=4.3cm,align=center,inner sep=7pt}]
\node[box] (q) at (0,0) {Quadratics orthogonal\\to the squared norm};
\node[box] (m) at (-2.8,-1.8) {Mixed monomials};
\node[box] (r) at (2.8,-1.8) {Residual pairs};
\draw[->] (q)--node[left,font=\small,xshift=-9pt]{block elimination}(m);
\draw[->] (q)--node[right,font=\small,xshift=9pt]{block elimination}(r);
\draw[<->] (m)--(r);
\node[align=center,text width=8cm] at (0,-3.0) {Two Gram representations control the pair block and its coupling to mixed monomials.};
\end{tikzpicture}
\caption{The even part of the degree-four moment matrix after the constant coordinate is removed. One Gram matrix compensates the first block elimination; the other controls the off-diagonal coupling. The boxes denote polynomial spaces, not independent random vectors.}
\label{fig:blocks}
\end{figure}

For the stronger formulation, moment positivity is insufficient: we separately bound the residual after multiplication by the square of every affine linear form. This establishes the objective constraint with multipliers. For the expected-objective formulation, adding a small multiple of the uniform Boolean moment functional repairs the remaining negative part. That cheaper correction permits a smaller residual and gives the sharper rate.

\subsection{The matching obstruction}
For an arbitrary feasible pseudoexpectation, split the independent rows into two groups. In each group the Boolean equations recover the same quadratic tensor with zero trace from the residual, forcing a large correlation between the two recovered tensors. An index exchange represents that correlation using a crossed random matrix. Its operator norm bounds the residual correlation from above and forces the expected loss stated in Theorem~\ref{c:sep}. This mechanism is specific to the random-subspace geometry and degree-four identities; it is not a general principle for unrelated approximation models.

\subsection{How the spectrum changes the loss}
For a projector, all directions outside the chosen subspace have the same cost. A general spectral objective assigns different costs to different directions. Truncating to an initial eigenspace limits the depth paid by the principal component but changes the residual needed to satisfy the Boolean equations. The construction chooses the best dimension for this tradeoff. For a slowly growing power law, the contributions balance strictly between cube-root and square-root dimensions. For faster growth, exact support near square-root dimension is better than residual mass at large depths.

The converse must retain the residual's location. We expand it in geometrically increasing Gaussian blocks adapted to the frame. The objective bounds each coefficient second moment by the reciprocal of its depth. The first exchange of commuting indices turns the correlation forced by Booleanity into a crossed random matrix. The second exchange uses fourth-moment symmetry to control this matrix after partial transpose. Its dependence on each block width is a one-quarter power. The obstruction therefore depends on the smallest ratio of depth to square-root rank in the remaining spectrum.

If depths grow more slowly than the square-root law, that minimum is controlled by the deepest ranks and the converse balances the same costs as the construction. If they grow at least as fast, it is controlled by the first retained rank and the square-root dimension governs the loss. For growth that crosses between these regimes the general bounds remain valid, without an assertion that they match.

One event controls all permitted prefix dimensions. The depths and the optimizing cutoff may therefore depend on the frame. For smoothing, we transfer this event through explicit nonnegative polynomial tests, rather than treating existence of a pseudoexpectation as a polynomial statistic. The appendices prove both ingredients beyond the residual construction: the angular comparison and the exact-support degree-four correction.

\section{The true optimum and monotonicity}\label{sec:true}
Let $G$ be an $n$-by-$p$ matrix with independent standard Gaussian entries, and let $P_G$ project onto its column span. In the maximization below, $x$ ranges over actual Boolean vectors, rather than formal indeterminates. Define the true Boolean optimum by
\[
 \OPT(P_G)=\max_{x\in\{-1,1\}^n}x^\top P_Gx/n.
\]
This equality defines the normalization used for the geometric comparison.
\begin{prop}\label{prop:true}
If $p/n$ tends to zero, then $\OPT(P_G)$ converges in probability to $2/\pi$.
\end{prop}
\begin{proof}
The dual description of Euclidean projection and maximization over the signs of the coordinates give
\[
 \sqrt{\OPT(P_G)}
 =\max_{a\in\R^p\setminus\{0\}}\frac{\|Ga\|_1}{\sqrt n\|Ga\|}
 =\max_{\|a\|=1}\frac{\|Ga\|_1/n}{\|Ga\|/\sqrt n}.
\]
The first equality maximizes the inner product of a sign vector with a unit vector in the column span; choosing each sign separately gives its $\ell_1$ norm. The second equality uses homogeneity to restrict the coefficient vector to the unit sphere; the equality in that constraint specifies this normalization.

The smallest and largest singular values of $G/\sqrt n$ converge to one when $p/n$ tends to zero. This follows from a fixed Euclidean net and chi-square concentration for the norm at each net point; extension from the net bounds the extremal singular values. Hence the denominator in the last ratio converges uniformly to one. We give the corresponding uniform argument for the numerator. Fix positive constants $\eta$ and $\tau$. A Euclidean $\eta$-net of the coefficient unit sphere has at most $(1+2/\eta)^p$ points. For each net point, the numerator has expectation $\sqrt{2/\pi}$ and Gaussian concentration with deviation scale $n^{-1/2}$. The union bound succeeds because the logarithm of the net size is a fixed multiple of $p$, while the deviation exponent is a positive fixed multiple of $n\tau^2$. Their ratio tends to zero under the dimension hypothesis.

On the event that the largest singular value of $G/\sqrt n$ is at most two, changing the coefficient vector by Euclidean distance at most $\eta$ changes the numerator by at most $2\eta$. This follows from the triangle inequality, the comparison between the $\ell_1$ and Euclidean norms in $\R^n$, and the operator norm bound. Thus the numerator converges uniformly to its expectation by first taking the large-$n$ limit and then taking $\eta$ and $\tau$ to zero. Substitution in the ratio and squaring prove the proposition.
\end{proof}

\begin{prop}[Monotonicity]\label{prop:monotone}
Both relaxations are nondecreasing under inclusion of subspaces.
\end{prop}
\begin{proof}
If one subspace contains another, the difference of their orthogonal projectors is positive semidefinite. Its quadratic form is a sum of squares of linear forms, so every feasible pseudoexpectation assigns it a nonnegative value. This proves monotonicity for the expected objective. Multiplying each linear square by an affine linear square still gives a square of a quadratic polynomial; positivity therefore gives the same conclusion for every permitted multiplier in the objective constraint with multipliers.
\end{proof}
We couple all dimensions by taking nested prefixes of the Gaussian columns. Consequently the low-dimensional theorem only needs to be proved at its largest stated dimension, and the high-dimensional theorem only needs to be proved up to the square-root dimension. Monotonicity then supplies the remaining dimensions.

\section{A certificate below the transition}\label{sec:certificate}
Define $v_i=G_{i,*}^\top/\|G_{i,*}\|$, the normalized Gaussian row, and let $V$ have rows $v_i^\top$. In the ranges used in the proof $p$ is at least a fixed positive power of $n$. The difference between the projections onto $G$ and $V$ is $O(\sqrt{\log n/p})$ in operator norm with high probability. Indeed the diagonal row rescaling from $G/\sqrt p$ to $V$ differs from the identity by this order, by chi-square tails and a union bound. For vectors in either subspace use the corresponding vector in the other to bound the distance, using also the inverse rescaling. This norm error changes each relaxed objective by at most the same order since $\sum_i x_i^2=n$, by summing the Boolean equations, holds even with quadratic multipliers.

For tensors, we use coordinate indices $a,b,c,d,e$ ranging over the $p$ subspace coordinates. The symbol $\delta_{ab}$ is the Kronecker delta. A tensor appearing as a matrix column is vectorized in the standard orthonormal coordinate basis; an outer product therefore denotes the associated linear operator on tensors. For a unit vector $v$ define the symmetric cubic tensor $H(v)$ by
\[
 H(v)_{abc}=v_av_bv_c-\frac{v_a\delta_{bc}+v_b\delta_{ac}+v_c\delta_{ab}}{p+2}.
\]
The defining equality subtracts the three trace components. It is the orthogonal projection of $v^{\otimes3}$ onto the symmetric tensors whose trace in any two indices is zero. Write $H_i=H(v_i)$, which defines the tensor at the sampled direction, and use the ordinary Frobenius inner product on tensors. With high probability, at the dimension $p=\lfloor n^{1/3}/(\log n)^C\rfloor$, chosen to be the upper endpoint of the low-dimensional regime with a large fixed $C$, the following empirical operators have their population values up to the indicated errors:
\begin{align}
 &\left\|\frac p n V^\top V-I\right\|=o(1),\qquad
 \left\|\frac1n\sum_i H_i H_i^\top\right\|\le(6+o(1))/p^3,\label{c:third}\\
 &\left\|\frac1n\sum_i (v_i^{\otimes2})(v_i^{\otimes2})^\top-
           \E (v_1^{\otimes2})(v_1^{\otimes2})^\top\right\|=o(1/p^2),\label{c:four}\\
 & \left\|\frac1n\sum_i H_i v_i^\top\right\|=o(1/p^2).\label{c:cross}
\end{align}
In displayed order, the first equality follows from concentration of the empirical second moment. The cubic bound follows from its population covariance on the tensors with zero traces and matrix Bernstein. The fourth-moment error follows by matrix Bernstein on the quadratic tensor outer products. The final mixed-moment error uses the vanishing cubic-linear population covariance and rectangular matrix Bernstein. The following calculation specifies their scales.

For every positive integer $j$, the even moments of a sphere vector are sums over pairings divided by $p(p+2)\cdots(p+2j-2)$ at degree $2j$, by separating the length of a standard Gaussian. Thus the covariance on cubic tensors with zero traces is $6/(p(p+2)(p+4))$ times the identity there, and the mixed population operator in \eqref{c:cross} vanishes. Matrix Bernstein \cite{tropp} gives \eqref{c:third} with summand norms at most one before averaging and variance at most the covariance norm per summand. For \eqref{c:four} the variance bound per summand is $O(1/p)$ because the trace direction has eigenvalue $1/p$. For \eqref{c:cross} both variance operators have norm $O(1/p)$. The resulting errors for the last two bounds are $O(\sqrt{\log n/(np)}+(\log n)/n)=o(1/p^2)$, by substituting the chosen dimension and taking $C$ sufficiently large.

For the rest of this section define the formal coefficient vector $s$, the row-evaluation vector $y$ with coordinates $y_i$, the normalized length $h$, its two moments $u,w$, and the cubic tensor $L$ by
\[
       s=(p/n)V^\top x,\quad y_i=v_i^\top s,\quad
       h=\|s\|^2/p,\quad u=\ell(h),\quad w=\ell(h^2),\qquad
       L=\frac1n\sum_i H_i x_i .
\]
The six equalities define the coefficient vector, its row evaluations, normalized squared length, its first and second pseudoexpectation moments, and the empirical cubic tensor, respectively. For an array $F$ of polynomials of degree at most two, its squared seminorm is $\ell\|F\|_{\F}^2$; positivity and Cauchy--Schwarz hold for this seminorm. All inequalities below are evaluated there. We have $w\ge u^2$ by Cauchy--Schwarz. Also $u=\ell(x^\top P x/n)+o(1)$ by the empirical second-moment estimate and projection comparison. Both $u$ and $w$ are bounded by absolute constants, by \eqref{c:third} and Boolean normalization. A quadratic inequality between positive semidefinite forms may be multiplied by a sum of squares of linear forms throughout.

The following identities hold up to vanishing errors uniformly in $\ell$:
\begin{align*}
   &n^{-1}\sum_i x_i y_i=h,\qquad
      n^{-1}\sum_i\ell(y_i^4)=3w+o(1),\\
   &n^{-1}\sum_i\ell(x_i^2 y_i^2)=u+o(1),\qquad
      n^{-1}\sum_i\ell(h y_i^2)=w+o(1).
\end{align*}
The first equality substitutes the definition of $s$. For the second equality, test \eqref{c:four} on $s^{\otimes2}$, using $\ell\|s\|^4=O(p^2)$, which follows from the bounded value of $w$, and the sphere moment formula. The third equality uses Boolean reduction and the empirical second-moment estimate. The fourth multiplies that estimate by $h$, a sum of squares of linear forms.

Cauchy--Schwarz applied to $x_i y_i-h$ and $y_i^2-h$ therefore gives
\begin{equation}\label{c:cu}
        \frac1n\sum_i\ell(x_i y_i^3)\le
                w+\sqrt{(u-w+o(1))(2w+o(1))}+o(1).
\end{equation}
The inequality applies Cauchy--Schwarz to the two centered quadratic arrays. Their averaged squared seminorms are $u-w+o(1)$ and $2w+o(1)$, respectively, by expansion and the preceding four identities.

On the other hand, the same expression equals $3p w/(p+2)+\ell\langle L,s^{\otimes3}\rangle$. We claim
\[
              \ell(\|L\|^2\|s\|^2)
                       \le (6(u-w)+o(1))/p^2 .
\]
Indeed substitute the algebraic decomposition $x=(x-y)+y$, obtained by adding and subtracting $y$, into $L$. The first map has squared norm at most $(6+o(1))/(np^3)$ by \eqref{c:third}. Also $n^{-1}\ell(\|x-y\|^2 h)=u-w+o(1)$ by the identities above. The contribution of $y$ to $L$ has norm bounded by $o(p^{-2})\|s\|$ as a linear map by \eqref{c:cross}. Apply the triangle inequality after tensoring both parts with $s$. This proves the claim.

For the contraction of one index it is essential to use commutativity. In the next display $j$ also indexes a subspace coordinate:
\[
 \sum_{b,c}\ell\left[\left(\sum_a L_{abc}s_a\right)^2\right]
 =\sum_{a,j,b,c}\ell\big((L_{abc}s_j)(L_{jbc}s_a)\big)
 \le \ell(\|L\|^2\|s\|^2).
\]
The equality expands the contracted tensor norm and commutes the polynomial factors. The inequality is Cauchy--Schwarz after exchanging $a,j$, which identifies the two squared norms.

Cauchy--Schwarz between the contracted quadratic tensor and $s\otimes s$ now gives
\[
       \frac1n\sum_i\ell(x_i y_i^3)
                \ge 3w-\sqrt{6w(u-w)+o(1)}-o(1).
\]
The inequality applies Cauchy--Schwarz to the contracted quadratic tensor and $s\otimes s$, using the preceding norm bound.

Take a convergent subsequence of the bounded pairs of moments and keep $u,w$ for their limits. The first centered squared seminorm gives $u-w\ge0$ by positivity. Combining the last bound with \eqref{c:cu} along the subsequence gives
\[
 2w\le(\sqrt6+\sqrt2)\sqrt{w(u-w)}.
\]
This subtracts the two bounds for the same scalar correlation. If the limiting $w$ vanishes, positivity forces $u$ to vanish. Otherwise square the relation and divide by the positive $w$ to obtain
\[
 4w\le(8+4\sqrt3)(u-w),\qquad
 w\le\frac{2+\sqrt3}{3+\sqrt3}u=\frac{3+\sqrt3}{6}u.
\]
The first inequality expands the squared constant after division. The second rearranges the first inequality, and the final equality rationalizes the constant. Positivity gives $w\ge u^2$ by Cauchy--Schwarz for $h$ and the constant polynomial. Division by a positive $u$ proves the stated bound, and zero $u$ already satisfies it. Since the estimates were uniform, the argument also applies to optimizers along any subsequence approaching the upper limit.

\paragraph{What determines this constant.}
The two scalar inequalities used at the last step cannot yield a smaller constant. Define the candidate values
\[
 u_*=(3+\sqrt3)/6,\qquad w_*=u_*^2.
\]
The first equality selects the certificate value, and the second saturates the scalar Cauchy--Schwarz constraint. Direct substitution gives
\[
 2w_*=(\sqrt6+\sqrt2)\sqrt{w_*(u_*-w_*)}.
\]
The equality follows by squaring both nonnegative sides and substituting the candidate values. Thus both scalar bounds are simultaneously saturated, while the preceding optimization already proves that no larger value is allowed. This establishes the exact limit of these two inequalities. It does not construct consistent degree-four Boolean moments with that value: the full tensor and moment-matrix constraints are stronger than their two scalar consequences. Determining the true low-dimensional relaxation constant therefore requires an additional argument in either direction.

\section{Random tensor estimates above the transition}\label{c:tensors}
Assume $p^2\le n\le p^3$: the first inequality restricts to dimensions at most the square root, and the second places the sample size below the cubic tensor dimension, with $p$ at least $n^{1/3}$ times a sufficiently large logarithmic power. Set $\rho_0=\sqrt{n/p^3}$, defining the fluctuation scale. Write $\lesssim_{\log}$ for an upper bound up to a fixed power of $\log n$. We record the estimates for the tensors with zero traces $H_i$ used in the construction. Define the contractions
\[
 A_{ij,ab}=\sum_{c,d} H_{i,acd}H_{j,bcd},\qquad
 T_{ij,abcd}=\sum_e H_{i,abe}H_{j,cde}.
\]
The first equality defines contraction over two shared coordinates; the second defines contraction over one shared coordinate. Thus $A_{ij}$ is a matrix and $T_{ij}$ is a fourth-order tensor. The norms in the following displays are ordinary operator norms, flattening all output indices together.

\begin{lem}\label{c:random}
With high probability all the following bounds hold.
\begin{enumerate}
\item The map with columns $H_j$ has norm $\lesssim_{\log}1$ by rectangular matrix concentration. Uniformly in $i$, each of the following three maps with columns indexed by rows other than $i$ has norm $\lesssim_{\log}\rho_0$ by conditional Bernstein and contraction of the fixed tensor:
\[
               H_j(v_i,\cdot,\cdot),\qquad A_{ij},\qquad T_{ij}.
\]
\item On pairs $(i,a)$ the matrix with entries $(A_{ij})_{ba}$ on distinct rows, and zero diagonal blocks, has norm $\lesssim_{\log}\rho_0$ by the two-row calculation in Appendix~\ref{app:tensor}.
\item Consider four distinct row indices $i,j,k,l$. Contract all indices of $H_i,H_j,H_k,H_l$ in pairs, each pair connecting one of $i,j$ to one of $k,l$. The resulting matrix on $(i,j)$ versus $(k,l)$, set to zero on all coincidences, has norm $\lesssim_{\log}\rho_0^2$ by the four-row calculation in Appendix~\ref{app:tensor}. This holds for any fixed such pairing.
\end{enumerate}
\end{lem}

\paragraph{Proof outline.}
For a fixed row, conditional matrix concentration gives the scale $\rho_0$ for one contraction. The difficulty is that the two remaining matrices group the same tensor indices differently. To preserve that grouping, separate the row labels by random coloring, replace the projected cubes by products of independent Gaussian vectors, and bound the resulting matrix moments. A separator between the two sets of free indices determines the dimension factor. The two-row calculation contributes one power of $\rho_0$ and the four-row calculation contributes two. Appendix~\ref{app:tensor} gives the full proof, including the effect of trace removal.

\paragraph{Operators and probability budget.}
Table~\ref{tab:tensor-operators} fixes the flattening used for every estimate in Lemma~\ref{c:random}. A row pair in its last line is ordered for the norm calculation; passing to unordered pairs later is a restriction with a bounded multiplicity. Every output tensor is measured in its Frobenius coordinate basis.
\begin{table}[t]
\centering
\begin{tabular}{>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.25\linewidth}>{\raggedright\arraybackslash}p{.11\linewidth}>{\raggedright\arraybackslash}p{.25\linewidth}}
\toprule
Operator & Rows and columns & Scale & Source of estimate\\
\midrule
Columns $H_j$ & Cubic coordinates; row label $j$ & $1$ & Rectangular Bernstein and cubic covariance\\
Columns $H_j(v_i,\cdot,\cdot)$ & Two coordinates; labels other than fixed $i$ & $\rho_0$ & Conditional Bernstein and a spherical inner-product tail\\
Columns $A_{ij}$ & Two coordinates; labels other than fixed $i$ & $\rho_0$ & One further contraction of the fixed-row estimate\\
Columns $T_{ij}$ & Four coordinates; labels other than fixed $i$ & $\rho_0$ & Tensor expansion and its trace corrections\\
Crossed contraction & $(i,a)$; $(j,b)$, diagonal row blocks zero & $\rho_0$ & Two-row network; separator cost $np$\\
Four-row contraction & $(i,j)$; $(k,l)$, all row labels distinct & $\rho_0^2$ & Four-row network; separator cost $n^2$\\
\bottomrule
\end{tabular}
\caption{Operator norms up to fixed logarithmic factors. The first index list specifies matrix rows and the second specifies columns. The contraction formulas are given in Section~\ref{c:tensors} and the norm estimates are proved in Appendix~\ref{app:tensor}.}
\label{tab:tensor-operators}
\end{table}

For any fixed positive failure exponent, the same proof gives simultaneous failure probability bounded by the corresponding inverse power of $n$, after increasing a fixed logarithmic factor. Use a sufficiently large fixed multiple of $\log n$ as the moment order, then Markov's inequality; union over the fixed contraction patterns and the at most polynomially many distinguished rows. Distinct-row contributions use independent row classes after coloring. Repeated-row contributions use the conditional fixed-row bounds and the explicit diagonal reductions. Trace projections are applied separately at each tensor position; the contraction and identity-insertion bounds proved above apply to every flattening in the table. For transfer to a smoothed frame, the even trace tests instead use order of size $\log n/\log\log n$, with a larger logarithmic threshold. Section~\ref{sp:general} explains the further polynomial union over prefix dimensions.

\section{Construction of the degree-four pseudoexpectation}\label{c:construct}
Let $s$ and $z$ be new formal vectors with $p$ and $n$ coordinates, respectively. Fix positive logarithmic exponents $J_1,J$, choosing $J_1$ first and $J$ sufficiently large afterward. Define $\delta=(\log n)^J\rho_0^{2/3}$, the residual second-moment parameter, with a sufficiently large fixed exponent $J$. Choose the power $C$ in Theorem~\ref{c:threshold} larger still, so $\delta=o(1)$ by substituting the lower bound on $p$ into its definition. Put
\[
       \alpha=\sqrt{1-\delta},\qquad t=p/(p+2),\qquad y_i=v_i^\top s,
                            \qquad x_i=\alpha y_i+z_i .
\]
The first equality defines the scale of the main component; the second is the spherical fourth-moment coefficient. The third defines each row evaluation, and the fourth adds its residual to define the Boolean coordinate. Here the formal vectors $s$ and $z$ are algebraically independent sets of indeterminates, rather than random vectors assumed to be probabilistically independent. We impose $\|s\|^2=p$, the sphere constraint, and $x_i^2=1$, the Boolean constraints, through degree four. All assertions about the sphere concern moments only.

Use a normalized real linear functional $\mathcal L$ on polynomials in $s,z$ of total degree at most four, set all odd moments to zero, and make the pure $s$ moments those of the uniform sphere of radius $\sqrt p$. In particular the covariance of $s$ is $I$ and the fourth tensor is $t$ times the sum of the three pairings. Set
\[
              \mathcal L(z_i s)=0,\qquad
              \mathcal L(z_i z_j)=\delta\,\one_{i=j},\qquad
              \mathcal L(z_i s^{\otimes3})=L_i:=-2\alpha H_i .
\]
Thus the residuals have diagonal covariance and are orthogonal to linear forms in $s$. Their correlations with cubics in $s$ are prescribed by the trace-free tensors $H_i$. For equally shaped tensors $R,S$, the notation $R:S$ is their ordinary Frobenius inner product and $\Pi_0$ the orthogonal projection of a symmetric matrix onto its part orthogonal to the identity. For distinct rows $i,j$ define
\begin{equation}\label{c:C}
  C_{ij}=\mathcal L(z_i z_j ss^\top)=
             \frac{4\alpha^2}{2t}\,\Pi_0(A_{ij}+A_{ji}).
\end{equation}
The first equality defines the mixed matrix, and the second specifies its value orthogonal to the identity by symmetrizing the two contractions. For all rows $i,j,k$, define $D_{ijk}=\mathcal L(z_i z_j z_k s)$, thereby naming the vector-valued moment. Repeated-index entries will be forced by Boolean reduction. For distinct indices prescribe
\begin{equation}\label{c:D}
     (D_{ijk})_b=\frac1{2t}\big[
       C_{ij}:L_k(b,\cdot,\cdot)+C_{ik}:L_j(b,\cdot,\cdot)
                                     +C_{jk}:L_i(b,\cdot,\cdot)\big].
\end{equation}
The equality specifies the distinct-index cubic residual moment: one summand cancels in the first block elimination, and the remaining two factor through the second Gram matrix. For all rows $i,j,k,l$, define $F_{ijkl}=\mathcal L(z_i z_j z_k z_l)$, thereby naming the fourth residual moment, including the repeated-index entries later forced by Boolean reduction. Specify distinct-index entries as follows. There are three perfect matchings of the four indices. For different matchings $e,f$, let $D(e,f)$ be the scalar obtained by taking one $H$ at each index, contracting two indices along each edge of $e$ and one along each edge of $f$. Symmetry of $H$ makes the slot choices immaterial. Define $M=(\log n)^{J_1}/\delta$, the positive fourth-moment coefficient, and set
\begin{equation}\label{c:F}
                  F_{ijkl}=M\sum_{e\ne f}D(e,f).
\end{equation}
The first equality specifies a fully symmetric fourth moment; the inequality in the summation index excludes equal perfect matchings. Choose $J_1$ sufficiently large for the logarithmic losses in Lemma~\ref{c:random}, and $J$ sufficiently large after $J_1$. The symbols $e$ and $f$ in this sum index matchings only; they are unrelated to coordinate indices. The sum has six terms. Its full symmetry is crucial.

Every repeated $z_i$ is handled by the rule
\begin{equation}\label{c:red}
                   z_i^2=1-\alpha^2 y_i^2-2\alpha y_i z_i .
\end{equation}
The equality is the Boolean equation after substituting the linear expression for $x_i$ and solving for the repeated residual square. It gives the specified second moment. The rule is unambiguous by monic polynomial division in each separate $z_i$ over the polynomial ring in $s$, and never increases degree. Thus all Boolean equalities hold. The sphere equality with arbitrary quadratic multipliers holds as well. For multilinear $z$ this follows from the sphere moments and the zero traces of $L_i,C_{ij}$, and the remaining cases reduce by \eqref{c:red}. In particular there is no independent choice of a fourth moment on coincident indices.

\smalltitle{Estimates for the forced entries.}
Define $N_{ij}=\mathcal L(z_i z_j ss^\top)$, collecting all mixed second-by-second moments. At distinct indices this is $C_{ij}$ by its earlier definition. The diagonal blocks are
\begin{equation}\label{c:N}
 N_{ii}=I-\alpha^2t(I+2v_i v_i^\top)-2\alpha L_i(v_i,\cdot,\cdot)
                =\delta I+2\alpha^2 t(v_i v_i^\top-I/p)
\end{equation}
The first equality applies Boolean reduction and the spherical fourth moment. The second substitutes the cubic tensor formula and collects the identity and rank-one terms. The correction is of zero trace; its difference from $2\alpha^2v_iv_i^\top$ has operator norm of order $1/p$. For distinct rows $i,j$ we have
\begin{equation}\label{c:repD}
 D_{iij}=-\alpha^2 L_j(v_i,v_i,\cdot)-2\alpha C_{ij}v_i .
\end{equation}
The equality follows by reducing the repeated square and using the vanishing mixed covariance. For every fixed $i$, the map with columns $D_{iij}$ over rows $j$ other than $i$ has norm $\lesssim_{\log}\rho_0$ by Lemma~\ref{c:random}. The map with columns $C_{ij}$ has the same bound by orthogonal projection.

For the fourth moments we claim the following operator bound with rows and columns indexed by rows other than $i$:
\begin{equation}\label{c:repF}
       \left\|(F_{iijk})_{j,k\ne i}-\delta^2 I\right\|
                                  \lesssim_{\log}\rho_0^2 .
\end{equation}
The restrictions $j,k\ne i$ exclude the fixed row from both index sets. The inequality is proved by separating the diagonal and off-diagonal entries of that matrix. For distinct $i,j,k$ use
\[
       F_{iijk}=-\alpha^2 v_i^\top C_{jk}v_i-2\alpha v_i^\top D_{ijk}.
\]
The equality applies Boolean reduction to the repeated index. The first matrix across $j,k$ is bounded, up to constants, by the Gram norm of the columns $H_j(v_i,\cdot,\cdot)$ plus $1/p$ times that of the columns $H_j$. Indeed \eqref{c:C} subtracts the trace, with $\tr A_{jk}=H_j:H_k$ using the tensor inner product. Both terms are $\lesssim_{\log}\rho_0^2$ by the fixed-row and full-column estimates of Lemma~\ref{c:random}, followed by squaring the column-map norms. Dropping a diagonal costs at most a factor two in operator norm. For the part of $D_{ijk}$ involving $C_{jk}$, the contraction with $L_i(v_i,\cdot,\cdot)$ gives a constant multiple of the same matrix since $C_{jk}$ has zero trace. Each other part is a product of the two maps with columns $C_{ij}$ and $L_k(v_i,\cdot,\cdot)$, or its transpose, again of norm $\lesssim_{\log}\rho_0^2$ by multiplying those two fixed-row norm bounds.

For the diagonal use
\[
           F_{iijj}=\delta-\alpha^2 v_i^\top N_{jj} v_i-2\alpha v_i^\top D_{ijj}.
\]
The equality again reduces the repeated square, this time retaining the diagonal contribution from the residual covariance. For distinct rows, uniformly $|v_i^\top v_j|\lesssim_{\log}p^{-1/2}$ by the spherical tail bound and a union bound over pairs. Hence $v_i^\top N_{jj}v_i=\delta+O((\log n)^{O(1)}/p)$ by \eqref{c:N}. Also $|v_i^\top D_{ijj}|\lesssim_{\log}1/p$ by \eqref{c:repD}. Indeed $L_i(v_j,v_j,v_i)$ has this bound directly, and $\|A_{ij}\|\lesssim_{\log}1/p$ by expanding the two tensors. The leading term is $(v_i^\top v_j)^2 v_i v_j^\top$. Terms with one trace correction have norm $O(1/p)$, and two corrections cost at most $O(1/p)$ by contracting their two identity factors. Consequently $F_{iijj}=\delta^2+O((\log n)^{O(1)}/p)$ by substituting the two diagonal estimates into the reduction formula and using the definition of the main-component scale, proving \eqref{c:repF} since $1/p\le\rho_0^2$, again by the lower bound on $n$ by $p^2$.

\section{Positivity of the moment matrix}\label{sec:blockpositive}
The odd and even parts of the moment matrix are orthogonal because all odd moments were set to zero. The linear block is $\diag(I_p,\delta I_n)$, by the chosen second moments, so it is positive. In the even part, Boolean reduction leaves the constant polynomial, quadratic forms whose matrices have zero trace in $s$, mixed monomials $z_i s_a$, and residual pairs indexed by unordered distinct indices.

First eliminate the constant coordinate, whose diagonal entry is one by normalization. The remaining listed monomials are centered. Choose an orthonormal Frobenius basis for the symmetric matrices with zero trace. Denote the matrix of moments between its quadratic forms and the mixed monomials by $\mathsf L^\top$. Denote the corresponding matrix for residual pairs by $\mathcal C$; its columns are the coordinate vectors of the already defined $C_{ij}$ in that selected orthonormal basis. This change of coordinates is a Frobenius isometry, so it preserves all Gram products. Let $\mathsf N$, $\mathsf D$, and $\mathsf F$ denote, respectively, the moments of two mixed monomials, a mixed monomial with a residual pair, and two residual pairs. The centered even moment matrix is
\[
 \begin{pmatrix}
 2tI&\mathsf L^\top&\mathcal C\\
 \mathsf L&\mathsf N&\mathsf D\\
 \mathcal C^\top&\mathsf D^\top&\mathsf F
 \end{pmatrix}.
\]
The first diagonal block follows from the spherical fourth moment restricted to matrices with zero trace. Every other block is defined by the indicated moment pairing. Since $t$ is positive, positivity is equivalent to positivity of the matrix obtained by eliminating its first block
\[
 \begin{pmatrix}
 \mathsf N-\mathsf L\mathsf L^\top/(2t)&
 \mathsf D-\mathsf L\mathcal C/(2t)\\
 \mathsf D^\top-\mathcal C^\top\mathsf L^\top/(2t)&
 \mathsf F-\mathcal C^\top\mathcal C/(2t)
 \end{pmatrix}.
\]
This is the block Gaussian elimination identity for a positive definite first diagonal block. The construction of the distinct-index fourth moments is designed to make all three bounds compatible.

Write $\mathcal B$ for the upper right block after elimination. Let $\mathcal A$ and $\mathcal T$ have columns $A_{ij}+A_{ji}$ and $T_{ij}+T_{ji}$, respectively, for unordered distinct pairs. The two Gram matrices formed from these columns have different roles. The first controls the subtraction involving $\mathcal C$, since $C_{ij}$ is a bounded multiple of the trace-free projection of $A_{ij}+A_{ji}$. The second controls the cost of eliminating the mixed monomials.

More precisely, the mixed diagonal block dominates $(\delta/2)I$ by the crossed contraction bound. The pair block retains at least $3\delta^2 I/4+(M/2)\mathcal T^\top\mathcal T$ by the decomposition in \eqref{c:pair}. For any pair coefficient vector $w$, the remaining subtraction has quadratic form at most
\[
 \frac{2}{\delta}\|\mathcal B w\|^2
 \ \lesssim_{\log}\ \frac{\|\mathcal T w\|^2+\rho_0^2\|w\|^2}{\delta}.
\]
The factor $2/\delta$ bounds the inverse of the mixed block. On distinct rows $\mathcal B$ factors through $\mathcal T$, and coincident rows contribute an operator of norm at most $\rho_0$ times a logarithmic factor. Appendix~\ref{app:positive} proves these three estimates. Since $M=(\log n)^{J_1}/\delta$, the second Gram matrix absorbs the first term for $J_1$ large enough. The remaining error is smaller than the identity margin once $J$ is sufficiently large relative to $J_1$, since $\delta^3=(\log n)^{3J}\rho_0^2$. Thus the second Schur complement is positive semidefinite.

\paragraph{The positivity budget.}
Table~\ref{tab:positivity} summarizes the two eliminations. All its matrices were defined above. The scalar parameter hierarchy in Section~\ref{sec:parameters} verifies the four requirements together.
\begin{table}[t]
\centering
\begin{tabular}{p{.23\linewidth}p{.34\linewidth}p{.29\linewidth}}
\toprule
Step & Term to control & Positive term or margin\\
\midrule
Eliminate quadratics in $s$ & $\mathsf L\mathsf L^\top/(2t)$ in the mixed block & Remaining margin $(\delta/2)I$ after the crossed contraction estimate\\
Same elimination, pair block & $\mathcal C^\top\mathcal C/(2t)$ & $(M/2)\mathcal A^\top\mathcal A$, since orthogonal projection contracts\\
Eliminate mixed monomials & $2\mathcal B^\top\mathcal B/\delta$ & $(M/2)\mathcal T^\top\mathcal T$ for the factorized part\\
Remaining errors & Pair error and cross-block coincidence error & A fixed fraction of $\delta^2 I$, under the common logarithmic hierarchy\\
\bottomrule
\end{tabular}
\caption{How the two compatible Gram representations establish positivity. The repeated-index terms belong to the explicitly bounded errors, rather than to independently chosen moments.}
\label{tab:positivity}
\end{table}

The last row is also the quantitative limitation of this construction. The pair error and the second elimination have size bounded by a logarithmic factor times $\rho_0^2/\delta$. Making that bound smaller than the available identity margin requires a residual of order $\rho_0^{2/3}$ up to logarithms. The uniform-sign repair permits an error of order $\delta$ when only the expected objective is tested, but it does not establish the corresponding affine-linear multiplier inequalities. This explains the gap in the present proof; it is not an obstruction to every possible moment construction.

\subsection{The objective with all linear multipliers}\label{sec:localizing}
Let $q$ be an affine linear polynomial in $s,z$. We claim
\begin{equation}\label{c:loc}
       \mathcal L(\|z\|^2 q^2)\le C n\delta\,\mathcal L(q^2)
\end{equation}
The inequality follows from the constant, pure-$s$, and pure-$z$ cases below, followed by the squared triangle inequality. For a constant it follows by summing the prescribed residual variances. For a linear form in $s$ use \eqref{c:N} summed in $i$ and $\|V^\top V\|\le C n/p$ by Gaussian singular-value concentration and the uniform row-length bounds. For a linear form in $z$ it suffices to show that
\[
                  \left\|\mathcal L(\|z\|^2 zz^\top)\right\|
                                \le C n\delta^2 .
\]
The inequality follows by summing the forced-entry bound away from each diagonal and bounding the omitted fourth moment separately. In the $i$th summand first omit coordinate $i$. The remaining block has norm $O(\delta^2)$ by \eqref{c:repF}. For the omitted coordinate $\mathcal L(z_i^4)=O(1)$ by squaring \eqref{c:red}, using positivity, the bounded fourth moment of $y_i$ and \eqref{c:N}. For any real coefficient vector $w$ indexed by the rows, split the corresponding linear form into coordinate $i$ and the other coordinates. Apply the squared triangle inequality to the two products after multiplication by $z_i$, then sum over $i$. The total is $O(n\delta^2+1)\|w\|^2$ as needed. The general statement follows by the squared triangle inequality and the diagonal linear Gram matrix.

Let $P_V$ be the projection onto the column span of $V$. Since $x=\alpha Vs+z$ by the definition of its coordinates, it satisfies $\mathcal L(\|(I-P_V)x\|^2q^2)\le\mathcal L(\|z\|^2q^2)$ because the main component lies in the projected subspace and an orthogonal projection contracts the residual; the difference is a sum of squares, also after multiplication by the permitted square. Also $\mathcal L(\|x\|^2q^2)=n\mathcal L(q^2)$ by summing the Boolean equations with the permitted multiplier. Restricting to the $x$ variables therefore gives a feasible functional with objective threshold with multipliers $1-C\delta$. Returning to $G$ incurs at most $O(\sqrt{\log n/p})=O(\delta)$, by substituting the range of $p$ and the definition of $\delta$. This proves Theorem~\ref{c:threshold}.

\section{The loss for the expected objective}\label{c:rates}
The simpler relaxation admits a sharper quantitative analysis. For nonnegative quantities $a$ and $b$, write $a\asymp_{\log}b$ when each bounds the other up to a fixed power of $\log n$. The displayed comparison notation records this two-sided convention.
\begin{thm}[Expected-energy loss]\label{c:sep}
For an absolute $C$ sufficiently large, assume
\[
             n^{1/3}(\log n)^C\le p\le\sqrt n/(\log n)^C
\]
The lower endpoint makes the expected-objective repair vanish; the upper endpoint supplies the logarithmic gap needed for quadratic-feature conditioning. With high probability,
\[
 \boxed{\quad 1-B_4(P)\asymp_{\log}\sqrt{n/p^3} .\quad}
\]
The upper comparison is proved by the uniform-sign repair below, and the lower comparison by the two-group recovery argument. The same lower bound holds for the loss under the objective constraint with multipliers by monotonicity. Whether its upper bound in Theorem~\ref{c:threshold} can be improved to this scale is open.
\end{thm}

\subsection{A cheaper repair for the expected objective}
Return to Section~\ref{c:construct}. Define $\delta=(\log n)^J\rho_0$, the new residual scale, and $M=(\log n)^{J_1}/\delta$, its fourth-moment coefficient. The linear block is still positive and the mixed block after the first block elimination still dominates $(\delta/2)I$. In the pair block we can still absorb both Gram subtractions by the two positive terms of \eqref{c:pair}. The cost left on the identity after the two block eliminations is at most
\[
          (\log n)^{C_3}(1+M+1/\delta)\rho_0^2\le\delta
\]
by the two explicit exponent comparisons for the expected-objective repair in Section~\ref{sec:parameters}. Let $c$ be a real constant, $b$ a real row-coefficient vector, and $w$ a real coefficient array on unordered distinct row pairs. For the Boolean quadratic polynomial
$f=c+\sum_i b_i x_i+\sum_{i<j} w_{ij}x_i x_j$, with each distinct pair included once, we have
$\mathcal L(f^2)\ge-\delta\|w\|^2$ because the preceding block estimates confine the negative part to the residual-pair block with magnitude at most $\delta$, and $w$ is exactly the coefficient array on those terms. The Boolean equalities already hold. Add $\delta$ times the uniform sign functional, and divide by $1+\delta$. This gives a positive functional because the uniform square norm is the full squared coefficient norm. The original objective loss on $P_V$ is at most $\delta$ by linear positivity and $\mathcal L\|z\|^2=n\delta$, by summing its specified diagonal covariance. The repair costs at most another $O(\delta)$. The row normalization error is $O(\sqrt{\log n/p})\lesssim_{\log}\rho_0$, since the squared ratio to $\rho_0$ is at most a logarithmic factor when $p$ is at most the square root of $n$. This proves the upper bound on $1-B_4(P)$. 

\subsection{Why uniform signs do not repair the objective with multipliers}
The preceding repair ensures positivity at low cost to the mean. Its failure for the localized objective can be quantified without estimating another random tensor. Write $Q=I-P$ for the orthogonal projector onto the complementary space and $Z=x^\top Qx/n$ for the fraction of squared length there. Let $\sigma$ denote expectation over independent uniform signs.

\begin{prop}[Cost of the uniform-sign repair]\label{prop:mix}
In the range of Theorem~\ref{c:sep}, let $\mathcal L$ be the uncorrected functional of the preceding subsection on Boolean variables. Let $\lambda$ be a positive mixing weight, and put $\ell_\lambda=(\mathcal L+\lambda\sigma)/(1+\lambda)$. If this functional satisfies the localized conditions at threshold $1-b$, then on the construction event
\[
 b(C\delta+\lambda)\ \ge\ \lambda(1-p/n)^2-2\delta/n
\]
for an absolute constant $C$. In particular, for the repair $\lambda=\delta$ the localized loss of this particular functional stays bounded away from zero. To obtain loss $O(\delta)$ by this mixture one would need $\lambda=O(\delta^2+\delta/n)$.
\end{prop}
\begin{proof}
Use the rows of $Qx/\sqrt n$ as linear multipliers and sum. Their squared sum is $Z$ by idempotence. Boolean reduction gives $x^\top Px/n=1-Z$ through all required products. Consequently
\[
 b\,\ell_\lambda(Z)\ge\ell_\lambda(Z^2).
\]
The constant multiplier and positivity give $b\ge0$. The uncorrected mean $\mathcal L(Z)$ is at most $C\delta$ by the residual and row-normalization bounds above. In fact the change of projector costs at most its operator distance since the linear moment matrix is positive with trace $n$. For the second moment, apply the bound on $\mathcal L(f^2)$ above to the reduced quadratic $f=Z$. Its coefficient on $x_i x_j$ for $i<j$ is $2Q_{ij}/n$, whence
\[
 \mathcal L(Z^2)\ge-\frac{4\delta}{n^2}\sum_{i<j}Q_{ij}^2
                 \ge-\frac{2\delta}{n}.
\]
The first inequality uses exactly the possible negative part of the residual-pair block. The second counts both symmetric entries in the Frobenius norm and uses $\|Q\|_{\F}^2=n-p$ for a projector. Under independent signs the mean of $Z$ is $1-p/n$ by isotropy. Its second moment is at least the square of that mean by Jensen's inequality. Substitution and cancellation of the common normalization give the claim. For the final assertion move $b\lambda$ to the right. Its coefficient there stays separated from zero because $p=o(n)$ and $\delta=o(1)$.
\end{proof}
The proposition concerns the explicit repair of the functional, not the optimum over all degree-four functionals. In particular, reducing its contribution to the mean alone cannot justify the localized bound. A correction with small residual fourth moment would avoid this particular obstruction.

\subsection{A lower bound for arbitrary positive corrections to the construction}
The issue extends beyond the distribution of the added signs. In a large space of quadratic forms the two positive Gram matrices vanish. The crossed contractions have substantial negative trace on this space. Any positive correction must therefore put mass in the very directions tested by the multipliers.

\begin{lem}[Negative trace under the moment constraints]\label{lem:negative-trace}
Use the dimension range of Theorem~\ref{c:sep} with the fixed exponents of Section~\ref{sec:parameters}. For four distinct row indices, let $R_{ij,kl}$ be the sum of the two contractions $D(e,f)$ from \eqref{c:F} whose matchings do not pair $i$ with $j$, and put its entry to zero on intersecting pairs. This defines a symmetric matrix $R$ on unordered pairs. Let $L=(\log n)^{B_*}$ denote the common logarithmic allowance. With high probability,
\[
 \|R\|_{\F}^2\ge c n^2\rho_0^4,\qquad \|R\|\le CL\rho_0^2.
\]
The first inequality records the total squared contraction mass; the second is the operator estimate from Lemma~\ref{c:random}. There is an orthogonal projector $S$ onto a subspace of the kernels of $\mathcal A$ and $\mathcal T$, whose pair arrays correspond to symmetric matrices annihilating $V$, such that
\[
 \tr(SR)\le-c n^2\rho_0^2/L.
\]
This bound retains the negative spectral mass after imposing all three linear constraints. The event and projector depend only on the sampled frame.
\end{lem}
\begin{proof}
For four distinct rows let $R_{ij,kl}$ be the sum of the two terms $D(e,f)$ in \eqref{c:F} for which neither matching pairs $i$ with $j$. Set $R_{ij,kl}=0$ on intersections. This symmetric matrix on unordered pairs has zero trace. Write $L=(\log n)^{B_*}$ for the common logarithmic allowance of Section~\ref{sec:parameters}, taking $B_*$ large enough also for the estimates below. Lemma~\ref{c:random} gives $\|R\|\le C L\rho_0^2$ on its high-probability event. We first prove that with probability tending to one
\[
 \|R\|_{\F}^2\ge c n^4/p^6=c n^2\rho_0^4 .
\]
The lower bound follows by summing the entry estimates that follow, and the equality substitutes the fluctuation scale.

For one quadruple, let $B$ be the sum of the two coefficient tensors imposing the six coordinate equalities in each contraction, and let $\Pi$ project onto symmetric cubic tensors with zero traces. Independence and spherical covariance yield
\[
 \E R_{ij,kl}^2=
 \left(\frac{6}{p(p+2)(p+4)}\right)^4\|\Pi^{\otimes4}B\|_{\F}^2
 \asymp p^{-6}.
\]
In each spherical sixth moment the six pairings across the two triples survive trace removal. Each unprojected summand has squared norm $p^6$, one free coordinate per edge. For the lower bound assign six distinct coordinates to the edges of the first summand in fixed slot order. Symmetrization leaves a coefficient at least $6^{-4}$ at each such assignment because all contributions are nonnegative. Trace corrections vanish there, since each triple has distinct coordinates. The number of assignments is of order $p^6$, proving the comparison.

Replace each $H(v_i)$ in the contraction by $\Pi(g_i^{\otimes3})$ for independent standard Gaussian vectors $g_i$. This gives a homogeneous polynomial of degree twelve, since each projected cube is $\|g_i\|^3 H(g_i/\|g_i\|)$. Hypercontractivity bounds its fourth moment by a constant times its squared second moment. Factoring out the independent radii and using Cauchy--Schwarz on their moments gives the same bound for the original directions. For completeness, let $F$ denote that Gaussian polynomial and let $r_i$ be the four independent Gaussian radii. Independence of radius and direction gives
\[
 \mathbb E F^2=(\mathbb E r_1^6)^4\mathbb E R_{ij,kl}^2,
 \qquad \mathbb E F^4=(\mathbb E r_1^{12})^4\mathbb E R_{ij,kl}^4.
\]
Both equalities use the cubic homogeneity of each of the four row factors. Combining Gaussian hypercontractivity with $(\mathbb E r_1^6)^2\le\mathbb E r_1^{12}$, which follows from Cauchy--Schwarz, yields
\[
 \mathbb E R_{ij,kl}^4\le C(\mathbb E R_{ij,kl}^2)^2\le Cp^{-12}.
\]
The first inequality cancels the radial moments; the second substitutes the established spherical second moment. Disjoint quadruples are independent, and at most $O(n^7)$ ordered pairs of quadruples share a row. The variance of $\|R\|_{\F}^2$ is consequently $O(n^7p^{-12})$, which proves the claim by Chebyshev's inequality.

The sum of the magnitudes of the negative eigenvalues is at least $\|R\|_{\F}^2/(2\|R\|)$, by zero trace and the eigenvalue bound. Intersect the negative eigenspace with the kernels of $\mathcal A$ and $\mathcal T$ and impose $W V=0$, where $W$ is the symmetric matrix with off-diagonal entries $w_{ij}$ for a pair vector $w$ and zero diagonal. Let $S$ project onto the resulting subspace. Write $r$ for their total codimension within the negative eigenspace. The three target dimensions and the spectral bound give
\[
 r\le p^2+p^4+np,\qquad
 \tr(SR)\le-\frac{\|R\|_{\F}^2}{2\|R\|}+r\|R\|.
\]
The first inequality bounds the codimension of an intersection by the sum of ranks. For the second, zero trace equates positive and negative spectral masses, while the squared eigenvalues are at most their magnitudes times the operator norm. Removing at most $r$ dimensions loses at most $r$ times this norm from the negative trace. Substitution gives
\[
 \tr(SR)\le-c n^2\rho_0^2/L+C(p^2+p^4+np)L\rho_0^2.
\]
The first term divides the Frobenius lower bound by the operator upper bound; the second uses the codimension estimate. The upper cutoff on $p$ therefore gives
\[
 \tr(SR)\le -c n^2\rho_0^2/L,
\]
since $(p^2+p^4+np)L^2=o(n^2)$.

\end{proof}

\begin{prop}[Obstruction to positive corrections of the residual-moment construction]\label{prop:positive-repair}
Use the dimension range of Theorem~\ref{c:sep} with exponent at least $C_*$ from Section~\ref{sec:parameters}. Draw $G$ as in Section~\ref{sec:true}, put $P=P_G$ and form $V$ by normalizing the rows of this same $G$. Consider the uncorrected functional $\mathcal L$ of Section~\ref{c:construct} with
\[
 (\log n)^J\rho_0\le\delta\le 1/2,\qquad M=(\log n)^{J_1}/\delta.
\]
The lower endpoint permits the expected-objective estimate and the upper endpoint keeps the main-component scale bounded away from zero. The equality retains the same fourth-moment coefficient. Let $\nu$ be any normalized degree-four Boolean pseudoexpectation and let $0\le\lambda\le1$, so the correction has at most half the normalized weight. With high probability, simultaneously for all these choices, if $\ell=(\mathcal L+\lambda\nu)/(1+\lambda)$ is feasible with all affine-square multipliers at threshold $1-b$, then
\[
 b\gtrsim_{\log}\max\{\delta,\rho_0/\sqrt{\delta}\}
      \ge \rho_0^{2/3}.
\]
The first bound follows from the second and fourth residual moments below. The second minimizes the maximum of an increasing and a decreasing function at their intersection.
\end{prop}

\begin{proof}
Write $Q_V=I-P_V$ for the residual projector, $Z_V=\|Q_Vx\|^2/n$ for its energy, and $b'=b+\|P-P_V\|$ for the loss after changing projectors. The change costs at most this operator distance even under each multiplier, by positivity on squares and the Boolean equations. Testing first with the constant and then with the coordinates of $Q_Vx/\sqrt n$ gives
\[
 \ell(Z_V)\le b',\qquad \ell(Z_V^2)\le b'\ell(Z_V)\le (b')^2.
\]
The second inequality sums the multiplier constraints and the third uses the first. Since $Q_VV=0$, the residual covariance gives $\mathcal L(Z_V)=\delta(1-p/n)$. Positivity of $\nu$ and the weight bound imply $b'\ge\delta/3$ for large $n$. The projector error is $O(\sqrt{\log n/p})=o(\delta)$ uniformly, since $p\le\sqrt n/(\log n)^C$. Thus $b$ is at least a constant times $\delta$. We need only treat $\delta<\rho_0^{2/3}$ for the other bound.

The squared-polynomial estimate preceding Proposition~\ref{prop:mix} holds throughout this interval. Indeed the mixed-block error and the forced-entry bounds are uniform for $0\le\alpha\le1$, both Gram absorptions use $M\delta=(\log n)^{J_1}$, and the remaining error divided by $\delta$ is largest at the lower endpoint. Applying that estimate to $Z_V$ gives $\mathcal L(Z_V^2)\ge-2\delta/n$ as in Proposition~\ref{prop:mix}. Hence
\begin{equation}\label{eq:repairfourth}
 \lambda\nu(Z_V^2)\le 2(b')^2+2\delta/n=O((b')^2).
\end{equation}
The inequality follows by clearing the normalization of $\ell$. The last estimate is uniform: the lower bound on $b'$ makes the ratio of the remaining term to its square at most a constant times $1/(n\delta)$. At the smallest allowed residual this tends to zero, because the upper dimension cutoff gives $n\rho_0\ge n^{3/4}$ and the lower residual restriction only increases that product.

Apply Lemma~\ref{lem:negative-trace}, retaining its matrices $R,S$ and allowance $L$. These depend only on the sampled frame, so the following estimates are simultaneous over every allowed residual parameter and positive correction.

\smalltitle{Intersecting pairs and the cost of positivity.}
In \eqref{c:pair} retain $MR$ separately. The two full Gram matrices vanish on the range of $S$. The forced entries on intersecting pairs, after subtracting $\delta^2 I$, have norm $O(L\rho_0^2)$ by \eqref{c:repF} and the compression argument following \eqref{c:pair}. For each Gram matrix, its restriction to intersecting pairs has nuclear norm at most three times its trace. Indeed, sum the positive compressions to pairs containing each fixed row and subtract the diagonal counted twice. The sum of the compression traces is twice the full trace.

Each column of $\mathcal A$ has squared length $O(L/p)$ by the operator estimate for $A_{ij}$ in the diagonal calculation after \eqref{c:repF} and the bound $p$ on its rank. The same holds for $\mathcal T$. For each of $T_{ij}$ and $T_{ji}$ separately, the leading term contracts the two pure cubes and has Frobenius norm $|v_i^\top v_j|$. Each trace correction to a cube has Frobenius norm $O(p^{-1/2})$ by the definition of $H_i$, and contraction costs at most the product of Frobenius norms. The triangle inequality gives the same order for their sum. Absorb the squared logarithmic factors in $L$. Combining the trace estimates gives
\[
 n^{-2}\tr(S\mathsf F)
 \le \delta^2-c M\rho_0^2/L+O(L\rho_0^2+ML/p).
\]
The first term uses the dimension of pair space, the negative term uses the restricted trace, and the errors account for the forced entries and missing Gram entries. All three positive contributions are negligible relative to the negative term. First,
\[
 \frac{\delta^2}{M\rho_0^2/L}
 =\frac{\delta^3L}{(\log n)^{J_1}\rho_0^2}
 \le(\log n)^{B_*-J_1}=o(1).
\]
The equality substitutes $M$; the inequality uses the present case of residual scales below $\rho_0^{2/3}$; the final relation uses $J_1>B_*$ from the fixed hierarchy. For the two remaining errors,
\[
 \frac{L\rho_0^2}{M\rho_0^2/L}=\frac{L^2}{M}=o(1),\qquad
 \frac{ML/p}{M\rho_0^2/L}=\frac{L^2p^2}{n}=o(1).
\]
The first equality cancels the fluctuation factor. The first vanishing relation uses the lower dimension cutoff, which makes $\rho_0^{2/3}$ at most $(\log n)^{-C_*}$, and the current upper bound on $\delta$. The next equality substitutes the fluctuation scale after cancellation of $M$. The final vanishing relation uses the logarithmic reserve below square-root dimension. Thus the negative trace survives after all positive contributions are included.

For an orthonormal basis of the range of $S$, form $f_w(x)=\sum_{i<j}w_{ij}x_ix_j$. Each polynomial equals $f_w(Q_Vx)$ and, after substitution, $f_w(z)$, since $WV=0$. Thus
\[
 \sum_w\mathcal L(f_w^2)=\tr(S\mathsf F),\qquad
 \sum_w\nu(f_w^2)\le n^2\nu(Z_V^2)/2 .
\]
The equality uses the residual pair moments. The inequality projects the pair products of $Q_Vx$ onto the orthonormal family. The omitted squared components and half the sum of the individual fourth powers are sums of squares. Applying positivity of $\ell$ to the same family and using \eqref{eq:repairfourth} now gives
\[
 c M\rho_0^2/L\le \delta^2+\lambda\nu(Z_V^2)/2=O((b')^2)
\]
after decreasing $c$. The last estimate uses the first-moment bound as well. Since $M\ge1/\delta$ and the projector error is negligible, this proves the remaining bound. All probabilistic estimates concern the common frame and its row lengths alone.
\end{proof}

\subsection{A matching lower bound by exchanging indices}\label{c:recover}
Fix a feasible functional, and define its loss $\Delta=1-\ell(x^\top P x/n)$ by subtracting the expected projection from one. Reuse the coefficient vector and normalized length from the first certificate: $s=(p/n)V^\top x$ defines the coefficient vector, $y=Vs$ its row evaluations, $z=x-y$ the residual, and $h=\|s\|^2/p$ its normalized coefficient length. Here $z$ is defined by the given functional on the Boolean variables, independently of the construction of Section~\ref{c:construct}. Choose a sufficiently large positive absolute constant $C_4$ and put
\[
                e=2\Delta+C_4(\log n/p+p/n).
\]
The displayed equality defines the effective loss, including the errors from row normalization and the empirical Gram matrix. For an array $Z$ of polynomials of degree at most two, define $\|Z\|_\ell^2=\ell\|Z\|_{\F}^2$, its squared pseudoexpectation seminorm.

For a sufficiently large constant $C_4$, with high probability
\begin{equation}\label{c:effective}
   \ell\|z\|^2\le ne,\quad \ell\|s\|^2\le C p,\quad
   \ell(\|z\|^2\|s\|^2)\le C np e,\quad \ell\|s\|^4\le C p^2 .
\end{equation}
In fact the operator $(p/n)VV^\top$ differs from $P$ by $O(\sqrt{\log n/p}+\sqrt{p/n})$ via Gaussian singular values and the row rescaling. Decompose $z$ into $(I-P)x$ and the error map, using the squared triangle inequality. The second bound applies the norm $O(\sqrt{p/n})$ of the coefficient map to Boolean normalization. The third multiplies its squared norm bound by the residual square and uses the first estimate. The fourth applies that squared map bound twice. In both products $\|x\|^2=n$ by the Boolean equations with quadratic multipliers.

If there is an objective constraint with multipliers at $1-\Delta$ (in this case use its threshold loss for $\Delta$), let $q$ be an arbitrary affine linear polynomial in the Boolean variables. The same decomposition gives
\begin{equation}\label{c:fourloc}
         \ell(\|z\|^2 q^2)\le ne\,\ell(q^2)\quad(\deg q\le1),
                 \qquad \ell\|z\|^4\le n^2 e^2 ,
\end{equation}
The first inequality follows from the objective constraint with multipliers and the same squared triangle inequality; the degree restriction permits precisely the affine linear multipliers. The second sums the first over the residual-coordinate linear multipliers.

We may assume $e$ is smaller than a sufficiently small constant since otherwise the lower bounds on the losses follow at once. We use $\|h-1\|_\ell=O(\sqrt e)$, by comparing the normalized coefficient length first with the row-vector length and then with the Boolean length. Indeed $\|y\|^2/n$ differs from $h$ by $O(\sqrt{\log n/p}+\sqrt{p/n})$ in this seminorm, using the Gram bound and diagonalization. Replacing $y$ by $x$ then costs $O(\sqrt e)$ by the identity $\|y\|^2-\|x\|^2=-\langle z,x+y\rangle$, obtained by substituting the residual and expanding the inner product, together with the sum-of-squares Cauchy--Schwarz inequality and \eqref{c:effective}.

Split the rows deterministically into two groups $\mathcal I,\mathcal K$ as equally as possible, and let $L$ denote either group in the following definitions. Define $P_i=v_i v_i^\top-I/p$, the quadratic tensor with zero trace at row $i$ obtained by subtracting its trace component. In the outer product below vectorize this matrix in an orthonormal basis. Let
\[
       S=ss^\top-h I,\quad
       r_L=\frac{2|L|}{p(p+2)},\qquad
       Q_L=r_L^{-1}\sum_{i\in L}P_i P_i^\top
\]
The equalities define the quadratic tensor with zero trace, its covariance normalization, and its empirical covariance operator, respectively. Define $H_L(z)=\sum_{i\in L}z_i H_i$, the cubic tensor weighted by the residual. Uniformly on the groups, $\|Q_L-I\|=o(1)$ on the symmetric matrix space orthogonal to the identity, by matrix Bernstein with summand norm at most one and expectation $2I/(p(p+2))$ before scaling. Consequently $\|Q_L-I\|\le1/2$, because the preceding error vanishes. Each $r_L$ exceeds a sufficiently large power of $\log n$.

We claim
\begin{equation}\label{c:recovereq}
 \left\|r_L^{-1} H_L(z)(\cdot,\cdot,s)+Q_L S\right\|_\ell
                   \le C(n/|L|)p\sqrt e .
\end{equation}
The inequality follows by applying Boolean reduction to each row, estimating the two error terms, and dividing by the covariance normalization, as follows. Write $z_i y_i=1-y_i^2-x_i z_i$, by substituting the residual and using Booleanity, and $y_i^2=P_i:S+h$, by expanding the quadratic tensor with zero trace. Then
\[
    \sum_{i\in L}z_i y_i P_i=-r_L Q_L S+
                     (1-h)\sum_{i\in L}P_i-\sum_{i\in L}x_i z_i P_i .
\]
The identity substitutes the preceding two row identities and the definitions of $Q_L$ and $S$. The column map of the $P_i$ on this group has norm $O(\sqrt{r_L})$, so the last two terms cost $O(\sqrt{r_L n e})$ using Booleanity. The difference between $H_L(z)(\cdot,\cdot,s)$ and the left side is $-2/(p+2)$ times the symmetric part orthogonal to the identity of $(\sum_{i\in L}z_i v_i)s^\top$. Its seminorm is $O(n\sqrt e/p)$ by $\|V\|=O(\sqrt{n/p})$, the Gaussian Gram estimate after row normalization, and \eqref{c:effective}. Division by $r_L$ proves the claim.

Define $r=n/p^2$, the quadratic covariance scale, and $(U_{\mathcal I\mathcal K})_{ab}=\sum_{c,d} H_{\mathcal I}(z)_{acd} H_{\mathcal K}(z)_{bcd}$, the contraction of the two residual cubic tensors. Since $\ell\|S\|_{\F}^2=(1-1/p)p^2\ell(h^2)\ge c p^2$ by expanding the norm of the tensor with zero trace and using the lower bound on its normalized length when $e$ is small, \eqref{c:recovereq} on $\mathcal I,\mathcal K$ implies
\begin{equation}\label{c:big}
   c r^2 p^2\le
     \ell\langle H_{\mathcal I}(z)(\cdot,\cdot,s),H_{\mathcal K}(z)(\cdot,\cdot,s)\rangle
                     =\ell\langle U_{\mathcal I\mathcal K},ss^\top\rangle .
\end{equation}
The inequality follows from the two recovery estimates and the nonvanishing norm of the common quadratic tensor. The equality contracts the shared tensor indices, using commutativity. Both $r_{\mathcal I},r_{\mathcal K}$ are comparable to $r$. For the expected-objective bound, use the second assertion of Lemma~\ref{c:random} on the two groups. Indeed the scalar on the right is the contraction of $(A_{ik})_{ab}$ with $\ell(z_i z_k s_a s_b)$. Interchanging $s_a,s_b$ makes it the crossed matrix applied between the vectors of monomials $z_i s_b,z_k s_a$. Its absolute value is at most $(\log n)^{O(1)}\rho_0 np e$ by \eqref{c:effective}. Comparing with \eqref{c:big} gives $e\gtrsim_{\log}\rho_0$, using $r^2p^2=np\rho_0^2$, which follows by substituting the two definitions.

Finally, for every fixed positive constant $C_5$, $\log n/p+p/n=o(\rho_0/(\log n)^{C_5})$ on this range, by substituting the fluctuation scale and using the square-root upper bound on the dimension. Absorbing the additive errors proves Theorem~\ref{c:sep}.

\section{Spectral profiles and smoothed eigenframes}\label{c:profile}
The projector theorem separates two costs for a general spectral objective: the depth of the selected eigenspace and the moment mass outside it. A matching converse also needs to control interactions between different spectral scales. We give that additional argument explicitly. Its two-block estimate is the estimate from the accompanying manuscript~\cite[Two index exchanges]{companion}, with its dimension range extended by checking each separator and repeated-row estimate below.

Let $U$ be an orthogonal matrix of order $n$, with columns $u_j$. Let $g_j$ be nonnegative spectral depths and define
\[
 A=-\sum_{j=1}^n g_j u_j u_j^\top.
\]
Define $B_4(A)$ and $B_4^{\rm loc}(A)$ by replacing the projector with $A$ in Section~\ref{c:main}. Let $P_p$ project onto the first $p$ columns, and let $b,K,\eta$ be nonnegative bounds. Suppose those depths are at most $b$, all depths are at most $K$, and a feasible functional has projection loss at most $\eta$. Then
\[
 -\ell(x^\top A x/n)\le b+K\eta.
\]
The inequality splits the spectral sum at $p$: Boolean normalization and positivity bound the first part by $b$, and the assumed projection loss bounds the remainder by $K\eta$. The same argument applies with each affine linear square as a multiplier when the projection loss is imposed through the objective constraint with multipliers.

\subsection{The two frame models and the spectral theorem}
One model takes $U$ Haar uniformly. The second uses an eigenframe of a Gaussian-smoothed matrix. Here is the precise companion interface for that model. Let $Q_0$ denote the law of a normalized Gaussian orthogonal ensemble matrix: the independent upper-triangular entries have variance $1/n$ off the diagonal and $2/n$ on it. Let $Y$ be any random symmetric matrix, let $D$ be a positive integer, and define its moment discrepancy by
\[
 \chi_D=\sup_{\substack{\deg f\le D\\ \E_{Q_0}f=0,\ \E_{Q_0}f^2=1}}
                   |\E f(Y)|.
\]
The equality defines the discrepancy. The degree inequality specifies the tested polynomial space. The next equality centers each test under the Gaussian reference law, and the last normalizes its second moment. All tested moments are assumed to exist. Fix a real $\rho$ strictly between zero and one. For an independent matrix $W$ of law $Q_0$, define
\[
 S_0=\rho Y+\sqrt{1-\rho^2}\,W.
\]
The equality defines the smoothed matrix. Take $U$ to be its eigenframe in decreasing eigenvalue order; column signs may be randomized independently. Assume $\chi_D\le1$, the moment-discrepancy bound, and $D\ge\lfloor\log^2 n\rfloor$, the degree hypothesis supplying the angular comparison used below. These conditions impose no independence or invariance on $Y$.

The angular comparison theorem, proved in Appendix~\ref{auxa:sec:angular}, supplies a common event $\mathcal E$ and positive constants $a_*,b_*,c_*$ as follows. Define $d_* =\min\{D,\lfloor n^{a_*}\rfloor\}$, truncating the available moment degree at the theorem's dimension cap. For a nonnegative integer $k$, let $\mathcal A_k$ be the closure in Gaussian $L^2$ of polynomials with at most $k$ matrix-power entry factors and any number of trace factors, with no restriction on total degree. For every $F$ in this space and every integer $k\le c_*d_*/\log n$, the permitted number of such factors,
\[
 \left|\E[\one_{\mathcal E}F(S_0)]-\E_{Q_0}F\right|
 \le(\chi_D+e^{-b_*d_*})\|F\|_{L^2(Q_0)},
 \qquad \Pr(\mathcal E^c)\le e^{-b_*d_*}.
\]
The first inequality is the companion's angular comparison, and the second its exceptional-event bound. The same space contains products of at most $k$ ordered eigenprojector entries with square-integrable spectral coefficients, by spectral interpolation and closure. This is the only smoothing theorem imported below.

\begin{thm}[Two regimes for spectral profiles]\label{c:profilethm}
Fix a real exponent $\gamma$ strictly between zero and one and positive constants $c_g,C_g$. In either frame model, allow the depths to be arbitrary functions of the full frame subject to
\[
 c_g(j/n)^\gamma\le g_j\le C_g(j/n)^\gamma\qquad(1\le j\le n).
\]
The first inequality is the lower depth hypothesis, and the second is the upper depth hypothesis. The first index bound begins at the first column, and the second ends at the ambient dimension. Define the exponent $\nu(\gamma)$ to be $\gamma/(\gamma+3/2)$ when $\gamma$ is at most one half, and $\gamma/2$ when $\gamma$ is at least one half. With high probability, simultaneously for all such assignments,
\[
 -B_4(A)\asymp_{\log} n^{-\nu(\gamma)},\qquad
 \nu(\gamma)=\begin{cases}
 \gamma/(\gamma+3/2),&0<\gamma\le1/2,\\
 \gamma/2,&1/2\le\gamma<1.
 \end{cases}
\]
The two formulas agree at the boundary. The first comes from balancing depth and residual error, and the second comes from exact support and the two-block obstruction. In the second regime the same comparison holds for $-B_4^{\rm loc}(A)$. In the first regime,
\[
 n^{-\nu(\gamma)}\lesssim_{\log}-B_4^{\rm loc}(A)
 \lesssim_{\log}n^{-\max\{\gamma/2,\,2\gamma/(3+3\gamma)\}}.
\]
The lower bound follows by restriction to the expected-objective relaxation. The upper bound uses the better of exact support and the residual construction, as proved below.
\end{thm}
The frame is chosen before the depths are assigned. The theorem therefore concerns an observable spectral transformation; it requires no polynomial restriction on the entries after that transformation.

\subsection{A concrete non-Gaussian input family}\label{sp:examples}
The moment-discrepancy hypothesis is strong enough to transfer polynomial tests of the frame, but it is not a hypothesis on arbitrary Wigner matrices. The following discrete family gives a concrete exact example and makes that distinction explicit.

Let $d$ be a positive integer and let $G$ be a standard real Gaussian. Denote by $H_d$ the monic polynomial of degree $d$ orthogonal, in Gaussian expectation, to every polynomial of smaller degree. Its coefficients exist uniquely by Gram--Schmidt because the Gaussian polynomial inner product is positive definite. This definition is local to this subsection and is unrelated to the row tensors used earlier.

\begin{lem}[Positive finite moment matching]\label{sp:quadrature}
There is a probability law on $d$ real points whose moments through degree $2d-1$ agree with those of $G$.
\end{lem}
\begin{proof}
First, the roots of $H_d$ are real and simple. Otherwise take the product of its real roots of odd multiplicity, each once. This polynomial has degree smaller than $d$, whereas its product with $H_d$ has a constant nonzero sign away from finitely many zeros. Its Gaussian expectation cannot vanish, contradicting orthogonality.

Write the distinct roots as $a_1,\ldots,a_d$, and let $L_i$ be the polynomial of degree at most one less than $d$ that is one at root $a_i$ and zero at the other roots. Define weights
\[
 w_i=\E L_i(G)=\E L_i(G)^2>0.
\]
The first equality defines the weight. For the second, the difference of the square and the polynomial vanishes at every root, so it is divisible by $H_d$ with quotient of degree smaller than $d$; orthogonality makes its expectation zero. Strict positivity follows because the interpolation polynomial is nonzero and the Gaussian law has positive density. Also
\[
 \sum_i w_i=1,
\]
by taking expectations in the interpolation identity for the constant polynomial. Thus these weights define a probability law on the roots.

Let $f$ be any polynomial of degree at most $2d-1$. Let $q$ and $r$ denote the quotient and remainder in division by $H_d$. Polynomial division writes
\[
 f=H_d q+r,
\]
where the equality is Euclidean division, with both quotient and remainder of degree at most one less than $d$. Orthogonality and interpolation then give
\[
 \E f(G)=\E r(G)=\sum_i w_i f(a_i).
\]
The first equality removes the orthogonal multiple of $H_d$. The second evaluates the remainder by interpolation and uses the fact that division preserves values at every root. This proves every required moment identity.
\end{proof}

Let $D_n=\lceil(\log n)^2\rceil$, defining the input degree budget, and let $d_n=\lceil(D_n+1)/2\rceil$, defining the number of support points. Construct a symmetric matrix $Y$ by drawing its upper-triangular entries independently: multiply independent draws from Lemma~\ref{sp:quadrature} by $n^{-1/2}$ off the diagonal and by $\sqrt{2/n}$ on it.
\begin{cor}[Finite-alphabet input]\label{sp:discrete}
For this ensemble the discrepancy at degree $D_n$ is zero. Consequently, for every fixed smoothing correlation strictly between zero and one, all the smoothed-frame conclusions of Theorems~\ref{c:profilethm} and~\ref{sp:generaltheorem} apply.
\end{cor}
\begin{proof}
The choice of the number of points ensures
\[
 2d_n-1\ge D_n.
\]
This inequality follows by substituting the ceiling definition. Every entry monomial of total degree at most $D_n$ therefore has the same expectation under $Y$ as under the Gaussian orthogonal ensemble: independence factors it into coordinate moments, and each coordinate degree is within the matched range. For a real polynomial $f$ in the matrix entries, linear combination gives
\[
 \E f(Y)=\E_{Q_0}f\qquad(\deg f\le D_n),
 \qquad\chi_{D_n}=0.
\]
The equality follows from the monomial comparison. The degree guard specifies the polynomial space for which the coordinate moments suffice. The last equality follows by substituting these exact expectations in the discrepancy definition. The degree budget meets the smoothing hypothesis, so the angular comparison and transferred events apply.
\end{proof}

This example has a growing, logarithmic-squared alphabet. It supplies a genuinely non-Gaussian independent-entry input with exact finite-degree matching; it does not assert that the unsmoothed eigenframe is Haar. The spectral conclusions concern the frame after the specified Gaussian smoothing. For example, assigning the ordered depths as powers of their normalized ranks is an observable spectral transformation to which the power-law theorem applies.
\paragraph{Why a fixed fourth-moment discrepancy is excluded.}
Assume the dimension is at least two and the matrix entries have finite fourth moments. Let $N=n(n-1)/2$, the number of off-diagonal coordinates. Suppose the standardized off-diagonal entries are independent copies of a centered, variance-one variable $X$ with finite fourth moment. Define its excess fourth moment by $\kappa=\E X^4-3$, subtracting the Gaussian fourth moment. Let $t$ be a real argument and $M$ a symmetric matrix argument. Define the fourth Hermite polynomial and a matrix polynomial by
\[
 h_4(t)=t^4-6t^2+3,
 \qquad F(M)=\frac1{\sqrt{24N}}\sum_{i<j}h_4(\sqrt n M_{ij}).
\]
The first equality defines the scalar polynomial. The second normalizes the sum over off-diagonal entries; the index inequality selects each such entry once. Under the reference Gaussian law this polynomial has mean zero and second moment one. Indeed the scalar polynomial has zero Gaussian mean and squared norm $24$ by the Gaussian even-moment formula, and distinct entries are independent. Therefore
\[
 \chi_4\ge|\E F(Y)|=|\kappa|\sqrt{N/24}.
\]
The inequality uses this normalized degree-four test in the supremum defining discrepancy. The equality sums the identical coordinate expectations, using the centered unit-variance assumptions. A fixed nonzero excess fourth moment consequently violates the bounded-discrepancy hypothesis in growing dimension. The transfer theorem should not be interpreted as universality for all fixed non-Gaussian entry laws.

\paragraph{The quantitative role of angular comparison.}
The tensor and support failure tests use order at most $\log n/\log\log n$ matrix-power factors after averaging signs and auxiliary variables. The available angular budget has order $D_n/\log n$, hence order $\log n$ in the concrete example. Their ratio tends to zero. Increasing any fixed test moment constant to cover all prefix dimensions therefore preserves the available budget for sufficiently large dimension. The Gaussian second norms are chosen to dominate the polynomial number of tests. Their transferred expectations tend to zero even under a discrepancy bounded by one, and the common exceptional probability decays as the exponential of a fixed negative multiple of the capped input degree. These are the two quantitative features needed for the general profile theorem; no closeness of the full matrix laws is assumed.

\subsection{Two Gaussian blocks throughout the required range}
The Gaussian tensor and block notation introduced next is used throughout the spectral proof, replacing the earlier spherical notation. Temporary arrays in the decoupling proof are local to that proof. Let $p,h,l$ be positive integer dimensions with
\[
 p^3\ge4n,\qquad p\le\sqrt n,\qquad p\le h\le l\le4n.
\]
The first inequality supplies the two separator comparisons, the second is the range needed for the later feature recovery, and the three remaining inequalities respectively permit Gaussian restriction bounds, order the blocks, and bound their widths. Let $H$ be an independent standard Gaussian $n$-by-$p$ matrix. Let $v_i$ be its transposed $i$th row divided by $\sqrt p$. These vectors are Gaussian, not the unit directions used earlier. For coordinate indices $b,c,d$ in the subspace, define
\[
 W_i=v_iv_i^\top-I/p,\qquad
 T_{i,bcd}=v_{ib}v_{ic}v_{id}
 -p^{-1}(v_{ib}\delta_{cd}+v_{ic}\delta_{bd}+v_{id}\delta_{bc}).
\]
The first equality centers the quadratic feature, and the second subtracts the three Gaussian pair contractions from the cubic feature.

Let $B_h,B_l$ be independent Gaussian matrices with $n$ rows, respectively $h,l$ columns, and entry variance $1/n$, independent of $H$. If the two widths coincide, the same matrix may be used twice. Let $\alpha,\beta$ index their columns and $a,b,c,d$ index subspace coordinates. Define
\begin{equation}\label{sp:matm}
 M_{\alpha a,\beta b}=\sum_{i\ne j}\sum_{c,d=1}^p
 (B_h)_{i\alpha}(B_l)_{j\beta}T_{i,bcd}T_{j,acd}.
\end{equation}
The equality defines the coefficient matrix; the not-equal guard omits repeated rows, and the equality in the coordinate-sum limits starts both contracted subspace indices at one.

For a matrix $K$ indexed by pairs, let $\delta$ be another block index and $e$ another subspace index, and define its partial transpose by
\[
 K^\Gamma_{\beta b,\delta e}=K_{\beta e,\delta b}.
\]
The equality defines exchange of the second pair coordinates. To define a constrained bilinear norm, let arrays $u_{\alpha a},w_{\beta b}$ lie in a common real Hilbert space. Require each array's sum of squared lengths to be at most one, and require the Gram matrix $G_w$ of the second array to satisfy $G_w^\Gamma=G_w$, the invariance imposed by exchanging its subspace coordinates. Set
\[
 \Lambda(M)=\sup\left|\sum_{\alpha,a,\beta,b}M_{\alpha a,\beta b}
                         \langle u_{\alpha a},w_{\beta b}\rangle\right|.
\]
The equality defines the supremum over those arrays. Cauchy--Schwarz gives
\begin{equation}\label{sp:pptineq}
 \Lambda(M)^2\le\|(M^\top M)^\Gamma\|.
\end{equation}
The inequality first bounds the square of the bilinear pairing by the squared norm of the image of the second array. That squared norm equals $\tr(M^\top MG_w)=\tr((M^\top M)^\Gamma G_w)$: the first expression expands the image norm, and the equality uses the Gram invariance. Positive semidefiniteness and the trace bound of one bound the latter pairing by the operator norm.

\begin{lem}[Two index exchanges]\label{sp:ppt}
Throughout the displayed dimension range, with high probability,
\[
 \Lambda(M)\lesssim_{\log}(hl)^{1/4}/p^{3/2}.
\]
The inequality follows by decoupling, the separator calculation, and the repeated-row bounds in the proof. There is a nonnegative polynomial in the Gaussian inputs of degree of order at most $\log n/\log\log n$, with Gaussian $L^2$ norm at most $n^{-10}$, whose value at most one implies the bound. The logarithmic exponent is independent of later logarithmic choices of $p$.
\end{lem}
\begin{proof}
Randomly partition the row indices into two classes by independent fair bits. Restrict $i$ to the first and $j$ to the second and multiply by four in expectation. Replace $H$ by the normalized sum of three independent copies, conditioning on that sum. In each row the conditional expectation of the product of three coordinates from different copies, each divided by $\sqrt p$, is $3^{-3/2}T_{i,bcd}$. This follows by expanding around the conditional means $v_i/\sqrt3$, since each conditional cross covariance is $-I/(3p)$. The rows in the two classes are disjoint. Let $B,D$ be the restrictions of the two Gaussian blocks to the indicated row classes. Let $X,Y,S,T',U,V'$ be six arrays with independent centered Gaussian entries of variance $1/p$, on the corresponding classes. All eight arrays are mutually independent before conditioning, including when the original two blocks coincide; primes in array names are labels. Thus $M$ is $108$ times the conditional expectation of a matrix $N$ of the following form, including the random partition in the expectation:
\begin{equation}\label{sp:decoupled}
 N_{\alpha a,\beta b}
   =\sum_{i,j} B_{i\alpha}D_{j\beta} X_{ib}Y_{ja}
                       \langle S_i,T_j'\rangle \langle U_i,V_j'\rangle .
\end{equation}
The equality defines the decoupled matrix. The independent row partition and the cubic Gaussian conditional-expectation identity relate its conditional mean to the original matrix.

For arbitrary deterministic inputs the conditional construction still gives the algebraic identity, by adding centered conditional Gaussian residuals to the specified means.

Fix a positive constant $C_0$ and a real moment order $q$. We prove
\begin{equation}\label{sp:squarebound}
 \big\|\|(N^\top N)^\Gamma\|\big\|_{L^q}
                    \lesssim_{\log}\sqrt{hl}/p^3
                    \qquad(2\le q\le C_0\log n)
\end{equation}
The inequality is proved by separating four-distinct-row contributions from the two types of repeated-row contributions. The former use the separator estimate, and the latter use positive matrix comparisons. The condition $q\ge2$ permits the matrix moment inequality, while $q\le C_0\log n$ ensures that its logarithmic factors remain bounded by a fixed power of $\log n$. We recall explicitly the elementary Gaussian matrix estimate used below. For a fixed network of independent standard Gaussian arrays, one per edge, label the vertices in sets of given sizes. Each edge uses the entry indexed by the labels of its endpoints. Sum the product over internal labels and retain the left and right boundary labels as matrix indices. Write $m_v$ for the range size of vertex $v$, and let $\mathcal D$ range over vertex sets meeting every path from the left boundary to the right boundary; boundary vertices are allowed in such a set. The operator norm in $L^q$ is at most a logarithmic factor times
\[
 \left(\frac{\prod_v m_v}{\min_{\mathcal D}\prod_{v\in\mathcal D}m_v}\right)^{1/2},
\]
Range restrictions may be imposed by coordinate projections. To see this, apply the rectangular Gaussian matrix series inequality \cite[Chapter 4]{tropp} conditional on all other arrays. The two square functions are the norms of horizontal and vertical concatenations of the coefficient matrices, costing $O(\sqrt{q+\log n})$ at each step since all dimensions are polynomial. Repeat until each edge's index is placed on one side. Include the original boundary indices. Each vertex seen on both sides forces equal labels, and after permuting indices the matrix is a direct sum over these shared labels of all-ones rectangles, with possible zero rows and columns. Its norm is the square root of the product of the sizes of the vertices seen on just one side. The shared vertices separate the boundaries. This proves the estimate for the fixed networks used here. All vertices occur in at least one index. We use $n$ as an upper bound for restricted row ranges, which only increases the bound as seen from the one-sided product formula.

Write the two copies of the pair $(i,j)$ in $N^\top N$ as $(i,j),(k,t)$. \smalltitle{Four distinct row indices.} First consider the case in which the two rows in each class are distinct. Further split each of the two row classes independently into two parts and take $i,k$ in different prescribed parts, and likewise $j,t$, multiplying by sixteen in expectation. Each occurrence of each array now uses a different independent row block. This makes the preceding estimate applicable without any constraint on coincidences among column labels.

Here is the entire network after partial transpose. It has four row vertices $i,j,k,t$ of size $n$. There are two length-two paths from $i$ to $j$ and two from $k$ to $t$, each with its own internal vertex of size $p$, from the two inner products. There is a path from $i$ to $k$ through the summed index $\alpha$ of size $h$, and one from $j$ to $t$ through $a$ of size $p$. On the left boundary are $\beta$ of size $l$ attached to $j$ and $b$ of size $p$ attached to $k$. On the right are $\delta$ of size $l$ attached to $t$ and $e$ of size $p$ attached to $i$. The reversal of the last two size-$p$ attachments is the partial transpose.

\begin{figure}[t]
\centering
\begin{tikzpicture}[every node/.style={font=\small},v/.style={draw,circle,inner sep=3pt},b/.style={draw,rectangle,inner sep=4pt}]
\node[v] (i) at (0,3) {$i:n$};
\node[v] (j) at (0,0) {$j:n$};
\node[v] (k) at (5,3) {$k:n$};
\node[v] (t) at (5,0) {$t:n$};
\node[v] (h) at (2.5,3) {$\alpha:h$};
\node[v] (a) at (2.5,0) {$a:p$};
\node[v] (p1) at (-.6,1.5) {$p$};
\node[v] (p2) at (.6,1.5) {$p$};
\node[v] (p3) at (4.4,1.5) {$p$};
\node[v] (p4) at (5.6,1.5) {$p$};
\node[b,label=above:{right}] (e) at (-1.8,3) {$e:p$};
\node[b,label=below:{left}] (be) at (-1.8,0) {$\beta:l$};
\node[b,label=above:{left}] (bb) at (6.8,3) {$b:p$};
\node[b,label=below:{right}] (de) at (6.8,0) {$\delta:l$};
\draw (e)--(i)--(h)--(k)--(bb);
\draw (be)--(j)--(a)--(t)--(de);
\draw (i)--(p1)--(j);\draw (i)--(p2)--(j);
\draw (k)--(p3)--(t);\draw (k)--(p4)--(t);
\end{tikzpicture}
\caption{The index network for the distinct-row terms of $(N^\top N)^\Gamma$. Circles represent summed indices; the annotation after a colon is the range size. Each circle marked only by $p$ represents a different internal index. Rectangles are output indices, and ``left'' and ``right'' specify their matrix sides independently of their positions on the page. The partial transpose places the size-$p$ boundary indices at the opposite row vertices. The separator calculation uses precisely these incidences.}
\label{fig:sp-network}
\end{figure}

Figure~\ref{fig:sp-network} displays the index sets and their boundary incidences. Every separator has product at least a constant times $lp$. If it uses a row vertex it also needs another vertex, because the paths through $(j,t)$ and through $(k,i)$ between the corresponding boundary pairs are disjoint. If it uses a size-$l$ endpoint, it must also cut the other path. Otherwise the four row vertices remain, with $j,k$ attached to the left and $t,i$ to the right unless a size-$p$ boundary endpoint was deleted. The $j,t$ path costs $p$. If $i$ lies on the opposite side from $j$, or $k$ from $t$, their two paths cost $p^2$ and one must also cut the $k,i$ boundary path at cost at least $p$. More formally assign the surviving components to the two sides, arbitrarily for components with no boundary. In the remaining assignment $i$ is with $j$ and $k$ with $t$, forcing both size-$p$ boundary endpoints and the $h$ vertex into the cut. In either case $p^4\ge lp$, since multiplying the cubic lower bound by $p$ gives a quantity at least $4np$, which dominates $lp$ by the width cap. The product of all ranges is $n^4p^7 h l^2$. Restoring the normalizations of the sixteen entries gives the bound
\[
              (\log n)^C (n^4p^7 h l^2/(lp))^{1/2}/(n^2p^6)
                       =(\log n)^C\sqrt{hl}/p^3 .
\]
The equality cancels the range factors with the sixteen Gaussian-entry normalizations; the separator contributes the divisor under the square root.

\smalltitle{Repeated row indices.} When the two first-class row indices coincide, partial transpose changes nothing, because the external $p$-coordinates contribute $X_{ib}X_{ie}$. Put $L_{ij}=\langle S_i,T_j'\rangle\langle U_i,V_j'\rangle$, defining the product of the two internal contractions, and $F_{ia,jb}=X_{ib}Y_{ja}L_{ij}$, defining the crossed two-row matrix. Before the transpose the sum of these terms is a positive matrix bounded in norm by
\[
                   \max_i\|B_{i,*}\|^2\,\|F\|^2\,\|D\|^2.
\]
Indeed summing on the shared $\alpha$ for the same row gives precisely this diagonal weight between the two copies of $F$. The three norms before squaring are at most logarithmic factors times $\sqrt{h/n},\sqrt{n/p^3},1$ respectively in every indicated moment. For the middle bound the two row vertices of $F$ are opposite boundary vertices, $a$ is attached to $j$, $b$ to $i$, and the two inner products connect $i$ to $j$. The total range product is $n^2p^4$ and a separator costs at least $\min\{np,p^4,n^2\}=np$: the equality uses the cubic lower bound on $p$ and the fact that $n$ is at least $p$. Indeed removing a row requires one further cut, and keeping both rows forces both boundary leaves and both middle labels into the cut. Normalize by $p^3$. The other bounds are Gaussian row and operator norm bounds.

When the two second-class row indices coincide, the two external $l$-coordinates contribute $D_{j\beta}D_{j\delta}$ symmetrically, so again partial transpose has no effect. Define a matrix $K_j$ for each such row. These terms sum to
\[
      \sum_j (D_{j,*}^\top D_{j,*})\otimes
             \big(\|Y_{j,*}\|^2 K_j^\top K_j\big),
         \qquad K_j=B^\top\diag(L_{*,j})X .
\]
The equality defines the contraction through the first Gaussian block; the tensor product separates the two external coordinate sets. Its norm is at most $\|D\|^2\max_j\|Y_{j,*}\|^2\|K_j\|^2$, with the maximum on the product. The row inner products have maximum $O((\log n)^C/\sqrt p)$ in the requisite moments by conditioning on one vector and using Gaussian tails. Thus $\|\diag(L_{*,j})X\|\lesssim_{\log}\sqrt n/p^{3/2}$, by multiplying the bound on the two inner products with the Gaussian operator norm of $X$. On its at most $p$-dimensional range, the independent $B^\top$ has norm at most $(\log n)^C\sqrt{h/n}$, since the block width is at least the dimension of that restricted range. All maxima over polynomially many indices have these same logarithmic bounds by using moments at least $\log n$ and H\"older's inequality. Both repeated-row estimates therefore cost only $(\log n)^C h/p^3$. The intersection is itself positive and unchanged by the transpose, and is bounded in positive order by the first-class coincidence sum. Inclusion-exclusion proves \eqref{sp:squarebound}.

\smalltitle{Encode failure by a nonnegative polynomial.} Choose positive constants $C_1,C_2$ sufficiently large and define $\sigma_*=(hl)^{1/4}/p^{3/2}$, the target norm scale, and $q=\lceil C_1\log n/\log\log n\rceil$, the even-power test order. Use the following polynomial in the original inputs, where the expectation is only over the auxiliary partition and conditional residuals:
\begin{equation}\label{sp:pptpoly}
         \E_{\rm aux}\tr\left[
            \left(\frac{(N^\top N)^\Gamma}{\sigma_*^2(\log n)^{C_2}}\right)^{2q}
                         \right].
\end{equation}
This is polynomial in the original inputs because conditional Gaussian moments of fixed degree are polynomials in their conditional means. It is nonnegative since the partial transpose of this symmetric matrix is symmetric. Each entry of $N$ has degree at most eight, so the test has degree at most $32q$. Its Gaussian $L^2$ norm is at most $n^{-10}$ by Jensen, \eqref{sp:squarebound} with moment $4q$, and the dimension $lp$. To see the deterministic implication, raise $\Lambda(M)/108$ to the power $4q$. Convexity and the conditional expectation identity bound this by the auxiliary mean of $\Lambda(N)^{4q}$. By \eqref{sp:pptineq} the latter is bounded by the auxiliary mean of the unnormalized trace in \eqref{sp:pptpoly}, since the largest absolute eigenvalue to an even power is at most the trace of the corresponding power. Taking roots proves the asserted estimate whenever the test is at most one, with a constant factor $108$ and logarithmic factor $(\log n)^{C_2/2}$. For a fixed positive $\zeta$, replacing the denominator by $\sigma_*^2 n^{2\zeta}$ permits a sufficiently large fixed moment order depending only on $\zeta$. This proves the lemma.
\end{proof}

\subsection{Gaussian coordinates adapted to the frame}\label{sp:frame}
For the converse, choose $p$ below the square root of $n$ by a sufficiently large logarithmic factor, while satisfying the cubic lower bound of Lemma~\ref{sp:ppt}. Begin under the Haar model. Draw a standard Gaussian matrix with $n$ rows and $4n$ columns. Its first $p$ columns form $H$. Group the subsequent columns into blocks of widths $p,2p,4p,\ldots$, stopping when the total prefix width first reaches one quarter of $n$. Denote that width by $m$. Then
\[
 n/4\le m<n/2.
\]
The lower inequality is the stopping rule, and the upper follows because the final doubling starts below one quarter of $n$. Use the remaining columns as one last block. Divide all blocks after $H$ by $\sqrt n$ and denote them by $B_h$, with $h$ recording their width. Every regular block's width equals the preceding prefix width; the last width is comparable to $n$.

Couple the Gaussian prefixes to the corresponding first frame columns by the thin QR decomposition. Specifically, multiply the first $m$ randomly signed frame columns by an independent Gaussian triangular QR factor with positive diagonal, and draw the last block independently. Under Haar measure this produces the independent Gaussian columns just described. The same prescription defines the auxiliary matrices for a smoothed eigenframe.

With high probability the prefix matrices scaled by $1/\sqrt n$ have singular values bounded above and below by positive constants, uniformly through width $m$. The final block, projected off that prefix, spans its orthogonal complement with all nonzero singular values similarly bounded. The prefix claims depend only on the independent triangular factor. The final-block claim follows conditionally on any prefix from the Gaussian singular-value bounds. In particular every $B_h$ has bounded operator norm. No lower restriction of order $n^{0.45}$ on $p$ occurs here.

Let $\mathcal W$ be the matrix with rows equal to the vectorizations of the Gaussian quadratic features $W_i$, using an orthonormal basis of symmetric matrices. With high probability,
\begin{equation}\label{sp:frame4}
 \frac n{p^2}I\preceq\mathcal W^\top\mathcal W
 \preceq\frac{3n}{p^2}I,\qquad \max_i\|v_i\|\le2.
\end{equation}
The first matrix inequality follows from the lower deviation bound around covariance $2I/p^2$. The second follows from the corresponding upper deviation bound. The row inequality follows from chi-square concentration and a union bound. To verify the required dimension dependence, fix a moment order $q$ between two and a fixed multiple of $\log n$. Truncate to row lengths at most two and center the quadratic outer products. Their norms are bounded by an absolute constant and their summed variance is of order at most $n/p^2$, since the square of a bounded positive outer product is bounded by a constant multiple of itself. Matrix Bernstein and integration of its tail give
\[
 \left\|\left\|\frac{p^2}{n}\mathcal W^\top\mathcal W-2I\right\|\right\|_{L^q}
 \le C\left(\sqrt{(q+\log n)p^2/n}+(q+\log n)p^2/n\right).
\]
The inequality applies that variance bound and the bounded-summand term after rescaling. The discarded chi-square tail contributes negligibly even in these moments, because $p$ dominates logarithmic powers. Thus the displayed feature bounds hold whenever $p^2/n$ is smaller than a sufficiently strong inverse logarithmic power. This condition and the cubic lower bound are compatible at every dimension selected below.

\subsection{Transfer of the random events}
The estimates needed for a smoothed frame fall into two groups. First consider the singular values in Section~\ref{sp:frame}. Those of each scaled prefix depend only on its triangular factor. Conditional on the prefix, the last projected block has the Gaussian law in an orthonormal basis of the complement. Thus these singular-value bounds require no angular test. The same applies to the estimate that $H^\top H/n$ differs from $I$ by $O(\sqrt{p/n})$ in operator norm. Indeed, a fixed-radius sphere net and chi-square tails give failure probability exponentially small in $p$ for a sufficiently large absolute implied constant. These estimates allow a union over all prefix dimensions used below.

\paragraph{Length, feature and tensor tests.}
For the remaining estimates we first work with independent Gaussian entries. The tests must be polynomial before applying angular comparison. In particular we need two-sided control of the row lengths at a vanishing tolerance. For this purpose write $r_i$ for row $i$ of $H$ divided by $\sqrt p$, viewed as a column, and set
\[
 D_i=\|r_i\|^2-1,\qquad D_{ij}=r_i^\top r_j\quad(i\ne j).
\]
The first equality centers a squared length at its Gaussian mean. The second defines a pair inner product on distinct rows, as required by the index restriction. In moments through any fixed multiple of $\log n$, these variables have norms $O(\sqrt{\log n/p})$ by the chi-square tail and the conditional Gaussian law of the inner product. Test their even powers after division by $(\log n)^2/\sqrt p$. This gives a logarithmic saving in moment norm, with a threshold tending to zero. On acceptance all lengths are between one half and two. In the construction we obtain the required unit-vector inner products by dividing by the lengths. The change in the projector is $O((\log n)^2/\sqrt p)$ by the diagonal rescaling argument of Section~\ref{sec:certificate}, within the logarithmic allowances for both constructions.

For the feature estimate~\eqref{sp:frame4}, test the centered matrix $(p^2/n)\mathcal W^\top\mathcal W-2I$ at threshold one. Its moment bound in Section~\ref{sp:frame} gives at least one inverse logarithmic power of slack once the upper cutoff on $p$ is chosen. For the spherical tensors of Lemma~\ref{c:random}, replace each unit vector by $r_i$ and its cubic tensor by the orthogonal projection of $r_i^{\otimes3}$ onto the symmetric tensors with zero traces. These are polynomial matrices. Normalization back to unit vectors is a diagonal scaling on the row and column index sets and possibly a scalar at a fixed row. Its norm cost is bounded by a constant on the length event.

The required Gaussian moments of the last two matrices in Lemma~\ref{c:random} follow directly from Appendix~\ref{app:tensor} before radial normalization. For the column estimates, the unit-direction versions have the same bounds in moments through any fixed multiple of $\log n$. Indeed integrate the rectangular Bernstein tail in that appendix after truncating the fixed-row contractions at length $C\log n/\sqrt p$. Choose $C$ sufficiently large in terms of the fixed upper multiple of $\log n$ in the moment order, so the tail dominates even after multiplication by $n^{q/2}$. The omitted event has probability at most $\exp(-c\log^2 n)$ per pair by the spherical inner-product tail, and the untruncated column maps have deterministic norm at most $\sqrt n$ there. This gives the claimed moment bounds for the spherical maps, including the contractions obtained by expanding the fixed tensor. For the homogeneous Gaussian maps multiply by the appropriate row lengths. Even the largest length has bounded moments in this range by chi-square tails, so H\"older's inequality preserves the bounds.

\paragraph{Test degrees and simultaneous choices.}
For each of these polynomial matrices or scalars $R$, write $b_R$ for its threshold. For the tensor bounds take a sufficiently large fixed logarithmic factor times the target scale. Choose $q$ a sufficiently large fixed multiple of $\log n/\log\log n$, rounded up. For such a test,
\[
 \left\|\tr\big[(RR^\top/b_R^2)^q\big]\right\|_{L^2}
 \le \dim(RR^\top)\left(\frac{\big\|\|R\|\big\|_{L^{4q}}}{b_R}\right)^{2q}.
\]
The inequality bounds each eigenvalue of the positive matrix by its norm before taking moments. The trace is nonnegative, and a value at most one implies the desired operator bound. The two-block test instead uses the auxiliary average in \eqref{sp:pptpoly}, with the same moment saving. None of the individual degrees exceeds a constant times $q$.

For each prefix draw the auxiliary factors conditionally on the same signed frame. There are at most $n$ starting dimensions, logarithmically many blocks per dimension, and polynomially many choices of distinguished rows. If the number of tests is at most $n^a$ for a fixed $a$, choose the moment constant so each Gaussian second norm is at most $n^{-a-2}$. Indeed an inverse logarithm raised to the power $2q$ beats any prescribed inverse polynomial with this choice, including the dimension loss. Add the single exact-support test below, with Gaussian second norm at most $n^{-5}$. Write $\Psi$ for the sum of the nonnegative tests, retaining the auxiliary randomness. Under a Haar frame its second norm tends to zero by the triangle inequality, irrespective of dependence across prefixes.

Average $\Psi$ over the independent QR factors, auxiliary Gaussian variables and independent column signs. Write $F$ for this average as a function of the matrix supplying the frame. Every surviving monomial has even multiplicity in each column, so its paired entries are entries of the corresponding ordered eigenprojector. Thus $F$ belongs to $\mathcal A_k$ with $k$ of order at most $\log n/\log\log n$, within the angular comparison budget. Its $L^2(Q_0)$ norm tends to zero by Jensen. Choose the auxiliary randomness independently of the matrix and of the comparison event. Then
\[
 \Pr\{\Psi>1\}
 \le \Pr(\mathcal E^c)+\E[\one_{\mathcal E}F(S_0)]
 \le e^{-b_*d_*}+(1+\chi_D+e^{-b_*d_*})\|F\|_{L^2(Q_0)}=o(1).
\]
The event tests the sum against one. The first bound uses Markov's inequality on the common event and conditional averaging. The second uses angular comparison and Cauchy--Schwarz under the Gaussian law. The last estimate follows from the degree and discrepancy hypotheses and the vanishing second norm. Success of the joint draw supplies witnesses for the frame, so frames admitting no successful auxiliary choice have vanishing probability. All subsequent inequalities on that event are deterministic in the depths, which may therefore depend on the entire frame.

\subsection{Attainment and exact support}
We use the exact-support result proved in Appendix~\ref{auxs:sec:exact}, with its precise interface stated here. There is a positive absolute exponent $A_0$ with the following property. Let $p_0$ be a positive integer and $H_0$ an independent standard Gaussian $n$-by-$p_0$ matrix. With high probability it has a degree-four functional in a formal vector $v$ of length $p_0$ satisfying
\[
 v_a^2=1/p_0\quad(1\le a\le p_0),\qquad (H_{0,i,*}v)^2=1\quad(1\le i\le n),
 \qquad p_0\le n\le p_0^2/(\log n)^{A_0}.
\]
The first family fixes the magnitudes of the coefficients, and the second forces each row evaluation to be a sign. Both families hold against every multiplier of degree at most two. The dimension bounds specify the range of the construction. Its exceptional event has a nonnegative polynomial test of degree of order at most $\log n/\log\log n$ and Gaussian $L^2$ norm at most $n^{-5}$.

Choose a fixed $K_0$ greater than half of $A_0$, taking the same exponent as the exact-support cutoff in Section~\ref{sp:general}. Define
\[
 p_0=\left\lceil\sqrt n(\log n)^{K_0}\right\rceil.
\]
This choice satisfies both dimension bounds for large $n$ since $2K_0>A_0$ and $p_0=o(n)$. Substitute $x=H_0v$, the linear image that defines the Boolean coordinates, in the companion functional. The row equations give every Boolean reduction through degree four. Every linear form orthogonal to the column span vanishes identically under this substitution, including after any permitted multiplication. Here we couple $H_0$ to the first $p_0$ signed frame columns by an independent triangular Gaussian QR factor, as in Section~\ref{sp:frame}. Hence the pushforward functional is exactly supported on the first $p_0$ directions. The polynomial test and the angular argument above give the same conclusion for the smoothed frame. The spectral comparison therefore gives loss of order at most $n^{-\gamma/2}$ up to logarithmic factors, including every affine linear multiplier.

For an exponent $\gamma$ below one half, define
\[
 p=\left\lceil n^{(\gamma+1/2)/(\gamma+3/2)}\right\rceil.
\]
The equality selects the dimension balancing spectral depth and expected residual. Its exponent lies strictly between one third and one half, so Theorem~\ref{c:sep} applies. It yields
\[
 -B_4(A)\lesssim_{\log}(p/n)^\gamma+\sqrt{n/p^3}
              \lesssim_{\log}n^{-\gamma/(\gamma+3/2)}.
\]
The first inequality is the spectral comparison and the expected-objective construction. The second substitutes the selected dimension, for which both summands have the same exponent. For the objective constraint with multipliers, choosing the dimension exponent $(\gamma+1/3)/(1+\gamma)$ when $\gamma$ is below one third instead balances the depth with the residual of Theorem~\ref{c:threshold}. Both terms then have exponent $2\gamma/(3+3\gamma)$. At larger $\gamma$, exact support is the stronger attainable bound. These arguments prove all the theorem's upper bounds on the losses.

\subsection{The Boolean equations force a large correlation}\label{sp:correlation}
For the converse let $\ell$ be any feasible degree-four Boolean functional and fix a sufficiently small positive constant $\epsilon_0$. Suppose its spectral loss is at most $\epsilon_0(p/n)^\gamma$. Use the Gaussian expansion of Section~\ref{sp:frame}. Define linear coefficient vectors $s,t_h$ by
\begin{equation}\label{sp:blockexp}
 x=Hs+\sum_h B_ht_h=:y+z.
\end{equation}
The equality specifies the expansion into its first and remaining blocks; the last notation defines the main component $y$ and remainder $z$. To choose the coefficients, first apply the minimum-norm right inverse of the final block projected off the prefix to the projection of $x$ onto that complement. Solve for the remaining coefficients in the scaled prefix. Every coefficient map has bounded norm, and the map to $s$ has norm of order at most $n^{-1/2}$ because $H$ is unscaled.

For the projector $P_j$ onto the first $j$ frame columns, the lower depth hypothesis gives
\[
 \ell\|(I-P_j)x\|^2\le C_\gamma\epsilon_0 n(p/j)^\gamma
       \qquad(j\ge p).
\]
The inequality divides the assumed spectral loss by the smallest allowed depth outside that prefix. The guard restricts to prefixes beyond the selected dimension. A regular block's coefficient map vanishes on the preceding prefix, by uniqueness of the prefix representation. The last block's width is comparable to that prefix width. Consequently
\begin{equation}\label{sp:tailco}
 \ell\|t_h\|^2\le C_\gamma\epsilon_0 n(p/h)^\gamma,
 \qquad \ell\|z\|^2\le C_\gamma'\epsilon_0 n.
\end{equation}
The first inequality combines this vanishing property, the bounded coefficient map, and spectral localization. The second applies the triangle inequality and sums the square roots of the first bounds along geometrically increasing widths. The series converges for every fixed positive $\gamma$.

For arrays of degree at most two use the pseudoexpectation seminorm from Section~\ref{c:recover}. Multiplying a squared coefficient-map bound by a nonnegative linear square is valid at degree four. Thus, for every linear array $f$, the bound on the map to $s$ permits replacing $\ell(\|f\|^2\|s\|^2)$ by a constant times $\ell\|f\|^2$, using Boolean normalization.

Let $a_i=z_iy_i$, naming the row products in this subsection. The Gaussian feature definition gives
\[
 y_i^2=p\langle W_i,ss^\top\rangle+\|s\|^2.
\]
The equality substitutes the definition of $W_i$ and the fact that $y_i$ is $\sqrt p$ times the inner product of $v_i$ with $s$. Since the remainder has small seminorm, the main component has squared seminorm at least $(1-O(\sqrt{\epsilon_0}))n$. For a positive absolute constant $c_0$, the operator bound on $H$ therefore implies
\[
 \|ss^\top\|_\ell=\sqrt{\ell\|s\|^4}\ge\ell\|s\|^2\ge c_0.
\]
The equality expands the Frobenius norm of the rank-one matrix. The first inequality is Cauchy--Schwarz against the constant polynomial; the second divides the main-component lower bound by the squared operator norm of $H$. The coefficient-map bound also gives a bounded fourth moment of $s$.

The scalar component can be centered with error
\[
 \big\|\|s\|^2-1\big\|_\ell\le O(\sqrt{\epsilon_0})+o(1).
\]
The inequality first compares the coefficient length with the main-component length using the Gaussian Gram matrix, then compares the latter with the Boolean length. More explicitly, $H^\top H/n$ tends in operator norm to the identity because the prefix dimension is sublinear. Diagonalization and the bounded fourth moment control the first comparison. For the second, expand
\[
 \|y\|^2-\|x\|^2=-\langle z,x+y\rangle.
\]
The equality substitutes the residual definition and factors the difference of squared norms. Cauchy--Schwarz, the bounded linear map for $(x+y)/\sqrt n$, and \eqref{sp:tailco} then give the claimed error.

The Boolean equations also imply
\[
 a_i=(x_iy_i-1)-(y_i^2-1),\qquad
 \sum_i\ell\big((x_iy_i-1)^2\big)=\sum_i\ell(z_i^2).
\]
The first equality substitutes the residual definition. The second uses $x_i^2=1$, the Boolean row equation, to replace the squared factor by the squared residual. Apply $\mathcal W^\top$ to the first identity. The term involving $y_i^2$ has main part $p\mathcal W^\top\mathcal W\operatorname{vec}(ss^\top)$, whose seminorm is at least $c_0n/p$ by \eqref{sp:frame4}. Its scalar centering error and the first identity's other term together cost at most $(O(\sqrt{\epsilon_0})+o(1))n/p$, by the upper feature bound and the two displayed error estimates. Taking $\epsilon_0$ small yields
\[
 \|\mathcal W^\top a\|_\ell\ge c n/p,\qquad \sum_i\ell a_i^2=O(n).
\]
The first inequality retains the main term after these errors. The equality bounds the squared row products by the upper quadratic-feature estimate and the bounded fourth coefficient moment.

Contract the first index of $T_i$ against $s$, and define
\[
 Z=\sqrt p\sum_i z_iT_is
  =\sum_i a_iW_i-p^{-1/2}\sum_i z_i(v_is^\top+sv_i^\top).
\]
The first equality defines the matrix-valued quadratic polynomial. The second substitutes the cubic tensor formula and separates its linear correction. The correction has seminorm of order at most $\sqrt{\epsilon_0}n/p$, using the operator norm of the row matrix $(v_i^\top)_i$, \eqref{sp:tailco}, and the coefficient-map bound for $s$. Consequently
\begin{equation}\label{sp:Zlarge}
 \|Z\|_\ell^2\ge c' n^2/p^2.
\end{equation}
The inequality subtracts that correction from the lower bound on the quadratic-feature correlation and squares the result.

\subsection{Two exchanges and the matching spectral obstruction}
The equal-row terms in the expansion of the squared norm satisfy
\[
 \sum_i\|\sqrt p\,z_iT_is\|_\ell^2
 \le C\sum_i\ell a_i^2+Cp^{-1}\ell(\|z\|^2\|s\|^2)=O(n).
\]
The inequality substitutes the cubic tensor and uses the Gaussian row bound from \eqref{sp:frame4}; the equality applies the row-product estimate and the coefficient-map bound with \eqref{sp:tailco}.

For the distinct-row terms substitute the block expansion of $z$ twice. For an ordered pair of widths $h,l$, the contribution is
\[
 p\sum_{\alpha,a,\beta,b}M_{\alpha a,\beta b}
                 \ell\big((t_{h,\alpha}s_a)(t_{l,\beta}s_b)\big).
\]
The formula follows by commuting the two coefficient coordinates so that one subspace coordinate is paired with each block coordinate; this is the first index exchange. By symmetry order the widths increasingly. The quadratic polynomials form Hilbert-space vectors after quotienting the pseudoexpectation seminorm's nullspace. The Gram matrix of the second array is fixed by partial transpose because polynomial factors commute. This is the second exchange and permits Lemma~\ref{sp:ppt}. The absolute contribution is therefore at most
\begin{align*}
 p\Lambda(M)\sqrt{\ell(\|t_h\|^2\|s\|^2)\ell(\|t_l\|^2\|s\|^2)}
 &\lesssim_{\log}p\frac{(hl)^{1/4}}{p^{3/2}}
                 n\left(\frac{p^2}{hl}\right)^{\gamma/2}\\
 &=n\left(\frac{p^2}{hl}\right)^{\gamma/2-1/4}.
\end{align*}
The inequality applies the two-block bound, the coefficient-map estimate, and \eqref{sp:tailco}. The equality collects the exponents of the three block dimensions. There are logarithmically many widths, each between $p$ and a constant times $n$, so for a fixed positive exponent $K_1$, summing ordered pairs gives
\begin{equation}\label{sp:upperZ}
 \|Z\|_\ell^2\le(\log n)^{K_1}n\max\{1,(n/p)^{1/2-\gamma}\}
\end{equation}
The inequality bounds each summand by its largest possible value and absorbs the number of pairs and the equal-row terms into the fixed logarithmic factor. The exponent $K_1$ is independent of the later logarithmic choice of $p$.

Use the dimension-separation exponent $C_*$ chosen in Section~\ref{sec:parameters} after $K_1$ and the feature-conditioning exponents. For $\gamma$ at least one half, choose $p$ as the integer part of $\sqrt n/(\log n)^{C_*}$. The ratio of the lower bound in \eqref{sp:Zlarge} to the right side of \eqref{sp:upperZ}, without the logarithmic factor, has order $(\log n)^{2C_*}$. For $\gamma$ below one half, use instead
\[
 p=\left\lfloor n^{(\gamma+1/2)/(\gamma+3/2)}/(\log n)^{C_*}\right\rfloor.
\]
The equality selects the dimension that balances the two polynomial scales while retaining logarithmic slack. The corresponding ratio satisfies
\[
 \frac{n^{1/2+\gamma}}{p^{3/2+\gamma}}
       \ge(\log n)^{C_*(3/2+\gamma)}.
\]
The inequality substitutes the defining upper bound on the rounded dimension. Both logarithmic exponents exceed $K_1$ and the feature-conditioning estimate holds by the choice of $C_*$. The two bounds on $Z$ then contradict the assumed small loss. The lower depth hypothesis yields the claimed expected-objective converse, and restriction yields the converse for the multiplier constraint. This completes the proof of Theorem~\ref{c:profilethm}.

\subsection{Bounds for general ordered depths}\label{sp:general}
The spectral proof separates a prefix depth from the cost of placing the remaining moments outside that prefix. Its converse also sees the depths of later blocks. We retain that information rather than bounding it by one power law.

Fix a sufficiently large absolute logarithmic exponent $C_*$ after the exponents in the tensor and exact-support estimates. Define
\[
\mathcal P_n=\{p\in\mathbb N:n^{1/3}(\log n)^{C_*}\le p\le\sqrt n/(\log n)^{C_*}\},
\qquad p_{\rm ex}=\lceil\sqrt n(\log n)^{C_*}\rceil.
\]
The lower cutoff leaves room for the residual construction, and the upper cutoff for quadratic-feature recovery. The larger dimension $p_{\rm ex}$ is used only for exact support. For sufficiently large ambient dimension the set is nonempty and the exact-support dimension is at most the ambient dimension.

Let the depths be nonnegative and nondecreasing, and write $g$ for their ordered $n$-tuple. Put $K=g_n$, thereby naming their maximum, and define the tail quantity
\[
 R_p(g)=\min_{p\le q\le n}g_q/\sqrt q.
\]
The equality defines the minimum of depth divided by square-root rank. The two inequalities restrict the minimum to ranks beyond the selected prefix and within the frame. Define
\begin{align*}
\mathcal D_n(g)&=\max_{p\in\mathcal P_n}\min\{g_p,nR_p(g)/p^{3/2}\},\\
\mathcal U_n(g)&=\min\{K,g_{p_{\rm ex}},\min_{p\in\mathcal P_n}(g_p+K\sqrt{n/p^3})\},\\
\mathcal U_n^{\rm loc}(g)&=\min\{K,g_{p_{\rm ex}},\min_{p\in\mathcal P_n}(g_p+Kn^{1/3}/p)\}.
\end{align*}
The first equality optimizes the two-block obstruction over prefix dimensions. The second chooses the best of the trivial bound, exact support and the expected-objective construction. The third makes the same choices with the construction for all affine linear multipliers. These definitions do not assert that the two optimizations always coincide.

\begin{thm}[General spectral bounds]\label{sp:generaltheorem}
In either frame model, with high probability simultaneously for all ordered nonnegative depth assignments, including assignments chosen from the entire realized frame,
\[
\mathcal D_n(g)\lesssim_{\log}-B_4(A)\le-B_4^{\rm loc}(A)
 \lesssim_{\log}\mathcal U_n^{\rm loc}(g),
\qquad -B_4(A)\lesssim_{\log}\mathcal U_n(g).
\]
The first comparison is the two-block converse below. The middle inequality restricts the feasible functionals by the objective constraints with multipliers. The next comparison uses the localized construction and exact support. The final comparison uses the cheaper expected-objective repair. All logarithmic exponents and constants are independent of the depths.
\end{thm}
\begin{proof}
We first choose one event for every admissible prefix dimension and its associated Gaussian blocks. There are polynomially many required estimates. Increasing the fixed moment orders and logarithmic thresholds makes each Gaussian failure probability smaller than any prescribed inverse power of the dimension. A union bound gives a simultaneous event. For smoothing, sum the nonnegative polynomial failure tests after making each Gaussian second norm smaller than a sufficiently strong inverse power. Their sum still has vanishing second norm and the same order of polynomial degree. The angular comparison transfers that single test and charges its exceptional event once. Thus the dimension may be selected after the depths are observed.

The spectral comparison at the beginning of this section proves both constructive bounds at each admissible dimension. Exact support gives the depth at $p_{\rm ex}$. Evaluation at any actual Boolean vector has loss at most $K$ and satisfies all multiplier inequalities. These three alternatives give the asserted upper bounds, including the identically zero profile.

For the converse fix an admissible dimension with positive depth, and let $L$ be the spectral loss of a feasible degree-four functional. In the block expansion of Section~\ref{sp:frame}, a regular block has width $h$ equal to the preceding prefix width. Spectral localization and the bounded coefficient maps give
\[
 \ell\|t_h\|^2\le CnL/g_h.
\]
The inequality divides the loss by the depth beyond the preceding prefix and then applies the squared norm of its coefficient map.

For the final block let $h_*$ denote its width and $m$ its preceding prefix width, as in Section~\ref{sp:frame}. Its coefficient bound uses $g_m$. The width relation and its consequence are
\[
 h_*=4n-m\le15m,\qquad
 \frac{h_*^{1/4}}{\sqrt{g_m}}
 \le15^{1/4}\frac{m^{1/4}}{\sqrt{g_m}}
 \le15^{1/4}R_p(g)^{-1/2}.
\]
The equality counts the remaining Gaussian columns. The first inequality uses the prefix lower bound by one quarter of the ambient dimension. The next inequality takes fourth roots of the width comparison and divides by the positive square-root depth. The last uses the tail minimum at the valid rank $m$. No spectral depth at a rank larger than $n$ is used.

Since there are logarithmically many blocks and the depths increase, the seminorm triangle inequality gives
\[
 \ell\|z\|^2\le CnL(\log n)^2/g_p.
\]
The inequality sums the square roots of the block bounds and uses the smallest depth in the tail.

Hence the entire recovery argument in Section~\ref{sp:correlation} applies under
\[
 L\le c g_p/(\log n)^2,
\]
which is the small-loss assumption making the residual sufficiently small. With a sufficiently small absolute constant it yields
\[
 \|Z\|_\ell^2\ge c'n^2/p^2,
\]
by quadratic-feature recovery and subtraction of the cubic correction. Those arguments used the power-law hypothesis only to obtain a small residual, now supplied directly. The equal-row contribution remains of order at most $n$.

Let $C_1$ be a fixed positive absolute logarithmic exponent. For an ordered pair of regular block widths $h,l$, the two-index-exchange estimate gives an absolute contribution at most
\[
 (\log n)^{C_1}\frac{nL}{\sqrt p}\frac{(hl)^{1/4}}{\sqrt{g_hg_l}}.
\]
This bound substitutes the two coefficient second moments into the bilinear norm estimate, whose prefactor is $p\Lambda(M)$, and uses the bounded map to $s$. This exponent is fixed independently of the profile and of later logarithmic choices. For a final-block factor use $h_*^{1/4}/\sqrt{g_m}$ as bounded above.

For every rank in the tail, $g_q\ge R_p(g)\sqrt q$ by the defining minimum. Each regular-block factor of width to the one-quarter power divided by square-root depth is consequently at most $R_p(g)^{-1/2}$. The final-block factor is bounded by this quantity times the absolute constant just displayed. Let $C_2$ be a fixed positive absolute exponent large enough to absorb the pair count. Summing the logarithmically many ordered pairs therefore gives
\[
 \|Z\|_\ell^2\le Cn+(\log n)^{C_2}\frac{nL}{\sqrt p\,R_p(g)}.
\]
The first term is the equal-row estimate. The second applies the preceding factor bound to every pair and absorbs their number into the fixed logarithmic exponent $C_2$. A zero tail minimum gives a trivial lower bound, so division is needed only when it is positive.

Choose an absolute exponent $C_3$ larger than $C_2$. If also
\[
 L\le c''nR_p(g)/(p^{3/2}(\log n)^{C_3}),
\]
this additional small-loss assumption makes the second upper-bound term smaller than half the recovered lower bound, for a sufficiently small constant $c''$. The first term is smaller as well, because the dimension lies below the square root by a logarithmic factor. The two small-loss assumptions cannot both hold. Taking the smaller threshold gives
\[
 L\gtrsim_{\log}\min\{g_p,nR_p(g)/p^{3/2}\}.
\]
The comparison absorbs the two fixed logarithmic divisors. Dimensions with zero depth satisfy it trivially. Maximizing over dimensions on the common event and minimizing over functionals proves the expected-objective lower bound. Restricting the feasible set proves it for the formulation with multipliers.
\end{proof}

\subsection{Profiles that cross the square-root growth rate}\label{sp:mixed}
A single growth exponent is unnecessary. The relevant question is whether the ratio of depth to square-root rank can drop far below both endpoints of a tail. Let $p_-$ and $p_+$ be the smallest and largest ranks in $\mathcal P_n$, respectively. For admissible $p$ write $b_p=K\sqrt{n/p^3}$ for the residual cost in the expected-objective construction. Define
\[
 H=\max_{p\in\mathcal P_n}\min\{g_p,b_p\}.
\]
This is the largest lower bound obtainable by balancing the two endpoint costs. Both the maximum and the minimum concern the realized profile.

\begin{cor}[A sufficient condition for matching bounds]\label{sp:crossing}
Suppose positive ordered depths satisfy, with a common factor $L\ge1$ bounded by a fixed power of $\log n$,
\begin{equation}\label{sp:novalley}
 R_p(g)\ge L^{-1}\min\{g_p/\sqrt p,K/\sqrt n\}
       \quad(p\in\mathcal P_n),\qquad
 g_{p_{\rm ex}}\le L g_{p_+}.
\end{equation}
The first requirement controls interior minima on each tail. The second limits the cost of passing across the logarithmic gap to exact support. Then in either frame model, simultaneously for all such profiles,
\[
 -B_4(A)\asymp_{\log}H\asymp_{\log}\mathcal U_n(g).
\]
If in addition $g_{p_{\rm ex}}\lesssim_{\log} H$, the same conclusion holds for the loss with multipliers.
\end{cor}
\begin{proof}
For every admissible rank, the first hypothesis gives
\[
 \frac{nR_p(g)}{p^{3/2}}
 \ge L^{-1}\min\{ng_p/p^2,b_p\}
 \ge L^{-1}\min\{g_p,b_p\}.
\]
The first inequality scales the two endpoints and the second uses $p\le\sqrt n$. Hence the general converse gives at least $H/L$ up to logarithmic factors.

For the reverse direction consider the first admissible rank $j$ with $g_j\ge b_j$. If there is none, $H=g_{p_+}$ by monotonicity, so exact support suffices by the second hypothesis. If $j=p_-$, the bound $K$ suffices because $H\ge b_{p_-}$ and $K/b_{p_-}=p_-^{3/2}/\sqrt n$ is at most a power of $\log n$ by the lower endpoint. Otherwise use the construction at $j-1$. Its cost is at most
\[
 g_{j-1}+b_{j-1}\le 2b_{j-1}\le 2^{5/2}b_j\le 2^{5/2}H .
\]
The first bound uses minimality of $j$, the second the ratio of consecutive residual costs, and the last the defining maximum at $j$. This argument allows a large jump in the depth at the crossing. To see directly that $H\le\mathcal U_n(g)$, fix any construction rank $p$. Terms of the maximum through $p$ are bounded by $g_p$, and later ones by $b_p$. Both $K$ and $g_{p_{\rm ex}}$ also bound every term by monotonicity. Finally exact support proves the localized conclusion under the additional comparison.
\end{proof}

For example, let $a,b$ be fixed with $0<a<1/2<b<1$, and choose any integer breakpoint $m$ between one and $n$. Consider
\[
 g_j=\begin{cases}
 (m/n)^a(j/m)^b,&1\le j\le m,\\
 (j/n)^a,&m<j\le n .
 \end{cases}
\]
The normalization joins the two powers continuously. The ratio $g_j/\sqrt j$ first increases and then decreases, so its minimum on any tail is at an endpoint. The depth ratio across the gap to exact support is at most $(p_{\rm ex}/p_+)^b$, a logarithmic power. Thus the corollary applies uniformly even if the breakpoint depends on the frame. In particular, when both pieces span polynomial ranges of ranks, neither one-sided exponent hypothesis below need hold. Reversing the two exponents can create a low interior minimum, which is why the full tail ratio in Theorem~\ref{sp:generaltheorem} is useful.

\subsection{Matching bounds under controlled growth}\label{sp:regular}
The general bounds match for profiles whose growth stays on one side of the square-root law. Fix positive constants $c_*,C^*$ and real exponents $\alpha,\beta$. For integer ranks $p$ and $q$ in the ordered range below, assume the depths are positive and obey
\[
 0<\alpha\le\beta<1,\qquad
 c_*(q/p)^\alpha\le g_q/g_p\le C^*(q/p)^\beta
       \qquad(1\le p\le q\le n).
\]
These two-sided estimates compare each pair of ordered ranks using fixed exponents strictly between zero and one. Constants below may depend on these four fixed parameters.

\begin{cor}\label{sp:regularcor}
If $\beta<1/2$, the upper growth restriction below the square-root law, then
\[
 -B_4(A)\asymp_{\log}\min_{p\in\mathcal P_n}
                  (g_p+g_n\sqrt{n/p^3})
\]
with high probability. The comparison balances increasing prefix depth and decreasing residual cost in Theorem~\ref{sp:generaltheorem}.
If $\alpha\ge1/2$, the lower growth restriction at or above that law, put $s_n=\lfloor\sqrt n\rfloor$, defining the integer square-root rank. Then
\[
 -B_4(A)\asymp_{\log}-B_4^{\rm loc}(A)\asymp_{\log}g_{s_n}.
\]
The first and second comparisons use the general converse below the square-root rank and exact support above it; the growth hypotheses bound the effect of their logarithmic separation.
\end{cor}
\begin{proof}
First suppose the upper exponent is below one half. The upper growth hypothesis from a tail rank to $n$ gives
\[
 \frac{g_q}{\sqrt q}\ge\frac{g_n}{C^*\sqrt n}(n/q)^{1/2-\beta}
       \ge\frac{g_n}{C^*\sqrt n},
 \qquad R_p(g)\le g_n/\sqrt n.
\]
The first inequality rearranges that hypothesis and divides by square-root rank. The second uses the positive exponent and the upper bound on the rank. The final inequality uses the last rank as a candidate in the defining minimum. Thus the converse is the supremum of the minimum of the depth and residual cost, up to constants and logarithms.

At the lower admissible endpoint the depth divided by $g_n$ is at most a constant times its relative rank raised to $\alpha$, by the lower growth hypothesis. It is polynomially smaller than the residual cost. At the upper endpoint the depth divided by $g_n$ is at least a constant times its relative rank raised to $\beta$, by the upper growth hypothesis. Since this exponent is below one half, the depth is polynomially larger than the residual cost. Let $p_*$ be the first admissible integer rank where the increasing depth reaches the decreasing cost. The upper growth hypothesis bounds the depth's adjacent-rank jump by a constant, while the residual changes by a bounded factor. In the next display, the unadorned comparison permits constants depending only on the fixed growth parameters. Therefore
\[
 g_{p_*}\asymp g_n\sqrt{n/p_*^3}.
\]
The comparison follows from the first-crossing property and these adjacent-rank bounds. At this rank the converse and construction have the same order. At a smaller rank the residual cost is at least its value at the crossing; at a larger rank the depth is at least its crossing value. This proves the asserted minimum formula. Exact support cannot improve that order because its rank exceeds the crossing rank, and the trivial alternative is also no smaller.

Now suppose the lower exponent is at least one half. The lower growth hypothesis gives
\[
 \frac{g_q}{\sqrt q}\ge c_*\frac{g_p}{\sqrt p}(q/p)^{\alpha-1/2}
                 \ge c_*\frac{g_p}{\sqrt p}.
\]
The first inequality divides that hypothesis by square-root rank. The second uses the nonnegative exponent and ordered ranks. At the largest admissible integer dimension, the second term in the general converse's minimum is at least a constant times the depth multiplied by $n/p^2$. This ratio exceeds a fixed logarithmic power there, so the converse bounds the loss below by that depth up to logarithms. The upper growth hypothesis compares this depth to $g_{s_n}$ within a logarithmic factor. Exact support supplies the localized upper bound at $p_{\rm ex}$, whose depth is also at most a logarithmic factor times $g_{s_n}$. The expected-objective relaxation lies between the two bounds.
\end{proof}

Power laws have equal lower and upper growth exponents. The first regime therefore reproduces the balancing exponent in Theorem~\ref{c:profilethm}; the second reproduces its square-root regime, including the multiplier-constrained conclusion. Corollary~\ref{sp:crossing} additionally covers a change from faster to slower growth across the square-root law. For slower profiles, optimizing the spectral cutoff alone does not close the remaining localized gap.

\subsection{Parameter compatibility and perturbations}\label{sec:parameters}
Let $B_*$ be a fixed positive exponent dominating the finitely many logarithmic losses in the spherical tensor bounds, the Gram and cross-block estimates, the two-block Gaussian bound including $K_1$, the feature-concentration requirement, and the exact-support exponent $A_0$. Fix it before selecting any dimension or profile. The proofs of the norm bounds allow their logarithmic thresholds to be increased, so one common such exponent exists. No numerical optimum for it is asserted. A common explicit hierarchy is
\[
 J_1=B_*+4,\qquad J=2B_*+12,\qquad C_*=10B_*+100.
\]
The equalities choose the fourth-moment coefficient exponent, the residual exponent, and the dimension-separation exponent, respectively. In the general converse take its final loss divisor exponent to be $B_*+4$, enlarging $B_*$ first to dominate the preceding bound's exponent. Increase the projector theorem's dimension-separation exponent to $C_*$ if needed. The elementary margins are
\begin{align*}
 J-B_*&=B_*+12>0,\\
 3J-J_1-B_*&=4B_*+32>0,\\
 2J-J_1-B_*&=2B_*+20>0,\\
 C_*-J&=8B_*+88>0.
\end{align*}
The first equality substitutes the residual choice, and its strict inequality follows from positivity of $B_*$. The second equality substitutes both moment exponents; its strict inequality supplies the multiplier construction's cubic residual budget. The third equality makes the same substitution for the expected-objective repair; its strict inequality supplies that repair's quadratic budget. The last equality compares the dimension and residual exponents; its strict inequality makes both residuals vanish at the lower admissible endpoint. The exact-support condition holds because twice $C_*$ exceeds $A_0$, and quadratic-feature conditioning holds because the inverse-logarithmic dimension reserve has exponent twice $C_*$. These consequences use the defining domination property of $B_*$.

The choice of $B_*$ also covers Lemma~\ref{lem:negative-trace}. For the Haar positive-correction result, intersect its event with the tensor, Gram, row-length, and simultaneous-prefix events. For each dimension its Frobenius estimate has failure probability at most a constant divided by $n$, by the variance calculation. There are at most $\sqrt n$ dimensions in the correction range, so a union bound still gives vanishing failure probability. All subsequent correction inequalities are deterministic on this event: no union over residual scales, mixing weights, or correction functionals is needed. For the spectral conclusions, the separate simultaneous-prefix event is transferred by its polynomial tests under the stated smoothing hypotheses. The profile and its cutoff are selected only after that event; no transfer of the positive-correction obstruction is asserted.

The extra parameter margins for positive corrections are
\[
 J_1-B_*=4>0,\qquad C_*-B_*>0,
 \qquad (p^2+p^4+np)(\log n)^{2B_*}=o(n^2).
\]
The first equality substitutes the hierarchy and its inequality is numerical. The second follows from the definition of $C_*$. For the last relation the fourth-power term has logarithmic saving $4C_*-2B_*$ at the upper cutoff, while the other two terms have polynomial savings. These margins justify the constrained negative trace and all three error ratios in Proposition~\ref{prop:positive-repair}.

For a prescribed fixed failure exponent, choose the Gaussian moment constants first, then enlarge $B_*$ to cover their fixed logarithmic losses. The nonnegative failure polynomials use a sufficiently large fixed multiple of $\log n/\log\log n$ as their trace order. Their Gaussian second norms can therefore be made smaller than the inverse of the total polynomial number of tests by an arbitrary fixed power. Increasing that fixed multiple does not change the order of the angular factor budget. This order of choices makes the simultaneous-prefix event and the moment constructions compatible.

To verify the absorption estimates, let $L_*$ be an exponent for the tensor, Gram and cross-block losses, bounded by the chosen $B_*$. The explicit hierarchy gives a positive margin in each inequality below. The definitions of $\delta$ and $M$ then give
\[
 \frac{(1+M)(\log n)^{L_*}\rho_0^2}{\delta^2}
 = (\log n)^{L_*-2J}\rho_0^{2/3}
       +(\log n)^{J_1+L_*-3J}=o(1).
\]
The equality substitutes the residual for the multiplier constraint and fourth-moment coefficient. The final equality follows from the strict exponent choices and the vanishing fluctuation scale. This absorbs the pair-block error. The cross Gram cost is absorbed because $M$ exceeds a sufficiently large logarithmic factor divided by $\delta$. The same choices make the mixed-block fluctuation negligible compared with $\delta$. Choose the theorem's dimension exponent $C$ larger still to make $\delta$ vanish at the lower dimension endpoint. At the upper endpoint, $n\delta^2$ diverges, which absorbs the isolated fourth moment in the estimate with multipliers.

For the expected-objective repair take $\delta=(\log n)^J\rho_0$, its previously specified smaller residual. Choose $2J$ larger than $J_1+L_*$ and $J$ larger than $L_*$; the first inequality absorbs the terms proportional to $M$ or the inverse residual, and the second absorbs the remaining term. Indeed the repair cost divided by $\delta$ is bounded by a constant times the sum of $(\log n)^{L_*-J}\rho_0$ and $(\log n)^{J_1+L_*-2J}$, both vanishing with these choices. No optimized constant is needed in either construction.

For the spectral converse, the exponent of $n$ in $p$ is strictly between one third and one half when $\gamma$ is below one half. Thus the cubic separator condition eventually holds despite any fixed logarithmic divisor, and quadratic-feature concentration has polynomial slack. In the other regime the square-root choice has the required inverse-logarithmic slack by the choice of $C_*$. The two-block logarithmic losses are fixed before $C_*$, so the contradiction in \eqref{sp:upperZ} is compatible with all previous conditions. For each fixed exponent strictly between zero and one half, the expected-objective balancing dimension and its logarithmically reduced counterpart both lie in $\mathcal P_n$ eventually, since their polynomial exponent lies strictly between one third and one half. The same holds for the multiplier construction when the exponent is strictly below one third. Taking $K_0=C_*$ identifies both exact-support dimensions, so only one exact-support test is needed. Finally all polynomial tests have degree smaller than a fixed multiple of $\log n/\log\log n$, whereas the available angular degree is at least a positive constant times $\log n$; hence smoothing uses a strictly sufficient degree budget.

For completeness, both relaxation values are Lipschitz in the operator norm of the objective matrix. If $E_A$ is a symmetric perturbation, then
\[
 |B_4(A+E_A)-B_4(A)|\le\|E_A\|,
 \qquad |B_4^{\rm loc}(A+E_A)-B_4^{\rm loc}(A)|\le\|E_A\|.
\]
The first inequality follows by bounding the perturbed quadratic form by its operator norm times Boolean normalization. The second multiplies the same positive-semidefinite comparison by every permitted affine linear square. The comparison works in both directions. The spectral conclusions therefore persist whenever the perturbation norm is asymptotically smaller than the proved lower loss scale, including an additional fixed negative power of $n$ beyond $n^{-\nu(\gamma)}$. This allows depth perturbations depending on the full frame.

\section{Further questions}
The two objective formulations have different proved quantitative guarantees between cube-root and square-root dimensions. The expected-objective repair mixes with independent signs, whereas the objective with affine-square multipliers requires control of every residual second moment. The positivity budget in Table~\ref{tab:positivity} identifies the loss in the present construction. Proposition~\ref{prop:positive-repair} gives a matching obstruction for the specified family and positive corrections of at most half the total weight. A different choice of fourth moments could still improve the localized rate. A converse for unrestricted feasible functionals remains open.

The critical dimension window and the optimal certificate constant also remain open. The scalar calculation in Section~\ref{sec:certificate} determines the best constant obtainable from its two displayed inequalities. It does not establish an attaining Boolean moment functional. Removing logarithmic factors would require sharper concentration and repair estimates at the transition, together with their common-event probability bounds.

For general ordered depths, Theorem~\ref{sp:generaltheorem} separates a constructive prefix bound from a converse that retains the smallest depth-to-square-root-rank ratio in the tail. Corollary~\ref{sp:regularcor} identifies two broad classes where these quantities agree up to logarithms. Corollary~\ref{sp:crossing} permits a change between the two growth regimes. An interior minimum far below both endpoints of a tail may still require a different allocation of residual mass. The example uses an alphabet growing with the required degree and a fixed positive Gaussian smoothing variance. Its exact moment matching supplies the input hypothesis, and leaves open extensions to fixed non-Gaussian entry laws that do not meet the discrepancy hypothesis.

\appendix
\section*{Proofs of the two companion inputs}
The first three appendices reproduce the smoothing and angular comparison arguments and the exact-support construction from the accompanying manuscript~\cite{companion}, with their needed dependencies. The exact-support proof is specialized to degree four. Each appendix uses the local notation declared there. Appendices~\ref{app:tensor} and~\ref{app:positive} give the tensor estimates and positivity argument for the subspace construction.

For the first two appendices, $n$ is the matrix dimension, $Q$ is the normalized Gaussian orthogonal ensemble law, $P$ is an arbitrary input law, and $Y$ has law $P$. Let $W$ have law $Q$ independently of $Y$. Fix a correlation $\rho$ strictly between zero and one and put
\[
 A=\rho Y+\sqrt{1-\rho^2}\,W.
\]
The equality defines the smoothed matrix in the appendix notation. The positive integer $D$ is the input moment degree. The quantity $\chi_D$ is the discrepancy of Section~\ref{c:profile}, using reference law $Q$ in place of $Q_0$; its tested moments are assumed to exist. Unsubscripted vector and matrix norms are Euclidean and operator norms, respectively. The symbol $\G$ denotes a good event determined by the input. Positive constants denoted by $c,C$ and indexed variants may change, with dependence on the fixed correlation allowed. An index on a vector, matrix or tensor ranges over its corresponding coordinate set. Indices of polynomial sequences are nonnegative integers unless a positive range is specified. The notation $\tr$ is the unnormalized trace, and subscripts $\op$ and $\F$ indicate the operator and Frobenius norms.

\section{When smoothing controls higher degrees}\label{auxa:sec:smooth}
Let $X$ be a real symmetric matrix of dimension $n$, and let $k$ be a nonnegative integer. Matrix powers below have nonnegative integer exponents $b$, and their indices $i,j$ belong to $\{1,\ldots,n\}$. We consider linear combinations of products of at most $k$ matrix-power entries $(X^b)_{ij}$ and any number of trace factors $\tr X^b$. Count total degree in the entries of $X$ before evaluation. Coefficients and index choices are arbitrary. In the expansion of a matrix-power entry, the two endpoint indices remain unsummed; a trace sums those endpoints as well.

\begin{thm}[Smoothing for products of matrix-power entries]\label{auxa:smooth}
Fix $0<\rho<1$. There are constants $a_1,b,c,C>0$ and, for each dimension $n$ and input degree $D$, a measurable set $\G=\G_{n,D}$ of matrices such that the following holds. Set $d=\min\{\lfloor D/8\rfloor,\lfloor n^{a_1}\rfloor\}$, and suppose $d\ge C\log n$ and $\chi_D\le1$. Then $P(\G^c)\le e^{-bd}$ by the trace and coordinate moment tests in Section~\ref{auxa:sec:smooth}. For every polynomial $F$ of degree at most $n^{a_1}$ with at most $k$ matrix-power factors, where $k\le cd/\log n$,
\begin{equation}\label{auxa:smoothineq}
 \left|\E[\one_{\G}(Y)F(A)]-\E_Q F\right|
      \le (\chi_D+e^{-bd})\norm{F}_{L^2(Q)} .
\end{equation}
The proof separates low, intermediate and high Gaussian degrees. The lower bound on $d$ pays for the union bounds, and the restriction on $k$ lets the smoothing decay absorb the number of exposed indices. The cost of the exceptional event enters only once.

The set is common to all these polynomials. Independent auxiliary randomness is allowed by averaging the polynomial first and using Jensen's inequality. The restriction to $\G$ is essential in this argument since high moments on exceptional inputs need not be controlled.
\end{thm}

\subsection{Trace coordinates}
Let $T_j$ and $U_j$ be the first- and second-kind Chebyshev polynomials, respectively, and let $x$ be their real scalar argument. Write $\tau=n^{-1}\tr$, $V_j(x)=U_j(x/2)$, $C_j(x)=2T_j(x/2)$ for their matrix-scaled versions, $V_0=1$, $V_{-1}=0$. For $j\ge1$, $C_j=V_j-V_{j-2}$ by the standard first- and second-kind Chebyshev identity at the rescaled argument. Define $u_j,z_j$ for positive integer $j$ and $b_j$ for nonnegative integer $j$ by
\[
 u_j=\tr C_j(X)+n\one_{j=2}-\one_{2\mid j},\qquad
 z_j=\frac{u_j}{\sqrt{2j}},\qquad b_j=\tr V_j(X)-n\one_{j=0}.
\]
The first equality defines the trace coordinate with its explicit semicircle and order-one shift. Its indicator selects the second trace, the only positive-order first-kind trace with a nonzero semicircle mean. The next equality defines its Gaussian normalization. The last definition subtracts the semicircle contribution to the second-kind trace. This is not exact Gaussian expectation centering. The last indicator selects its constant polynomial, the only second-kind polynomial with nonzero semicircle mean.

In particular $b_0=0$ because the trace of the identity is the dimension, and $b_j$ for $j>0$ is the sum of $u_i+\one_{2\mid i}$ over positive $i\le j$ of the same parity. Let $\He$ denote the probabilists' Hermite polynomials, and let $m$ be a sequence of nonnegative integer multiplicities with finite support. Define
\[
       h_m=\prod_{j\ge1}\frac{\He_{m_j}(z_j)}{\sqrt{m_j!}},
       \qquad |m|_*=\sum_{j\ge1}j m_j ,
\]
The first equality defines the normalized Hermite product. Its product runs through all positive trace orders. The second equality defines the weighted degree. Its sum uses the same positive orders, weighted by their multiplicities.

Only finitely many factors differ from one by the finite-support convention.

The Gaussian chaos of order $j$ is the span of products of one-dimensional Hermite polynomials of total degree $j$ in standardized independent entries. Denote orthogonal projection onto it by $\Pi_j$.

Let $\mathcal{L}$ be the Ornstein--Uhlenbeck generator for $Q$, normalized to act as $-j$ on its $j$th Gaussian chaos. For real scalar polynomials $f,g$ in the matrix entries, write $\Gamma(f,g)=(\mathcal{L}(fg)-g\mathcal{L} f-f\mathcal{L} g)/2$. Use the Kronecker symbol $\delta_{ab}$ for the indicator that its two coordinate indices coincide. For the matrix entries
\[
 \Gamma(X_{ab},X_{cd})=n^{-1}(\delta_{ac}\delta_{bd}+\delta_{ad}\delta_{bc}).
\]
The equality follows by applying the Gaussian covariance bilinear form to two matrix coordinates: the two Kronecker-delta terms are the two possible orientations of a symmetric matrix entry.

For a correlation parameter $\eta$ between zero and one, write $T_\eta$ for Gaussian averaging: it sends a function $f$ to the function of $X$ given by the expectation of $f(\eta X+\sqrt{1-\eta^2}W)$ over an independent matrix $W$ with law $Q$. Conditional Gaussian averaging multiplies $\Pi_j$ by $\eta^j$, since the Hermite basis diagonalizes that averaging operator.

\begin{lem}[Triangular identities]\label{auxa:tri}
Let $t$ be a nonnegative integer, let $\lambda_1,\ldots,\lambda_t$ be positive integer path lengths, and let $m$ be a finite-support sequence of nonnegative integer trace multiplicities. For positive total weighted degree $j=|m|_*+\sum_{\ell=1}^t \lambda_\ell$, consider the tensor
$H=h_m\bigotimes_{\ell=1}^t V_{\lambda_\ell}(X)$ with $2t$ free matrix indices. There is a finite family of lower-weight tensors $H_\nu$ and real coefficients $c_\nu$, indexed by $\nu$, such that
\begin{equation}\label{auxa:triangular}
       (\mathcal{L}+j)H=n^{-1}\sum_{\nu} c_\nu H_\nu,\qquad
       \sum_\nu |c_\nu|\le (Cj)^C
\end{equation}
The equality follows from the generator product rule and the Chebyshev differentiation identities proved next. The inequality counts the polynomially many contractions and Hermite coefficients at the stated degree.

Here the index $j$ is positive. Each $H_\nu$ has the same number of pairs of free indices, possibly re-paired, allows $V_0=I$, and has weighted degree at most $j-2$. Let $a_2$ be a positive absolute cutoff exponent. Choose $a_2$ small enough that the recursion errors are summable. For a positive integer $J\le n^{a_2}$ and a standard Gaussian scalar $g$, we have the following absolute-moment bound.
\begin{equation}\label{auxa:absmon}
       \left|\E_Q\prod z_i^{m_i}\right|\le 2\prod\E |g|^{m_i}
       \qquad(|m|_*\le J,\ g\sim N(0,1)).
\end{equation}
The moment inequality follows from the stationary recursion and the summable lower-weight errors. The weight restriction limits the recursion to the chosen cutoff. The auxiliary scalar has the standard Gaussian law, which supplies the comparison moments.

\end{lem}
\begin{proof}
Let $t$ be a formal generating-function variable. For a symmetric matrix direction $H$, use $\dd V_j[H]=\sum_{a+b=j-1}V_a H V_b$ (by differentiating the matrix generating function term by term; the two remaining powers have the original degree minus one), from the generating function $(1-tX+t^2)^{-1}$, and $C'_j=j V_{j-1}$ by differentiating the rescaled first-kind Chebyshev polynomial. In the next identities, every second-kind polynomial is evaluated at the same matrix $X$. With negative-index sums empty, differentiation gives
\begin{align*}
 \mathcal{L}\tr C_j
 &=-j\tr(XV_{j-1})+
 \frac jn\sum_{a+b=j-2}\big(\tr V_a\tr V_b+\tr(V_aV_b)\big),\\
 \Gamma(\tr C_i,\tr C_j)&=2ij\,\tau(V_{i-1}V_{j-1}),\\
 \mathcal{L} V_j&=-XV'_j+\frac2n\sum_{a+b+c=j-2}
       \big(V_a V_c\tr V_b+V_aV_bV_c\big).
\end{align*}
The first equality applies the Gaussian generator to the trace polynomial. The first convolution enumerates powers left after two derivatives. The second equality contracts the two trace gradients using the GOE covariance. The third equality applies the same generator to a matrix entry. Its three-factor convolution again has the degree remaining after two derivatives. The factor two in the matrix-valued second derivative counts the two orders of inserting the differentiation slots. It is essential for the leading Chebyshev action; the remaining terms still carry the inverse-dimension factor and only change the absolute coefficient bound.

The identity
$V_iV_j=\sum_{u=0}^{\min(i,j)}V_{i+j-2u}$ (by the Chebyshev product formula; the sum begins with the uncontracted term) gives
$\tau(V_iV_j)=\delta_{ij}+n^{-1}\sum_{u} b_{i+j-2u}$ by taking the normalized trace and inserting the definition of the centered second-kind traces.
Substitution in the first line gives exactly
\[
 (\mathcal{L}+j)u_j=\frac jn\sum_{a+b=j-2}
       \left(b_a b_b+\sum_{v=0}^{\min(a,b)} b_{a+b-2v}\right).
\]
The outer equality substitutes the generator formulas, the Chebyshev product formula, and trace centering. The first convolution has the degree remaining after two derivatives. The inner sum begins with the uncontracted product term; the deterministic and parity terms cancel.

In the last line $-XV'_j+2\sum_{a+c=j-2}V_aV_c=-jV_j$ (the sum enumerates the powers remaining after two derivatives; the equality follows by differentiating the generating function and comparing coefficients), also from the generating function. The leading scalar action on the $z_i$ is therefore $\sum_i i(\partial_i^2-z_i\partial_i)$, with all remaining terms of order $1/n$ and weight reduced by at least two.

For clarity, a contraction of two open derivatives pairs the two inserted matrix slots in the two possible ways with coefficient $1/n$. For deterministic coefficient matrices $P,Q,R,S$ of dimension $n$ and matrix-coordinate indices $a,b,c,d$, contracting the slots $(P\,\dd X\,Q)_{ab}$ and $(R\,\dd X\,S)_{cd}$ gives
\[
 n^{-1}\big((PR^\top)_{ac}(Q^\top S)_{bd}+(PS)_{ad}(RQ)_{cb}\big).
\]
A contraction with a trace replaces the slot by $2iV_{i-1}/n$ for $\tr C_i$. In the product rule for $\mathcal{L}$ each unordered pair contributes $2\Gamma$. Thus there are no additional free sums producing a factor $n$. Multiplication by $z_i$ and differentiation of a normalized Hermite each give at most two terms with coefficients at most $\sqrt{j+2}$. There are at most $j$ active factors, and each displayed convolution has polynomially many terms of polynomial size. This proves \eqref{auxa:triangular}.

For \eqref{auxa:absmon}, apply stationarity to the ordinary monomial of weight $j$. The leading recursion for its expectation is the sum of the moments with $m_i$ reduced by two, multiplied by $i m_i(m_i-1)/j$. Write $M$ for the sequence of absolute moments of a standard Gaussian scalar. Divide by $\prod M(m_i)$, with $M(k)=\E|g|^k$. Integration by parts gives $M(k)=(k-1)M(k-2)$ for $k\ge2$. Thus the resulting coefficients are nonnegative and sum to at most one. All error terms have smaller weight and change only a bounded number of powers by bounded amounts, hence the total additional absolute coefficient is at most $(Cj)^C/n$ by the Gaussian moment formula. Induction from the constant gives the bound $\prod_{j\le J}(1+(Cj)^C/n)\le2$ after reducing $a_2$. Indeed the logarithm of this product is at most $\sum_{j\le J}(Cj)^C/n$, which tends to zero for sufficiently small $a_2$.
\end{proof}

\subsection{Evaluating a Gaussian chaos}
For $\lambda$ a list of $t$ positive path lengths and $m$ a cycle count vector, put
$H_{\lambda,m}=h_m\bigotimes_i V_{\lambda_i}(X)$ (the tensor product indexed by the path lengths and trace multiplicities). A coefficient tensor on the $2t$ endpoints has zero traces if summing over equal values in any pair of slots gives zero. We use the ordinary Euclidean tensor inner product.

\begin{lem}[Coefficient bound]\label{auxa:coeff}
Let $f$ be the $j$th chaos projection of a polynomial with at most $k$ matrix-power factors, $j\le n^{a_2}$ (the degree range where injective labelings retain a constant fraction of the coefficient mass), with $a_2$ reduced if necessary. The following sums run over sorted lists $\lambda$ of positive path lengths and finite multiplicity sequences $m$ whose combined weighted degree is $j$. The list length $t$ is at most $k$. There exist coefficient tensors $T_{\lambda,m}$ with two slots per path, traceless and invariant under path reversal and permutation of equal-length paths, such that
\[
       f=\sum_{\lambda,m}\langle T_{\lambda,m},\Pi_j H_{\lambda,m}\rangle,
 \qquad \sum_{\lambda,m} n^{-t}\|T_{\lambda,m}\|_{\F}^2\le 2\|f\|_{L^2(Q)}^2 ,
\]
The equality is the decomposition by free tensor indices constructed in the proof. The inequality retains injective labelings and averages the coefficient tensors with zero traces under a common orthogonal rotation.

The stipulated index set accounts for every term in this decomposition; shorter lists arise when a contraction joins paths or closes one into a trace.
\end{lem}
\begin{proof}
\smalltitle{Decompose the endpoint tensors.} The first task is algebraic: write the chaos component in a basis indexed by paths and cycles without losing its endpoint symmetries. Project a monomial to Gaussian chaos by pairing some matrix entries with covariances and Wick ordering the rest. A pairing cuts two edges and joins their ends in one of two ways. The remaining components are paths and cycles, allowing also length-zero components. No new free endpoints appear. At degree $j$ one can replace powers and trace powers by the monic polynomials in $H_{\lambda,m}$ with their indicated normalizations. For arbitrary endpoint coefficients split orthogonally into the common kernel of all pair traces and its complement. The latter is a sum of insertions of Kronecker deltas because the adjoint of a pair trace inserts a delta. Each insertion joins paths or closes one, reducing their number. Iterate and symmetrize. This proves existence.

\smalltitle{Separate the number of endpoints.} Different numbers $t$ of paths give orthogonal sums. Indeed in a Wick inner product all edges are paired across the two diagrams. Each covariance identifies the ends of two edges, with either orientation. Following the resulting identifications gives closed components or chains pairing free endpoints, since each internal vertex has two incident ends. If the numbers of endpoints differ there must be a pair in the same coefficient tensor, which gives zero because every tensor trace vanishes.

\smalltitle{Recover the coefficient norm.} Fix the number $t$ of paths. Keep only monomials whose $j+t$ path and cycle vertices all have distinct labels. Their edge multisets determine the component lengths, and no assignment with a vertex identification at this same $t$ can give such a multiset. These are orthogonal coordinates in the independent-entry Hermite basis. For a real number $v$ and a nonnegative integer $a$, write $(v)_a$ for the product of the $a$ successive factors starting at $v$ and decreasing by one, with the empty product equal to one. For each type the contribution is at least
\[
       n^{-t}\,\frac{(n-2t)_{j-t}}{n^{j-t}}
       \sum_{\text{distinct }i_1,\ldots,i_{2t}} |T_{\lambda,m}(i_1,\ldots,i_{2t})|^2 ,
\]
The notation in the numerator is the falling factorial just defined. To see the factors, the $j-t$ nonendpoint vertices can be assigned injectively after the endpoints. Every ordinary edge has variance $1/n$. A cycle of length $i\ge3$ (the range of cycles with distinct edge occurrences) has $2i$ orderings giving the same monomial, a doubled edge has two orderings and Hermite variance factor $2$, and a loop has variance $2/n$. This cancels the $2i$ in the squared normalization. Permuting identical cycles cancels $m_i!$. The path symmetries can only increase this bound, since the corresponding coefficients are equal.

\smalltitle{Remove dependence on a chosen coordinate basis.} For a fixed type, write $T$ for its coefficient tensor. Apply a common Haar orthogonal rotation to all endpoints, equivalently conjugating $X$, which preserves the norm of $f$. Averaged over this rotation the squared mass on equality of any two particular slots is at most $2\|T\|_{\F}^2/(n+2)$. Indeed the spherical fourth moment gives the sum of $\|T\|_{\F}^2$, its inner product with the slot swap and the squared pair trace, divided by $n+2$; the last term is zero. A union bound loses $O(t^2/n)$, and the falling factorial loses $O(j^2/n)$. This proves the claim.
\end{proof}

\begin{lem}[Two evaluation bounds]\label{auxa:eval}
Fix $0<s<1$ (positivity permits weighted Hermite products; the upper bound gives geometric decay). Choose a sufficiently small positive spectral margin $\eta_s$, depending on $s$. For a chaos $f$ as in Lemma~\ref{auxa:coeff} of order $j\ge1$ and any $Y$ with $\opnorm{Y}\le 2+\eta_s$,
\begin{equation}\label{auxa:evalgood}
 |f(Y)|\le \norm{f}_{L^2(Q)} n^{Ck}
  \exp\left(C_s+C\sqrt j\log(2j)+C\sum_{i=1}^j s^{2i}z_i(Y)^2\right)s^{-j}
 \quad (j\ge1).
\end{equation}
The bound combines the coefficient estimate, Mehler identity, and spectral Chebyshev estimate. The sum starts at the first nonconstant trace coordinate. The final restriction excludes the constant chaos, whose bound is immediate from its constant value.

For $\chi_D\le1$ and $8j\le D$, without any restriction on $Y$,
\begin{equation}\label{auxa:evalglobal}
 \E_P |f(Y)|\le \norm{f}_{L^2(Q)}
        n^{C(k+1)}\exp\left(C\sqrt j\log(2j)\right).
\end{equation}
The inequality uses nonnegative polynomial majorants of degree within the assumed moment bound, as constructed below.
No pointwise restriction on the input is used.

Both hold up to an absolute positive power of $n$.
\end{lem}
\begin{proof}
For a real scalar $x$ and a real correlation parameter $v$ of absolute value strictly less than one, the normalized one-variable Mehler identity gives
\[
 \sum_{m\ge0} v^{2m}\He_m(x)^2/m!
  =(1-v^4)^{-1/2}\exp\big(v^2 x^2/(1+v^2)\big).
\]
The sum includes every nonnegative Hermite order. The equality is Mehler's identity at the squared correlation parameter.

With $v=s^i$ (the geometric weight assigned to trace order $i$), multiplying the square roots bounds the weighted product $s^{|m|_*}|h_m|$ by the exponential in \eqref{auxa:evalgood} without the partition-count term. For the nonnegative integer power $a$, define $\theta$ as the inverse hyperbolic cosine of the larger of one and half the operator norm of $Y$. Also $s^a\opnorm{V_a(Y)}\le C_s$ (because the geometric factor dominates the Chebyshev growth on the assumed spectral interval) for all $a$, by the elementary Chebyshev bound
$\opnorm{V_a(Y)}\le (a+1)e^{a\theta}$, which follows from the scalar Chebyshev formula and spectral decomposition. It follows that $H_{\lambda,m}$ has Frobenius norm at most $(C_s\sqrt n)^t s^{-j}\exp(C_s+C\sum_{i\le j}s^{2i}z_i^2)$.

For the second estimate we need a polynomial majorant that is integrable from the given moments. For $m\ge1$ (the nonconstant Hermite orders; the constant polynomial needs no majorant),
\begin{equation}\label{auxa:majorant}
   |\He_m(x)|/\sqrt{m!}\le C(m+1)^2
       \sum_{a=0}^m \frac{x^{2a}}{4^a a!}.
\end{equation}
The inequality follows from Mehler's identity with a parameter chosen separately in the two scalar ranges below. The sum starts with the constant term and stops at the Hermite order.

Interpret the minimum in the following formula as one when its scalar argument vanishes. Put $v=\frac{m}{m+1}\min(1,4m/x^2)$ (the chosen Mehler parameter balances its geometric prefactor and exponential term) in Mehler. Use $v^2/(2+2v^2)\le v/4$ because the square of the difference between the parameter and one is nonnegative, and the parameter is nonnegative. If $x^2/4\le m$ (the range where the truncated exponential contains its largest term), the sum dominates $e^{x^2/4}/(C\sqrt{m+1})$ by its term at $\lfloor x^2/4\rfloor$ and Stirling's bound. Otherwise its last term dominates $(ex^2/(4m))^m/(C\sqrt{m+1})$. These bounds imply \eqref{auxa:majorant}.

Let $g$ be a standard real Gaussian in the following scalar moment estimates. Multiplying the majorants gives a nonnegative polynomial $B_m$ of degree at most $2|m|_*$ in $Y$. Its $L^2(Q)$ norm is at most $\exp(C\sqrt j\log(2j))$. Indeed \eqref{auxa:absmon} compares its square with the same expression on independent standard Gaussian coordinates up to a factor two, and $\sqrt{\E g^{4a}}/(4^a a!)\le C$ by Stirling's estimates for the factorial and the even Gaussian moment. At most $\sqrt{2j}$ distinct indices are active. For $A_0=\sum \lambda_i\ge1$, $e^{A_0\theta}\le 1+\tr(C_{A_0}(Y)^2)$ where the trace is taken after squaring the matrix. This follows from the additive constant and nonnegativity when the growth parameter vanishes, and by the extreme-eigenvalue hyperbolic bound when it is positive. The latter polynomial has $L^2(Q)$ norm $O(n)$ by $C_a^2=2+C_{2a}$ (by the double-angle identity for the first-kind Chebyshev polynomial) and \eqref{auxa:absmon}. To avoid needing fourth norms of $B_m$, apply \eqref{auxa:absmon} to the product of $B_m^2$ and the square of $1+2n+\tr C_{2A_0}$. Replace any negative scalar coefficients by absolute values. On independent Gaussians the extra linear coordinate costs at most $O(n+j^2)$ in the $L^2$ norm, using $\E g^{2a+2}=(2a+1)\E g^{2a}$ (by integration by parts in the standard Gaussian density) term by term. For $A_0=0$ (the constant-path case, for which the majorant is one) use one. Thus $\E_P\|H_{\lambda,m}\|_{\F}$ is bounded by
$n^{C(t+1)}\exp(C\sqrt j\log(2j))$, using the defining moment bound on this majorant. The same estimates allow zero-length paths. More explicitly, when the total open length is positive, a majorant for the tensor norm is
\[
 n^{t/2}\prod_{i=1}^t(1+\lambda_i)\ B_m(Y)
 \bigl(1+\tr(C_{A_0}(Y)^2)\bigr).
\]
The product bounds the path norms after extracting the exponential growth, and the last factor absorbs that growth. Its degree together with $B_m$ is at most $2(A_0+|m|_*)=2j$, while the null second norm uses weight at most $4j$. We decrease the admissible exponent for $j$ so that this larger weight lies within \eqref{auxa:absmon}.

It remains to pass both estimates to the projection $\Pi_j$. From \eqref{auxa:triangular}, for $l<j$ (this restricts the projection to chaos orders below the tensor weight),
\[
 \Pi_l H=\frac{1}{n(j-l)}\sum_\nu c_\nu\Pi_l H_\nu .
\]
The equality is the lower-chaos projection of the triangular generator identity, using the fact that the generator acts by minus the chaos degree.
\par

Since $H$ has degree at most $j$, subtracting the lower chaos projections gives $\Pi_jH=H-\sum_{l<j}\Pi_lH$. Thus the sum of the norms of all projections of $H$ is at most the norm of $H$ plus $2(Cj)^C/n$ times the maximum of the corresponding sums for lower-weight tensors. This holds pointwise or for expected norms. Iteration costs at most a factor two, using the same upper envelope at weight $j$ and sufficiently small $a_2$. Finally sum the contractions using Lemma~\ref{auxa:coeff}. There are at most $(j+1)^{k+1}\exp(C\sqrt j\log(2j))$ types, since a partition has at most $\sqrt{2j}$ distinct parts. For $k=0$ the harmless polynomial factor is absorbed in the exponential term. This proves both bounds.
\end{proof}

\subsection{Proof of Theorem~\ref{auxa:smooth}}
Choose $\rho<s<1$, and a small fixed $\alpha>0$ to be set below. Let $\eta$ be a sufficiently small positive spectral margin. The good event is
\[
 \opnorm Y\le2+\eta,\qquad
 \sum_{i\le n^{a_1}}s^{2i} z_i(Y)^2\le\alpha d ,
\]
The norm inequality defines the spectral part of the good event. The index bound retains every trace coordinate used by the polynomial expansion. The last inequality defines the trace-energy part of the same event.

Here $\eta$ is chosen sufficiently small within the bound required in Lemma~\ref{auxa:eval}. We first verify $P(\G^c)\le e^{-b_0d}$ (by the norm and trace-moment tests established next) for a fixed $b_0>0$. The norm event follows from $\tr(C_d(Y)^2)$ and Markov's inequality, since its $Q$ second norm is $O(n)$ and one eigenvalue outside the interval gives at least $\exp(c_\eta d)$. Take $d\ge C_\eta\log n$ (this absorbs the dimension factor in the Chebyshev norm test). On the norm event, $s^{2i}|z_i|^2\le Cn^2 s^i$ (by Chebyshev growth on the slightly enlarged spectral interval) after decreasing $\eta$. Thus the sum past $i_0=\lceil C_s\log n\rceil$ is $o(1)$. Below $i_0$ require $|z_i|^2\le c_s\alpha d\,s^{-i}$ (this coordinatewise requirement makes the weighted sum at most its prescribed allowance) with $c_s$ small enough. Let $\beta$ be a small positive moment fraction. For $m=\lfloor\beta d/i\rfloor$, using $\beta>0$ sufficiently small and $d\ge C_{\beta,s}\log n$ (this ensures that the chosen moment order is large enough uniformly below the cutoff),
\[
 P\{|z_i|^2>c_s\alpha d\,s^{-i}\}
 \le 3\left(\frac{4m s^i}{c_s\alpha d}\right)^m
 \le 3\exp(-c_{\beta,s}d).
\]
The event inequality specifies failure of the coordinatewise trace condition. The first probability bound is Markov's inequality with the transferred even moment. The second probability bound uses the geometric decay of the weight and the fact that the product of the trace index and the chosen moment order is a fixed positive fraction of the capped degree.

Here $\E_P z_i^{2m}\le 2(\E_Q z_i^{4m})^{1/2}$ by the definition of the low-degree advantage and Cauchy--Schwarz under the null law and \eqref{auxa:absmon} applies. Choose $a_1<a_2$ so all auxiliary weights are in range, and take the union bound.

Scale $\norm F_{L^2(Q)}=1$ (this normalization is permissible by homogeneity), and put $f_j=\Pi_j F$. Choose a fixed $\theta_0>0$ sufficiently small in terms of $b_0$. In the conditional mean $\sum_j\rho^j f_j(Y)$ split at $\theta_0 d$ and $d$.
\begin{itemize}
\item For $j\le\theta_0d$ removing the good-event indicator costs at most
$e^{-b_0d/2}\sqrt{2}\,3^{\theta_0d/2}$ for the \emph{sum}, by Cauchy--Schwarz, the moment assumption on the square of the sum, and Gaussian hypercontractivity, applied to any scalar polynomial $p$, in the form $\|p\|_4\le3^{\deg(p)/2}\|p\|_2$ (by Gaussian hypercontractivity) \cite{od}. The unrestricted expectation differs from $\E_Q F$ by at most $\chi_D$.
\item For $\theta_0 d<j\le d$, use \eqref{auxa:evalglobal} on absolute values. The sum is at most $e^{-b_1d}$ for $b_1>0$, since $\rho^j$ dominates the subexponential factor and $n^{C(k+1)}$ for $k\le cd/\log n$ (this budget makes the angular dimension factor absorbable in the smoothing decay) and sufficiently large $d/\log n$.
\item For $j>d$, use \eqref{auxa:evalgood} on $\G$. Here $(\rho/s)^j$ dominates $e^{C\alpha d}$, the partition count and $n^{Ck}$. Choose $\alpha$ first in terms of $\rho,s$, then $b_0,\theta_0$, and finally $c$ small and $C$ large. The geometric tail is at most $e^{-b_2d}$.
\end{itemize}
This proves \eqref{auxa:smoothineq} with a smaller $b$. In particular a nonnegative test of small $L^2(Q)$ norm is small with high probability after smoothing. Nothing in the proof bounds the expectation of a high-degree polynomial on the exceptional set.

\section{From polynomial tests to the entire spectrum}\label{auxa:sec:angular}
Let $\mathcal{A}_k$ be the closure in $L^2(Q)$ of polynomials with at most $k$ matrix-power factors, with no restriction on their total degree. In particular $\mathcal{A}_0$ contains every square-integrable function of the ordered eigenvalues. Indeed ordinary polynomials are dense in Gaussian $L^2$, and averaging over conjugations gives symmetric polynomials in the eigenvalues, generated by power sums. The conditional Gaussian averaging operator with correlation $\alpha$ is denoted by $T_\alpha$.

\begin{thm}[Spectral and angular comparison]\label{auxa:angular}
Fix $0<\rho<1$. There are positive constants $a_4,b,c,C$ such that, for $d_*=\min(D,\lfloor n^{a_4}\rfloor)\ge C\log n$ and $\chi_D\le1$, one can realize the smoothed matrix $A$ with an event $\mathcal{E}$ of probability at least $1-e^{-bd_*}$, common to all $F\in\mathcal{A}_k$, $k\le cd_*/\log n$, such that
\begin{equation}\label{auxa:angularineq}
    |\E[\one_{\mathcal{E}}F(A)]-\E_Q F|
                 \le(\chi_D+e^{-bd_*})\norm{F}_{L^2(Q)}.
\end{equation}
The inequality is the asserted extension of Theorem~\ref{auxa:smooth} to the closure: the proof controls the high-degree tail after an intermediate rigidity event before taking the closure.

Write $\operatorname{Law}$ for the probability distribution of a random object, and let $\Lambda$ denote the full eigenvalue vector in increasing order. Write $d_{\rm TV}$ for total variation distance, the supremum of the absolute difference of probabilities over measurable events. In particular,
\[
 d_{\rm TV}(\operatorname{Law}(\Lambda(A)),\operatorname{Law}(\Lambda(W)))
                 \le\chi_D+2e^{-bd_*}.
\]
The inequality follows by applying the comparison to indicators of spectral events and restoring the exceptional probability. Total variation is the supremum of these event-probability differences.

If $P$ is orthogonally conjugation invariant, the same bound applies to the full matrix laws.
\end{thm}

The event in \eqref{auxa:angularineq} can use intermediate randomness. For the last two statements test indicators of spectral events and then average over Haar rotations, since both invariant laws have the same conditional orbit measure at a given spectrum. When the low-degree advantage decays faster than every inverse polynomial and $D$ is of order $\log^2 n$, the displayed comparison implies superpolynomial decay of the spectral total-variation distance. Even without any invariance, \eqref{auxa:angularineq} covers arbitrary square-integrable spectral weights times products of $k$ entries of eigenprojectors. With simple spectrum each projector is a polynomial in the matrix with coefficients depending on the spectrum, by interpolation. Truncate the coefficients on increasing bounded sets. For each fixed matrix monomial the truncated coefficient can be approximated in $L^2$ of the spectral law weighted by a sufficiently large power of $1+\|W\|_{\F}$. Indeed the symmetrized weighted law has exponential moments, so polynomials are dense by uniqueness of the Fourier transform applied to a function orthogonal to all polynomials. Symmetrize the approximants. This proves the closure assertion. One may truncate the spectral weight as well. Repeated eigenvalues have probability zero under either final law.

\subsection{A rigidity estimate at an intermediate time}
Write $\alpha=\rho^{1/4}$, $\tau_0=1-\alpha^2$, and $Y_0=Y$ (this initializes the increment sequence),
$Y_j=\alpha Y_{j-1}+\sqrt{\tau_0}W_j$ for four fresh GOE matrices. Then $Y_4$ has the law of $A$. Apply Theorem~\ref{auxa:smooth} at correlation $\alpha$ with the original $D$ replaced by $d_*$. Use its event $\G$ and denote the subprobability expectation $\E\one_{\G}(Y)\,\cdot$ by $\E_*$. It follows that for $j=1,2,3,4$ (these are the four intermediate distributions) and all polynomials $P_1$ in the range of that theorem,
\begin{equation}\label{auxa:intermediate}
       |\E_*P_1(Y_j)-\E_Q P_1|
          \le(\chi_D+e^{-b_0d_*})\|P_1\|_{L^2(Q)} .
\end{equation}
The inequality follows by applying Theorem~\ref{auxa:smooth} to the conditional Gaussian average of the test after the first perturbation. That average preserves the path class and contracts its null second norm.

In fact $T_{\alpha^{j-1}}$ contracts the norm and preserves the path and degree bounds by the pairing argument. Let $\theta$ be a positive truncation exponent. In what follows choose
\[
         J=\lfloor n^\theta\rfloor,\qquad
         0<\theta<a_1/10,\qquad 0<a_4<\theta/100.
\]
The equality defines the chaos truncation. The first strict inequality selects a positive truncation exponent. The second keeps all auxiliary trace degrees inside the smoothing theorem. The third selects a positive capped-degree exponent. The last makes the capped degree smaller than the rigidity and truncation scales.

Take $\theta$ smaller as necessary in Lemma~\ref{auxa:tri}. Let $\gamma$ be the vector of semicircle quantiles at $(i-\tfrac12)/n$, sorted increasingly.

\begin{lem}\label{auxa:rig}
Except for subprobability at most $e^{-c_1d_*}$ under $\E_*$,
\[
        \|\Lambda(Y_2)-\gamma\|_2\le R_n:=n^{-1/2+\theta/4}.
\]
The inequality is the rigidity conclusion proved below. The defining equality sets the allowed Euclidean radius; it leaves room between the median rigidity scale and the chaos-truncation scale.

The same bound holds with probability at least $1/2$ for $W$ under $Q$.
\end{lem}
\begin{proof}
Put $h=\theta/20$ and $m=\lceil n^{2a_4}\rceil$. Under $\E_*$ the following bounds on $Y_1$ fail with probability at most $e^{-c_2d_*}$:
\[
 \|Y_1\|_{\op}\le 2+1/\log n,\qquad
   \max_{i\le\lceil\log^2 n\rceil}|z_i(Y_1)|\le n^h .
\]
The first bound follows from the Chebyshev norm test described next. The index restriction is the finite trace range needed for analytic approximation. The second bound follows from the transferred even trace moments described next.

For the first bound use $\tr(C_m^2)$ in \eqref{auxa:intermediate}, whose value on failure grows at least as $\exp(c m/\sqrt{\log n})$. For the second use $z_i^{2m}$ and \eqref{auxa:absmon}, which give failure at most $3(4m/n^{2h})^m$ per coordinate. All degrees fit inside $n^{a_1}$.

Fix a realization with these properties. For any fixed family of functions analytic and uniformly bounded on a common complex neighborhood of $[-2,2]$, its empirical averages over the eigenvalues of $Y_1$ differ from the semicircle integrals by $O(n^{-1+2h})$ uniformly. Indeed expand in Chebyshev polynomials through degree $\lceil\log^2 n\rceil$. Let $w$ be a nonzero complex Laurent variable. Coefficients decay geometrically by the Laurent expansion under $x=w+w^{-1}$ (this substitution writes the Chebyshev expansion in its usual Laurent variable). The slightly enlarged real interval still has a geometric tail, and the retained terms are controlled by the definition of $z_i$.

We use deformed Wigner rigidity in the form of Lee, Schnelli, Stetler and Yau \cite[Corollary 3.4]{lssy}. Conditional on $Y_1$, divide $Y_2$ by $\sqrt{\tau_0}$ and diagonalize its deformation. The limiting deformation is a centered semicircle scaled by $\alpha/\sqrt{\tau_0}$. The preceding analytic estimate gives their deterministic Stieltjes-transform assumption on every compact set away from the support. Their inverse-square integral assumption on the convex hull holds uniformly, since for the limiting semicircle the integral is infinite at every point in its closed support, including the edges. Truncate the integrand by a fixed large constant. Compactness and monotone increase give a uniform lower bound larger than two, first on the limiting interval and then on a small enlargement. Uniform weak convergence for this equicontinuous truncated family gives the required strict bound on the empirical hull. The preceding norm bound ensures containment in that enlargement. The GOE satisfies their real variance and tail assumptions. Let $\widehat{\gamma}$ denote the quantiles of the empirical deformation convolved freely with a semicircle of variance $\tau_0$. The corollary therefore gives, in original units, with probability tending to one,
\begin{equation}\label{auxa:rr}
 |\Lambda_i(Y_2)-\widehat{\gamma}_i|
       \le n^{-2/3+h}\min(i,n+1-i)^{-1/3}
                    \quad\text{for all }i .
\end{equation}
This is the cited deformed-Wigner rigidity inequality after returning to the normalized matrix units. Its hypotheses and the replacement of its comparison quantiles are verified in the surrounding argument.

The assertion is uniform over the fixed inputs above: any violating sequence would itself satisfy those deterministic assumptions with the same convergence bounds. For ordinary GOE rigidity~\cite{eyy}, apply the variance-normalized statement to $\sqrt{n/(n+1)}\,W$. Each row of its variance matrix sums to one. Undoing the scaling costs $O(n^{-1})$ on a bounded spectral interval, which fits in \eqref{auxa:rr} with $\gamma$ in place of $\widehat\gamma$. The deformed theorem uses the original GOE variances $1/n$ and $2/n$ directly~\cite[Definition~2.1]{lssy}.

In either application one may pass from quantiles at $i/n$ to those at $(i-1/2)/n$. Indeed, integrating the inverse-density bound $C\min(t,1-t)^{-1/3}$ over the half cell costs at most $C n^{-2/3}\min(i,n+1-i)^{-1/3}$, also for the two end cells. For the deformed density this bound is uniform by the comparison below. Use rigidity first with exponent $h/2$ so that both the change of convention and the constant in the original units fit inside the exponent $h$.

We include the precision check for replacing $\widehat{\gamma}$ by $\gamma$. Let $\nu_n$ be the empirical measure of $\alpha Y_1$, with limiting semicircle $\nu$ of variance $\alpha^2$. Let $u$ be the real parametrization variable and $y$ the integration variable. Write $s_n(u)$ for the squared height, $E_n(u)$ for the location on the real line, and $\widehat{p}$ for the resulting probability density. The parametrization of free convolution with the semicircle \cite{biane} is
\begin{align}
 \int\frac{\dd\nu_n(y)}{(u-y)^2+s_n(u)}&=1/\tau_0,\nonumber\\
 E_n(u)&=u+\tau_0\int\frac{u-y}{(u-y)^2+s_n(u)}\,\dd\nu_n(y),\qquad
 \widehat{p}(E_n(u))=\frac{\sqrt{s_n(u)}}{\pi\tau_0}.
 \label{auxa:biane}
\end{align}
The first equality characterizes the squared height in the free-convolution parametrization. The second defines its real location map. The third is the density formula for semicircle convolution~\cite{biane}.

The density formula is used where $s_n>0$ (this restricts the parametrization to the interior of the density support). Write $s$ and $E$ for the corresponding limiting height and location functions. In the limit put $a=1+\alpha^2$. The solution for $-a\le u\le a$ is
$s(u)=\tau_0^2(1-u^2/a^2)$ by substitution of the semicircle Stieltjes transform into the height equation and $E(u)=2u/a$ (by the same substitution into the location equation), as follows by inserting the semicircle Stieltjes transform (or using the semicircle convolution identity). All denominators are bounded away from zero on this curve because $a-2\alpha=(1-\alpha)^2>0$ (the equality expands the square using the definition of the endpoint parameter; strict positivity follows because the increment correlation is below one) at its endpoints and $s>0$ (by the explicit height formula away from its endpoints) in its interior. The integrands and their first two derivatives are therefore analytic in $y$ on a common neighborhood for parameters close to the curve, allowing small negative $s$ near its endpoints. The derivative of the first integral in $s$ is strictly negative, uniformly bounded away from zero. The implicit function theorem and the analytic estimate give $C^1$ errors $O(n^{-1+2h})$ for $s_n,E_n$ on a slightly extended interval. The two simple roots move by this order. There are no additional components, by the inverse-square bound throughout the empirical hull and monotonicity outside it.

Align the perturbed roots with $\pm a$ by an affine parameter change. The ratio of the two squared-height functions is $1+O(n^{-1+2h})$ throughout the open interval, by integrating the derivative errors from the nearer root. The derivatives of the location maps have the same relative bound. The two probability densities in the common parameter therefore have ratio $1+O(n^{-1+2h})$. Their quantiles differ by $O(n^{-1+2h})$: the integrated error is bounded by this order times the smaller tail mass, and for the semicircle that mass is comparable to distance from the nearer endpoint to the power $3/2$. For a quantile level $t$ strictly between zero and one, its inverse cumulative-distribution derivative is $O(\min(t,1-t)^{-1/3})$. Mapping back gives $\max_i|\widehat{\gamma}_i-\gamma_i|=O(n^{-1+2h})$ by the uniform implicit-function estimate and the square-root density behavior at the two regular edges.

Squaring and summing \eqref{auxa:rr} now bounds the conditional median distance by $O(n^{-1/2+2h})$. The distance is $\sqrt{2\tau_0/n}$-Lipschitz in the independent standard Gaussian coordinates by Hoffman--Wielandt. Gaussian concentration about a median gives probability at most $2\exp(-c n^{\theta/2})$ of exceeding $R_n$. Combining the exceptional sets proves the lemma.
\end{proof}

\subsection{Controlling the unbounded tail in degree}
Let $\mathcal{H}$ be the event in Lemma~\ref{auxa:rig} for $Y_2$, and set $\mathcal{E}=\{Y\in\G\}\cap\mathcal{H}$. First take $F$ to be an allowed polynomial of arbitrary total degree, with at most $k$ matrix-power entry factors and $\|F\|_2=1$ under $Q$. Write $F_{\le J}=\sum_{j=0}^J f_j$ in Gaussian chaos and $F_{>J}=F-F_{\le J}$. Each $f_j$ is in the space with at most $k$ matrix-power factors by Lemma~\ref{auxa:coeff}, or just its pairing argument and finite dimensionality. For any $X$ satisfying $\|\Lambda(X)-\gamma\|_2\le R_n$ we claim
\begin{equation}\label{auxa:tailspec}
             |T_{\alpha}^2 F_{>J}(X)|\le e^{-c_3 J}.
\end{equation}
The inequality follows from Gaussian contraction of the high-chaos component, comparison of Gaussian transition densities inside the rigidity ball, and the dimension bound for the allowed functions of an orthogonal frame.

Indeed set $h=T_\alpha F_{>J}$, so $\|h\|_2\le\alpha^J$ because the Gaussian semigroup multiplies chaos of each degree by the corresponding power of its correlation. Couple $X$ with $W'$ having the eigenvalues of a GOE matrix conditional on the same rigidity ball, and the eigenvectors of $X$ in corresponding order. For each common rotation $U$, Gaussian change of mean and Cauchy--Schwarz give
\[
 |T_\alpha h(UXU^\top)|^2
    \le \exp(C_\alpha n R_n^2)\,
               T_\alpha(h^2)(UW'U^\top).
\]
The inequality is Cauchy--Schwarz after the Gaussian change of mean; the second moment of the density ratio supplies the exponential factor.

This is the second moment of the Gaussian density ratio, since $\|X-W'\|_{\F}\le 2R_n$ by the triangle inequality for the two spectra in the common rigidity ball. Integrate over Haar $U$ and the auxiliary spectrum. The right side averages to at most $2\exp(C_\alpha n R_n^2)\alpha^{2J}$ by stationarity and Lemma~\ref{auxa:rig}.

For a polynomial with at most $k$ matrix-power factors the function of $U$ on the left before squaring lies in the space of degree at most $2k$ polynomials on the orthogonal group. This remains true for $T_\alpha^2 F_{>J}$ by $L^2(Q)$ approximation: Gaussian transition densities have finite $L^2(Q)$ norm at each fixed starting point, uniformly on its orbit. The dimension of this space is at most $(2n^2+1)^{2k}$, and its reproducing kernel diagonal is constant by translation invariance, hence equal to its dimension. The sup norm is bounded by the square root of that dimension times the Haar second norm. As $nR_n^2=n^{\theta/2}$ by substitution of the rigidity radius and $k\log n=O(d_*)=o(J)$ (the first equality in asymptotic notation is the angular degree budget; the second follows because the capped-degree exponent is strictly below the truncation exponent), this proves \eqref{auxa:tailspec}. These arguments also justify pointwise conditional expectations for $L^2$ functions using their Gaussian integral versions.

\smalltitle{Removing the exceptional intermediate spectra.}
By \eqref{auxa:intermediate}, $\E_* F_{\le J}(Y_4)$ differs from $\E_QF$ by at most $\chi_D+e^{-b_0d_*}$. It remains to remove $\mathcal{H}^c$ in this expression. For $j\le j_0=\lfloor c_4d_*\rfloor$ (the inequality selects the low-chaos leakage range; the equality defines its cutoff as a small fraction of the capped degree), the second moment of $f_j(Y_2)$ under $\E_*$ is at most $3\cdot 3^j$ by \eqref{auxa:intermediate} on its square and hypercontractivity. Reduce $c$ in the allowed path count so $2k$ is admissible. Cauchy--Schwarz and Lemma~\ref{auxa:rig} give a total leakage at most $e^{-c_5d_*}$ for small $c_4$. For $j_0<j\le J$ we use
\[
         \E_*|f_j(Y_2)|\le n^{C(k+1)}\exp(C\sqrt j\log(2j)).
\]
This is exactly the proof of \eqref{auxa:evalglobal}: its nonnegative polynomial majorants are products of traces, of degree at most $2j$, so \eqref{auxa:intermediate} bounds their expectations by three times their null $L^2$ norms. Multiplication by $\alpha^{2j}$ from the last two noise steps makes their sum at most $e^{-c_6d_*}$ after the same choice of a small path constant and a large lower bound on $d_*/\log n$ as before. This proves
\[
  \left|\E_*[\one_{\mathcal{H}^c}\,T_\alpha^2 F_{\le J}(Y_2)]\right|
                 \le e^{-c_7 d_*}.
\]
The inequality sums the low-chaos leakage, bounded by Cauchy--Schwarz and rigidity, and the remaining leakage, bounded by the polynomial majorants and geometric smoothing factors.

Combine it with \eqref{auxa:tailspec} on $\mathcal{H}$ to obtain \eqref{auxa:angularineq} for the allowed polynomials.

\subsection{Identifying the extension with the smoothed law}\label{auxa:actual-law}
The preceding estimate gives a bounded functional on the allowed polynomial subspace. To use spectral indicators and projectors, we must identify its extension with integration against the actual matrix law. The last two independent Gaussian increments provide this identification.

Fix the dimension for this argument. Let $q_n=n(n+1)/2$ be the dimension of the real symmetric matrix space. Use orthonormal coordinates for its Frobenius inner product and multiply each coordinate by $\sqrt{n/2}$; under $Q$ these are independent standard Gaussians. Put $s_{\rm last}=\alpha^2$, the correlation of the last two increments. For a fixed intermediate matrix $X$, let $x$ denote its coordinate vector in this normalization, and let $k_x$ be the density, relative to standard Gaussian measure, of the final conditional law. Its mean is $s_{\rm last}x$ and its covariance is $(1-s_{\rm last}^2)I$. Completing the square gives
\begin{equation}\label{auxa:kernelL2}
 \|k_x\|_{L^2(Q)}^2
 =(1-s_{\rm last}^4)^{-q_n/2}
   \exp\!\left(\frac{s_{\rm last}^2\|x\|^2}{1+s_{\rm last}^2}\right),
 \qquad \|x\|^2=(n/2)\|X\|_{\F}^2.
\end{equation}
The first equality integrates the squared conditional density divided by the null density: the resulting quadratic coefficient is $(1+s_{\rm last}^2)/(2(1-s_{\rm last}^2))$. The second equality is the chosen coordinate scaling. Both factors in the first expression are finite because the fixed correlation is strictly below one.

On $\mathcal H$, the matrix $Y_2$ lies in the bounded Frobenius ball specified by Lemma~\ref{auxa:rig}. Thus the right side of \eqref{auxa:kernelL2} has a finite bound depending on the dimension and the fixed correlation, uniformly over that event. The event $\mathcal E$ is measurable before the last two independent increments. Its final subprobability law is consequently the mixture of the kernels $k_x$ with mixing measure given by $\one_{\mathcal E}$ and $Y_2$. The triangle inequality for the integral in $L^2(Q)$ shows that this law has an $L^2(Q)$ density. Integration against it is continuous on $L^2(Q)$. This auxiliary bound need not be uniform in dimension: it identifies the measure and is not used to estimate the comparison error.

For $F\in\mathcal A_k$, choose allowed polynomials converging to $F$ in $L^2(Q)$. Their actual subprobability expectations converge by this continuity, and their null expectations converge by Cauchy--Schwarz. Passing to the limit in the uniform polynomial inequality gives \eqref{auxa:angularineq} with its original constants and event. Different representatives of the same $L^2(Q)$ class have the same actual expectation because the subprobability law is absolutely continuous with respect to $Q$. The full smoothed law is also absolutely continuous, being a mixture of nonsingular Gaussian laws. Repeated eigenvalues therefore have probability zero. The spectral indicators and projector products described at the start of this appendix are legitimate tests. This proves Theorem~\ref{auxa:angular}.

\section{Nearly quadratic sample size for exact degree four}\label{auxs:sec:exact}
In this appendix, $H$ denotes the Gaussian $n$-by-$p$ matrix, $h_u$ its row indexed by $u$, and $v$ a formal vector with $p$ coordinates. The row index ranges over the constraints and coordinate indices range over the auxiliary dimension.

We now sharpen the construction at degree four. Here it matters that the two-point law in the planted direction satisfies the equations exactly. The next statement concerns exact feasibility over the reals. It also supplies a low-degree polynomial test for the exceptional event.

\begin{thm}[Degree-four planted affine planes]\label{auxs:sharp}
There is an absolute $A_0$ such that if $p\le n\le p^2/(\log n)^{A_0}$, then for an $n$-by-$p$ independent standard Gaussian matrix $H$, with probability $1-o(1)$ there is a degree-four pseudoexpectation satisfying
\begin{equation}\label{auxs:papexact}
      v_i^2=1/p\quad(1\le i\le p),\qquad
                     (h_u v)^2=1\quad(1\le u\le n)
\end{equation}
These are the scaled Boolean constraints for all coefficients and the affine-plane constraints for all rows, respectively.
The proof constructs moments satisfying both families with every stated multiplier.

Both equation families hold with all multipliers of degree at most two. In fact there is a nonnegative polynomial of degree $O(\log n/\log\log n)$ and null $L^2$ norm at most $n^{-5}$ whose value at most one suffices for this conclusion. For a fixed positive exponent $\beta$, if $n\le p^{2-\beta}$ (this stricter sample bound supplies a fixed power saving in the graph estimates) for fixed $\beta>0$, the degree can be $O_\beta(1)$.
\end{thm}

The power two is optimal for these equations. Already the first moments of the quadratic constraints give $n$ affine equations in $\binom p2$ free second moments. For $n>\binom p2$ they are inconsistent almost surely. Indeed the constant and pair coefficient functions of a Gaussian row are linearly independent polynomials, so some square evaluation determinant of order $1+\binom p2$ is a nonzero polynomial. In contrast the true Boolean system is almost surely infeasible even before reaching this scale, by finiteness and continuity.

The key is to center the pair block \emph{before} estimating it. This cancels all the large terms whose two sides live in separate components. The only order-one correction is then the Gram matrix of the constraints, with a minus sign. We prove that the linear correction equations are well-conditioned after accounting for the identities obtained by exchanging two constraints.

\subsection{Calibration and the pattern estimate used below}\label{auxs:setup}
We supply the preliminary estimates needed for exact support. They concern only moments through degree four; no growing-degree feasibility theorem is used. Throughout this appendix $H$ has independent standard Gaussian entries, $h_u$ denotes row $u$, and $v$ is a formal vector with $p$ coordinates. We work in the quotient by the equations $v_i^2=1/p$, which impose the scaled-sign convention. For a subset $I$ of the coordinate set, write $v_I$ for the corresponding squarefree monomial.

For two such subsets $I,J$,
\[
 v_Iv_J=p^{-|I\cap J|}v_{I\triangle J}.
\]
The equality reduces each repeated coordinate by its scaled-sign equation.

Let $\He_j$ denote the probabilists' Hermite polynomial of nonnegative integer degree $j$. Let $T$ be a nonnegative integer truncation. For a nonnegative integer matrix $\xi$ of the same shape as $H$, let $|\xi|$ be the sum of its entries, $\partial\xi$ the set of columns of odd sum, $d_u$ its row sums, and $\xi!$ the product of its entry factorials. Define
\begin{equation}\label{auxs:pseudocal}
 L_T(v_I)=p^{-|I|/2}
 \sum_{\substack{|\xi|\le T,\ \partial\xi=I\\ d_u\ \mathrm{even\ for\ all}\ u}}
 \frac{\prod_u\He_{d_u}(1)}{p^{|\xi|/2}\xi!}
                   \prod_{u,i}\He_{\xi_{ui}}(H_{ui}).
\end{equation}
The equality defines the candidate moments. The degree inequality truncates the original Hermite degree, and the boundary equality retains the parity pattern of the requested monomial. The last restriction keeps only even row sums, since the planted signs kill odd row degrees. Its nonzero row sums are at least four because $\He_2(1)=0$, by the explicit second Hermite polynomial. Odd moments in $v$ vanish.

For calibration, choose $v$ uniformly from the scaled sign cube. Conditional on this unit vector, draw independent Gaussian rows whose component in direction $v$ is replaced by an independent uniform sign. Call this the planted law of $(H,v)$. For a formal real vector $t$ of length $p$, the Hermite generating function of one row is
\[
 \exp(-\langle t,v\rangle^2/2)\cosh(\langle t,v\rangle).
\]
The expression follows by separating the Gaussian orthogonal component and the sign component along $v$. Coefficient comparison and averaging the coordinate signs give precisely \eqref{auxs:pseudocal} as the Gaussian Hermite moment coefficients weighted by $v_I$. Thus, for a polynomial $b$ in the entries of $H$,
\[
 \E_H[b(H)L_T(v_I)]=\E_{\rm planted}[b(H)v_I]
                   \qquad(\deg b\le T).
\]
The equality follows from orthogonality of the independent Gaussian Hermite basis and matching its coefficients. The degree guard specifies the range retained by truncation. Define $g_u(v)=(h_uv)^2-1$, naming the row-constraint polynomial. Since it vanishes under the planted law, each polynomial residual $L_T(g_uv_I)$ is orthogonal to all entry polynomials of degree at most two less than $T$.

For a positive integer $e$ and a real moment order $q$ at least two, let $F_I^{(e)}$ be the original-degree-$e$ part of the sign-scaled moment $p^{|I|/2}L_T(v_I)$, for squarefree sets with at most four elements. Then
\begin{equation}\label{auxs:entrybound}
 \|F_I^{(e)}\|_{L^q}\le(C(e+q))^{Ce}(n/p^2)^{e/8}.
\end{equation}
The inequality follows from Hermite orthogonality, label counting and Gaussian hypercontractivity as follows. A term has at most one row for each four units of degree. Each nonboundary column consumes at least two units, so at most half the degree columns are free. There are at most $(Ce)^{Ce}$ equality and degree patterns. For each pattern, the squared Hermite norm is bounded by this factor times the number of labelings and the squared coefficient. The labelings contribute at most $n^{e/4}p^{e/2}$, while the squared normalization contributes $p^{-e}$. Taking a square root yields the displayed dimension factor. The factorials and Hermite coefficients are absorbed by the pattern factor. Gaussian hypercontractivity costs at most $(q-1)^{e/2}$ and gives the claimed moment bound.

\begin{lem}[Gaussian pattern bound]\label{auxs:web}
Consider a matrix given by a fixed finite bipartite index pattern. Row-type vertices take labels among the $n$ Gaussian rows and coordinate-type vertices among the $p$ coordinates. We call these vertices circles and squares, respectively, to distinguish their label types. Each edge has positive integer weight and contributes the Hermite polynomial of that weight in the corresponding Gaussian entry. There is at most one edge per pair of vertices. Labels within each type are distinct. Left and right boundary labels determine the matrix indices; other labels are summed. Let $e$ be the total edge weight and suppose each boundary has at most four labels. For each assignment of whole edges to the left or right side, place a vertex label on every side containing one of its incident edges, and also on each side where it is a prescribed boundary label. A vertex seen on one side contributes the square root of its range size, a vertex seen on both contributes one, and a vertex seen on neither contributes its full range size. The operator norm in $L^q$, for real moment orders at least two, is at most the largest product of these contributions times
\[
                 (C(e+q+\log n))^{Ce}.
\]
This is the probabilistic and counting factor in the estimate; the dimension dependence is precisely the vertex product just specified. In a product with parallel edges first expand each such product by the Hermite multiplication formula. Recompute the visible and invisible vertices separately for each resulting pattern, deleting edges of weight zero. The estimate applies to these individual summands.
\end{lem}
\begin{proof}
First sum out every isolated vertex off the boundary. By injectivity its number of possible labels, given the other labels, is constant and at most its range size. If no edge remains, the matrix has entries bounded by this product on compatible boundary labels. The square root of the product of the largest row and column sums gives the asserted bound, including for the empty pattern. Otherwise color the row and coordinate labels independently into as many classes as there are remaining vertices of the corresponding type, and require each vertex to use its own prescribed class. Averaging over colors and dividing by the success probability recovers the original injective sum, at a cost bounded by a fixed power of $Ce$ for each edge. Different weighted edges now use disjoint independent families of centered Gaussian Hermite variables. For the products used below the number of equality and contraction patterns, and the sizes of the Hermite multiplication coefficients, are bounded by $(Ce)^{Ce}$ in the original total weight by counting pairings.

Expose one family at a time in a matrix sum. Symmetrize by an independent copy and condition on the absolute differences. For an edge of weight $b$ and a family of $N$ entries, the maximum has $L^q$ norm at most $(C(b+q+\log(2N)))^{Cb}$. Indeed, use the scalar Gaussian moment bound for the Hermite polynomial at order $q+\log(2N)$ and sum those moments over the family. Taking the corresponding root costs a factor at most $\exp(1)$ from the family size. The remaining signs are bounded by the rectangular matrix Khintchine inequality, or by Gaussian comparison followed by the rectangular Gaussian series inequality~\cite{tropp}. The two resulting square functions are the horizontal and vertical concatenations of the coefficient matrices. Their matrix dimensions are at most a fixed power of the ambient dimension for each edge, so their logarithms are absorbed by the displayed factor.

Iterate conditional on all other independent families. This produces the maximum over assignments of whole edges to the two sides. In the remaining deterministic matrix, colors distinguish all visible labels. Shared labels force a direct sum; labels on just one side count the all-ones rectangle on the opposite side; invisible labels are summed in every entry. The geometric mean of the maximum row and column sums is at most the stated vertex product because the color restrictions can only decrease the available ranges. There are at most exponentially many choices in the total degree, also absorbed by the displayed factor. Boundary identifications and products of two patterns are handled by listing their equality patterns and applying the same argument. This proves the estimate used in the centered-matrix and correction calculations below.
\end{proof}

\subsection{The centered pair matrix}
Use signs $s_i=\sqrt p\,v_i$ and $z_{ij}=s_i s_j$ for $i<j$ (this counts each unordered pair once and excludes the fixed diagonal). In this section $z$ denotes the vector of these pairs. Let $c$ denote the vector of constant row coefficients and let $Q_1$ denote the pair-coefficient matrix. Write the normalized row equations as
\[
        ( (h_uv)^2-1)/\sqrt2=c_u+(Q_1 z)_u,\quad
 c_u=\frac{\|h_u\|^2/p-1}{\sqrt2},\qquad
 (Q_1)_{u,ij}=\frac{\sqrt2}p H_{ui}H_{uj}.
\]
The first equality separates the constant and pair terms of the normalized row constraint. The second defines its centered constant coefficient. The third defines its pair-coefficient matrix.

Fix a sufficiently large positive constant $C_0$. Let $T=\lceil C_0\log n/\log\log n\rceil$. Denote by $F_I$ the unnormalized values $p^{|I|/2}L_T(v_I)$ of \eqref{auxs:pseudocal}, and by $F^{(e)}_I$ the terms with original weight $e$. Write $F_0=F_{\varnothing}$, $f=(F_I)_{|I|=2}$, $G=(F_{I\triangle J})_{|I|=|J|=2}$ and $B_1=(F_{\{i\}\triangle\{j\}})_{i,j}$. Odd moments vanish. Define
\begin{equation}\label{auxs:cent}
              C_2=F_0 G-ff^\top,\qquad
                E_2=C_2-I+Q_1^\top Q_1 .
\end{equation}
The first equality defines the centered even moment block. The second isolates its correction from the identity minus the constraint Gram matrix; the centering cancellation is analyzed next.

All matrix estimates in this section are in the independent Gaussian model. Put $\eta=(\log n)^{-10}$ and take $A_0$ large enough for the inequalities below.

\begin{lem}[Cancellation after centering]\label{auxs:centerlemma}
For every $1\le e\le T$, the parts of $B_1-I$ and $E_2$ of total original weight $e$ have operator norm in $L^q$ at most $\eta^e$ for $2\le q\le C\log n$ (the lower moment order covers the second-moment norm; the upper order suffices for the logarithmic failure tests), for any fixed $C$ and large enough $n$. Count $Q_1^\top Q_1$ at weight four. The tail of $E_2$ of weights $>T$ has Frobenius norm in $L^4$ at most $n^{-100}$ for large enough $C_0$.
\end{lem}
\begin{proof}
For individual entries, the counting proof of \eqref{auxs:entrybound} gives, also for the sign scaling,
\begin{equation}\label{auxs:entrysharp}
 \|F_I^{(e)}\|_q\le (C(e+q))^{Ce}(n/p^2)^{e/8}\le\eta^e \qquad(e>0).
\end{equation}
The first inequality is Hermite orthogonality and the row-and-column labeling count, followed by hypercontractivity. The second uses the logarithmic sample-size reserve to absorb the combinatorial factors. The final restriction excludes the deterministic layer.

Consequently the tail assertion follows by multiplying entry bounds, using H\"older and counting at most $p^4$ entries. The truncation leaves every pair of weights with sum at most $T$, which is needed for cancellation.

For a term of $F_0G$ color the edges contributing to $G$ red and the others blue. For a term of $ff^\top$ use red for $I$ and blue for $J$. A row may have both colors. At a square the red and blue degrees modulo two are respectively the flags of $I\triangle J$ and the empty set in the first product, and of $I$ and $J$ in the second. Include the left and right boundary stubs in the underlying uncolored graph, counting two stubs at a common label. Every vertex has even total degree including its stubs. If no connected component meets both boundaries, interchange the colors in all components meeting the right boundary. This is a weight- and coefficient-preserving bijection between the two products, including the factorials, and the terms cancel. The two colors still obey the cutoff since their total weight is at most $T$.

Consider the remaining patterns, combining equal edges of the two colors by the Hermite product rule. Use the edge splitting bound proved in Lemma~\ref{auxs:web}. For clarity, assign a number $w$ to a square according to whether its surviving edge labels and boundary stubs occur on both sides, one side, or neither. The respective numbers are $0,1,2$. Use the same numbers $w$ for a row, with no boundary stubs. If $\nu=\log_p n$, the squared norm cost before the common coefficient $p^{-e}$ is $p^{\sum_{\rm squares} w+\nu\sum_{\rm rows} w}$ up to $(C(e+q+\log n))^{Ce}$. That factor includes all patterns, product coefficients and block sizes here. The derivation uses only injective labeling and independence after coloring, so it applies directly after contraction.

Let $d$ be original incident edge weight before combining colors and $b$ the number of boundary stubs at a square. Give a square the score $(d+b)/2-w$ and a row the score $d/2-2w$. All scores are nonnegative integers. For a row this uses $d\ge4$ (because each visible row has even degree and its degree-two coefficient vanishes) if visible and $d\ge8$ if it disappears, because a vanished row needed both colors. For an invisible square without stubs, if it occurs then both colors are present and both degrees are even, so $d\ge4$ because each of the two colors contributes at least two incidences at an invisible square. A square visible on just one side has $d+b\ge2$ by parity after including the boundary stubs. Include isolated common boundary squares with their two stubs. The squared norm including the coefficient thus has exponent in base $p$ equal to
\begin{equation}\label{auxs:score}
        \frac{|I|+|J|}{2}-\sum\text{scores}
                       -(2-\nu)\sum_{\rm rows} w .
\end{equation}

We show that the scores total at least two for $C_2$. A row split between sides or a visible row with both colors already contributes at least two. Otherwise every visible row has a single color, lies wholly on one side and has lost no edge. A square incident to an invisible row has both colors originally. If visible it has $d+b\ge4$ by the two color parities, so it contributes at least one, and at least two if visible on both sides. Any path passing through an invisible row from the left to the right must enter and leave the invisible region through such squares. More explicitly, contract each connected component of the subgraph on invisible vertices. Its neighbors are visible squares since visible rows lost no edges. Connecting the two sides through it costs at least two, either on two different neighbors or on one visible on both sides.

If the total were less than two, a connection could therefore only pass through a single square visible on both sides of score one. This square has $d+b=2$ and has no invisible neighbor. Each component contains an even number of stubs, and with two on each side a mixed component forces both left stubs to belong to mixed components. There must be two edge-disjoint left-to-right paths, counting the external stubs as edges. Indeed one can take a simple such path, delete it, and then the remaining two stubs must still be connected by evenness. Both paths cannot use that single degree-two square. This proves the score claim. For $B_1$ there is one stub on each side, so they are connected by evenness and the same argument gives total score at least one, with no second color needed.

It remains to quantify the saving when the first two terms of \eqref{auxs:score} cancel. Write $s$ for the sum of scores and $w_R$ for the sum of the row costs. We have $e/2\le s+2w_R$ by summing the row and square charges. When $s$ exceeds the required score $s_*=1$ or $2$, the saving $s-s_*+(2-\nu)w_R$ is at least $(2-\nu)e/12$ since $1\le\nu\le2$ (the lower bound follows from the auxiliary dimension being at most the number of rows; the upper bound follows from the at-most-quadratic sample range) and $s-s_*\ge s/3$ because the integer score exceeds the required score, which is at most two. When $s=s_*$ and $w_R\ge1$ the same bound follows from $e/2\le2+2w_R$ by the preceding total-charge bound and the fact that the required score is at most two. When $w_R=0$ and $s=s_*$ there can be only one row of weight four in the pair calculation, and this case is impossible for $B_1$. The mixed pattern then has four distinct boundary leaves. Indeed each square has zero score, and no edges have vanished. A common boundary square would itself have positive score. The unique row must belong to the $G$ factor and its coefficient is $\He_4(1)=-2$ by the explicit fourth Hermite polynomial. Its contribution on disjoint pairs is exactly $-Q_1^\top Q_1$ on those entries, removed in $E_2$. For rigor one may remove the entire four-distinct-leaf pattern before splitting. The restriction of $Q_1^\top Q_1$ to overlapping pairs has norm at most
\[
         4p^{-2}\max_{ui}|H_{ui}|^2\|H\|_{\op}^2
                       +\max_I (Q_1^\top Q_1)_{II}.
\]
Sum over the shared coordinate and use its two incidences per pair, then correct the double-counted diagonal. This bound is $O(n(\log n)^2/p^2)$ in the required moments by Gaussian tails and the sphere net bound. These estimates, with $p^{-(2-\nu)e/12}=(n/p^2)^{e/12}$ (by the definition of the effective exponent) in squared norm for the other terms, absorb every $(C(e+q+\log n))^{Ce}$ factor by taking $A_0$ large. This proves the lemma.
\end{proof}

\subsection{Solving the correction equations}
Let $d_2=\binom p2$ and index rows of matrices $F\in\R^{n\times d_2}$ by $u$. Define the linear map $\mathcal{T}$ to the degree-four squarefree coefficients by
\[
     \mathcal{T}(F)=\left[\sum_u (Q_1 z)_u (F z)_u\right]_{\text{squarefree degree }4}.
\]
The equality defines the correction map by retaining only coefficients on four distinct variables. Its coefficient-space inner product determines the adjoint used below.

Use Euclidean coefficient norms and let
$\mathcal{S}=\{F:FQ_1^\top\text{ is symmetric}\}$.
\begin{lem}\label{auxs:repair}
Except where a nonnegative polynomial of degree $O(\log n/\log\log n)$ and null $L^2$ norm at most $n^{-10}$ exceeds one,
\[
 \|Q_1Q_1^\top-I\|_{\op}\le1/10,\qquad
          \|\mathcal{T}(F)\|_2^2\ge \tfrac12\|F\|_{\F}^2
                  \quad(F\in\mathcal{S}).
\]
The first inequality is the constraint-Gram concentration bound. The second is the deterministic coercivity bound on the specified subspace, proved by the symmetrization calculation below.

Furthermore $\operatorname{range}(\mathcal{T}^*)=\mathcal{S}$ because the kernel of the correction map consists exactly of the skew coefficient directions, and the finite-dimensional adjoint range is its orthogonal complement and every $R\in\mathcal{S}$ has a preimage under $\mathcal{T}^*$ of norm at most $\sqrt2\|R\|_{\F}$.
\end{lem}
\begin{proof}
We first give the estimates on $H$ and their polynomial tests. For a column index $l$, let $\mathcal{K}_l$ denote the matrix defined in the next display, with row and column indices each consisting of a row index and an auxiliary coordinate. In addition to the Gram bound in the statement use
\begin{align*}
 &\max_{ui}|H_{ui}|\le(\log n)^2,\quad
   \|H\|_{\op}\le \sqrt n(\log n)^2,\quad
          \max_u\|h_u\|^2\le2p,\\
 &\max_l \|\mathcal{K}_l\|_{\op}\le 1/100,\qquad
 (\mathcal{K}_l)_{(u,k),(v,j)}
       =p^{-2}\one_{u\ne v}\one_{j,k,l\ {\rm distinct}}
               \sum_{i\notin\{j,k,l\}} H_{ui}H_{uj}H_{vi}H_{vk}.
\end{align*}
The coordinate bound follows from Gaussian tails. The matrix-norm bound follows from the Gaussian norm estimate. The row-norm bound follows from chi-square concentration. The auxiliary matrix bound follows from the graph-splitting estimate described next. The equality defines the auxiliary matrix. The first indicator removes coinciding rows.

For the Gram bound, its diagonal entries are $p^{-2}((\sum_i H_{ui}^2)^2-\sum_i H_{ui}^4)$ and concentrate around one by the chi-square tail and Gaussian maxima. Its off-diagonal is the four-edge pattern on two distinct rows and two distinct squares, with the two rows on opposite boundaries. In the splitting estimate, if both rows stay on their respective sides the squared cost is $n^2$. If one splits, the cost is at most $np^2$, and if both split at most $p^2$. For $\mathcal{K}_l$ the row vertices $u,v$ have prescribed left and right sides, squares $k,j$ have prescribed left and right sides, and $i$ is internal. Both unsplit rows force all squares to occur on both sides. With just one split row at least one external square occurs on both sides. With both split all three squares together cost at most $p^3$ in squared norm. Thus for either matrix the $L^q$ norm of the operator norm of the indicated pattern is at most
\[
       (C(q+\log n))^C p^{-2}
           (n+\sqrt n\,p+p^{3/2})
\]
for $2\le q\le C'\log n$ (the lower order includes the second moment; the upper order covers the logarithmic trace tests), by the splitting estimate in Lemma~\ref{auxs:web}. Excluding column $l$ simply reduces the label set. This bound is at most $(\log n)^{-10}$ for large $A_0$. The same small bound holds for the scalar Gram diagonal errors and $\|h_u\|^2/p-1$ by chi-square concentration.

To test each bound for a polynomial matrix $M_0$ at threshold $b_1$, take $\tr[(M_0M_0^\top/b_1^2)^q]$ with $q=\lceil C_1\log n/\log\log n\rceil$, and use the scalar counterpart for entries. For the Gram deviation one may use its diagonal and off-diagonal separately at threshold $1/20$. For the row norms use the centered squared norms. Standard scalar Gaussian and net bounds give $L^{4q}$ norms at most $C\sqrt{\log n}$ for individual entries and $C\sqrt n$ for $\|H\|_{\op}$. Thus each ratio has $L^{4q}$ norm at most $(\log n)^{-1}$ for large $n$. The dimension losses and the number of tests are polynomial in $n$, so summing gives the asserted degree and second norm by choosing $C_1$ large.

\smalltitle{Identify the correction map on its admissible subspace.} The probabilistic work is complete at this point. The remaining argument is deterministic under the displayed bounds; in particular, it must respect the linear dependencies caused by commuting the constraints. Put $a_{u,ij}=H_{ui}H_{uj}/p$ for ordered $i\ne j$ (this excludes diagonal coefficients fixed by the Boolean equations), and write $b_{u,kl}=F_{u,\{k,l\}}/\sqrt2$ for ordered $k\ne l$ (this again excludes diagonal pair coordinates), taking both diagonals zero. Set
\[
            W_{ijkl}=\sum_u a_{u,ij} b_{u,kl}.
\]
This equality defines the ordered four-index array used to express the correction map and its symmetrization.

In this notation $Q_1 z$ and $Fz$ use the ordered arrays divided by $\sqrt2$. For pairwise distinct indices, the coefficient in $\mathcal{T}$ is twelve times the average of $W$ over the 24 permutations. Orthogonal symmetrization, using symmetry within each pair, gives the exact formula
\begin{equation}\label{auxs:six}
 \|\mathcal{T}(F)\|^2=
   \sum_{i,j,k,l\ {\rm distinct}}
       \left(W_{ijkl}^2+W_{ijkl}W_{klij}
                              +4W_{ijkl}W_{ikjl}\right).
\end{equation}
The equality follows by orthogonal symmetrization over the four distinct indices. Symmetry within each pair leaves the identity pairing, the interchange of the two pairs, and four cross pairings.

Without the distinctness requirement the first sum is at least $0.9\|F\|_{\F}^2$ by the Gram bound. The second is $\tr((FQ_1^\top)^2)\ge0$ (because the matrix being squared is symmetric on the specified subspace) on $\mathcal{S}$. Restoring distinctness changes each of these two sums by $o(1)\|F\|_{\F}^2$. For instance the squared mass with $i=k$ is at most
\[
      p^{-2}\|H\|_{\op}^2\max_{ui}|H_{ui}|^2
                            \sum_{u,i,l} b_{u,il}^2,
\]
by applying $H^\top\operatorname{diag}(H_{\cdot i})$ for each fixed $i,l$ and omitting any diagonal outputs. This is $o(1)\|F\|_{\F}^2$. Use the other three identifications and Cauchy--Schwarz for the exchanged term.

For the last sum before its factor four, terms with $u\ne v$ give quadratic forms of $\mathcal{K}_l$ on $(b_{u,kl})_{u,k}$, so they are bounded below by $-\|F\|_{\F}^2/100$. The terms with $u=v$ give
\[
 \frac1{p^2}\sum_{u,i,l:\ i\ne l} H_{ui}^2
 \left[\left(\sum_{j\ne i,l}H_{uj} b_{u,jl}\right)^2
                      -\sum_{j\ne i,l} H_{uj}^2 b_{u,jl}^2\right].
\]
The outer sum excludes the first and last indices from coinciding. The inner square excludes the two fixed indices from the remaining pair. The subtracted diagonal sum has the same restriction, so the expression counts precisely distinct middle indices.

The negative part is at most $2p^{-1}\max_{ui}|H_{ui}|^2\|F\|_{\F}^2$ in absolute value. Formula \eqref{auxs:six} proves the lower bound. Finally, with $K$ ranging over skew-symmetric matrices, $\mathcal{S}^\perp$ consists of $KQ_1$, by the adjoint of the skew-part map. For these inputs $\mathcal{T}$ vanishes as the two constraints commute. Thus its kernel equals $\mathcal{S}^\perp$, and the preimage claim follows by singular values.
\end{proof}

\subsection{Completing the proof of Theorem~\ref{auxs:sharp}}
Here are details of a single polynomial failure test. In addition to the test of Lemma~\ref{auxs:repair}, use the sum of the following terms. For each positive weight $e\le T$ (this includes all retained original-weight layers) take the layers of $B_1-I$, $E_2$ and $F_0-1$. Fix a sufficiently large positive constant $C_2'$. For each such matrix or scalar $R_e$, choose the positive integer trace power $q_e$ by
\[
 q_e=\left\lceil\frac{C_2'\log n}{e\log\log n}\right\rceil.
\]
The equality makes the trace power inversely proportional to its original weight, keeping total polynomial degree within the stated bound.

Include the test
\[
 (100T)^{2q_e}\tr[(R_eR_e^\top)^{q_e}].
\]
\par

Here use the scalar interpretation in dimension one. Each $L^2$ norm is at most $p^2(100T\eta^e)^{2q_e}$ by Lemma~\ref{auxs:centerlemma} and \eqref{auxs:entrysharp}. Next include $n^{40}$ times the sum of the squares of all entries in the weight tail of $E_2$, and all residuals
\[
                cF_0+Q_1 f,\qquad c f^\top+ Q_1 G .
\]
The residuals have $L^4$ norm at most $n^{-100}$ entrywise for sufficiently large $C_0$. Indeed the calibration identity makes every residual orthogonal to degree $\le T-2$. Only layers of weights at least $T-3$ can survive this projection. Apply \eqref{auxs:entrysharp} to these layers in $L^4$, use Cauchy--Schwarz for the quadratic multipliers in $L^2$, then project and use hypercontractivity at degree $T+2$ to get $L^4$. The loss $n^{O(1)}3^{(T+2)/2}$ is absorbed. All terms together have the claimed norm for large fixed constants and degree $O(T+\max e q_e)=O(\log n/\log\log n)$ by the chosen truncation and the weight-adjusted trace powers.

\smalltitle{Correct second moments before fourth moments.} Suppose the test is at most one. Then $|F_0-1|\le1/100$ (because the accepted scalar layer tests bound the total normalization error), $\|B_1-I\|_{\op}\le1/100$ (because the accepted matrix layer tests bound the total linear-block error), $\|E_2\|_{\op}\le1/50$ by summing the retained-layer errors and the controlled tail, and both residuals have Frobenius norm at most $n^{-20}$. Keep $F_0$ fixed. Correct $f$ to $\bar{f}$ to solve $Q_1\bar{f}=-cF_0$. The correction has norm at most $2n^{-20}$ by the Gram bound. Use these corrected pair entries to update all overlapping entries of $G$, obtaining $G'$. The Frobenius change is at most $2p^2 n^{-20}$. Now
\[
                  R=-c\bar{f}^\top-Q_1 G'
\]
This equality defines the residual after correcting second moments and their overlapping pair entries. Only fourth moments on four distinct indices remain available to remove it.

The residual has norm at most $n^{-15}$ by the row norm bounds, and $RQ_1^\top=F_0 cc^\top-Q_1G'Q_1^\top$ (by substituting the residual definition and the corrected constant-multiplier equation) is symmetric. By Lemma~\ref{auxs:repair} take a four-set vector of norm at most $\sqrt2 n^{-15}$ whose image by $\mathcal{T}^*$ is $R$. Add this vector to the four-set moments. By the definition of $\mathcal{T}$ this changes $Q_1G'$ by exactly $R$, without changing any overlapping entries. Write $\bar{G}$ for the resulting matrix. All changes to either moment block have Frobenius norm at most $n^{-10}$.

\smalltitle{Use exact annihilation to preserve positivity.} The corrected centered matrix $\bar{C}=F_0\bar{G}-\bar{f}\bar{f}^\top$ annihilates $Q_1^\top$ by the two exact equations. It is within $1/10$ of $I-Q_1^\top Q_1$ in operator norm. Indeed the corrected first block remains close to $I$, and $\|f\|\le 2p$ (by the entry bounds inherited from the linear moment block) already follows from the entries of $B_1$. On $\ker Q_1$ this proves strict positivity. On the orthogonal complement $\bar{C}$ vanishes. Completing the square at the positive constant block $F_0$ now proves positivity of the even moment block, and the odd block stays positive by the bound on $B_1$. Divide all moments by $F_0$. Products in the sign quotient give the equations for $s_i^2=1$ (these are the unit-scaled Boolean equations encoded by the repeated-index moments), the residuals give all even multipliers through degree two for the row equations, and odd multipliers vanish by parity. This proves \eqref{auxs:papexact}.

When $n\le p^{2-\beta}$, the powers of $\log n$ in all pattern losses can be absorbed into $p^{\beta e/100}$ for fixed weights. Thus, for a positive absolute scalar $\zeta$, one can replace $\eta$ in the two layer estimates by $p^{-\zeta\beta}$ and take $T,q_e$ sufficiently large constants depending only on $\beta$. In the proof of Lemma~\ref{auxs:repair} use fixed trace powers as well, replacing the two logarithmic slack factors in the bounds on $\max|H_{ui}|$ and $\|H\|$ by $p^{\beta/100}$. All ratios then save a fixed power of $p$, and the collision errors are still $o(1)$. This proves the last assertion.

\section{Tensor norm estimates for the subspace construction}\label{app:tensor}
We return to the notation of Section~\ref{c:tensors}. Throughout this appendix the rows $v_i$ are independent uniform unit vectors in $\mathbb R^p$, and the columns $H_i$ are their symmetric cubic tensors with traces removed.

\begin{proof}[Proof of Lemma~\ref{c:random}]
For the first assertion use rectangular matrix Bernstein on the independent columns. Each column has length at most one, mean zero and covariance norm $O(p^{-3})$ by the sphere calculation. For fixed $i$ condition on $v_i$. The single contractions $H_j(v_i,\cdot,\cdot)$ have covariance norm at most $O(p^{-3})$ by the same calculation. Their squared lengths have expectation $O(1/p)$ by the explicit formula, and are at most $O((\log n)^2/p)$ simultaneously outside probability smaller than every inverse polynomial. Truncate the columns at this length before applying Bernstein. Symmetry preserves the zero means. The two variance bounds are $O(n/p^3)$ and $O(1/p)$, and $1/p\le\rho_0^2$ by the lower bound on $n$ by $p^2$. Union over $i$. For $T_{ij}$ expand $H_i$. Its leading term is $v_i^{\otimes2}\otimes H_j(v_i,\cdot,\cdot)$. The corrections are copies of $H_j$ multiplied by $O(1/p)$ and tensored with $v_i$, or $H_j(v_i,\cdot,\cdot)$ tensored with $I/(p+2)$. The Frobenius norm of this identity factor is $O(1/\sqrt p)$. The same expansion for $A_{ij}$ uses one more contraction against $v_i$ in the leading term. The correction with a trace of $H_j$ vanishes. This proves the three bounds.

For clarity we give the norm argument for the remaining assertions, including the effect of removing traces. Randomly color row labels into as many classes as there are row positions, and require the positions to use prescribed different classes. The original matrix is the expectation of this restricted matrix multiplied by a constant, since coincidences are zero. We can bound moments of its norm by Jensen. For each row index $i$, let $g_i$ be an independent centered Gaussian vector with covariance $I/p$. Within each class these Gaussian rows are independent of the other classes. First replace each spherical tensor by the orthogonal projection onto symmetric tensors with zero traces of $g_i^{\otimes3}$. Passing back to sphere vectors amounts to multiplying on the two sides by diagonal row factors $\|g_i\|^{-3}$, bounded by a constant with high probability. This replacement may be done before the coloring since each row position is an external index.

For each position write $g_i$ as the normalized sum of three independent copies and condition on this sum. The conditional expectation of the projected product of the three different copies equals $3^{-3/2}$ times the projected cube. Indeed the conditional cross-covariance terms contain a trace and vanish. Another Jensen inequality thus reduces the estimate to three independent Gaussian arrays per row position, followed by the orthogonal projection onto symmetric tensors with zero traces on its three indices. All arrays are independent across positions after the coloring.

\paragraph{A norm bound for the decoupled expressions.}
For each row position and each of its three coordinate slots, use a separate Gaussian array; all these arrays are independent. A fixed row position retains its own row label across its three factors. The coefficient tensor identifies coordinate labels exactly as prescribed by the contraction, and its external labels determine the matrix row and column spaces. Independence refers to the Gaussian arrays, not to entries that reuse a label inside one array.

Here are details of the matrix bound for this decoupled expression. Each Gaussian factor uses a row label of size $n$ and a coordinate label of size $p$. The fixed coefficient tensor pairs coordinate labels by equality, including any external coordinate indices. Without projections, draw a vertex for each row position and one for each paired coordinate, the latter of size $p$. Join them by an edge for each Gaussian factor. External indices give left and right boundary vertices. Let $m_v$ be the size at each vertex, $b$ the number of Gaussian factors, and $\mathcal D$ a vertex set meeting every path from the left boundary to the right boundary; boundary vertices may be selected. Fix positive constants $C_0,C_1$ and a real moment order $q$. The bound in $L^q$ for $2\le q\le C_0\log n$, whose lower bound permits the matrix moment inequality and whose upper bound keeps its logarithmic cost uniform, is
\begin{equation}\label{c:separator}
      (\log n)^{C_1}p^{-b/2}
          \left(\prod_v m_v\bigg/\min_{\mathcal D}
                   \prod_{v\in\mathcal D}m_v\right)^{1/2},
\end{equation}
The displayed expression bounds the $L^q$ norm of the matrix operator norm. The product in the denominator is the weighted vertex-separator cost, with weight $n$ for a row label and weight $p$ for a coordinate label. These definitions specify both the minimization and the norm being bounded. To prove it, condition on all but one array and apply the rectangular Gaussian series bound \cite[Chapter 4]{tropp}. The two square functions are the norms of horizontal and vertical concatenations of the coefficient matrices. Repeat for the remaining arrays, costing $O(\sqrt{q+\log n})$ per step, since the dimensions are polynomial. At the end each array's two indices occur on one side, and the external indices stay on their prescribed sides. A label occurring on both sides forces equality, giving a direct sum. Each label occurring on just one side contributes the square root of its range size to the norm of the corresponding all-ones rectangle. The shared labels separate the two boundaries. Row restrictions can only reduce these bounds.

The projections do not enlarge the bound beyond a constant factor. In each final concatenation, keep the three coordinate slots at each row position separate before testing their equalities. The fixed coordinate tensor is the product of equality tensors with each projected triple acting on its three slots. Symmetrizing permutes slots, giving the same network bound for every choice of the permutations. A trace correction contracts two slots with the identity and reinserts an identity in those slots, with coefficient $1/(p+2)$, up to permutations. For any flattening, if the two slots are on the same side the two operations each cost at most $\sqrt p$. On opposite sides the contraction is a partial trace of norm at most $p$ by summing the $p$ diagonal blocks, and reinserting an identity costs one. Thus each correction costs at most one after its coefficient. This argument is valid successively at each position, since the row-label equalities are independent tensor factors. Equivalently, first average over all slot permutations at each position, then apply the three trace corrections to the symmetrized tensor. This proves \eqref{c:separator} with the projections included.

\paragraph{The crossed two-row matrix.}
For assertion 2, the left boundary consists of the row label $i$ and the free coordinate $a$; the right boundary consists of $j$ and the free coordinate $b$. The two shared coordinate labels, called $c$ and $d$, each connect the two row vertices. Because the indices are crossed, the free coordinate $a$ is attached to row $j$, and $b$ is attached to row $i$. There are six Gaussian factors and four coordinate vertices in all.

A separator removing neither row must remove both shared coordinates and both free coordinates. A separator removing one row must additionally separate the other row from its opposite free coordinate. A separator removing both rows already pays for both row labels. These possibilities yield the lower bound
\[
 \min_{\mathcal D}\prod_{v\in\mathcal D}m_v
 \ge\min\{p^4,np,n^2\}=np.
\]
The inequality enumerates the three row-removal cases just described. The equality uses the parameter range: the comparison with $p^4$ follows from the upper bound on $n$ by $p^3$, and the comparison with $n^2$ follows from $n$ being at least $p$. Substituting in \eqref{c:separator} gives, apart from a fixed logarithmic factor,
\[
 p^{-3}\sqrt{\frac{n^2p^4}{np}}=\sqrt{n/p^3}=\rho_0.
\]
The first equality cancels the powers of $p$ and $n$; the second uses the definition of the fluctuation parameter. This proves assertion 2.

\paragraph{The four-row matrix.}
For assertion 3, all four row labels are external. Three Gaussian factors occur at each row, and each of the six paired coordinate labels joins a left row to a right row. If no row is removed, all six coordinates must be removed. If exactly one row is removed, at least the three coordinates on edges not incident to that row must still be removed. Removing two or more rows costs at least the product of two row sizes. Therefore
\[
 \min_{\mathcal D}\prod_{v\in\mathcal D}m_v
 \ge\min\{p^6,np^3,n^2\}=n^2.
\]
The inequality follows from the three cases. The equality uses the upper bound on $n$ by $p^3$ in both comparisons. There are twelve Gaussian factors, and \eqref{c:separator} now gives
\[
 p^{-6}\sqrt{\frac{n^4p^6}{n^2}}=n/p^3=\rho_0^2.
\]
The first equality simplifies the powers; the second uses the definition of $\rho_0$. Taking moments of a sufficiently large fixed multiple of $\log n$ and applying Markov's inequality turns these moment bounds into simultaneous high-probability bounds for the fixed collection of contractions. This completes the proof of the lemma.
\end{proof}

\section{The two Schur complements in the positivity proof}\label{app:positive}
We use the moments of Section~\ref{c:construct} and the centered block matrix of Section~\ref{sec:blockpositive}. We first bound the two diagonal blocks left after the elimination of the quadratic forms in $s$. We then factor the cross block and bound the terms with coincident row indices.

\smalltitle{The mixed block.}
The resulting mixed matrix has entries
\[
             (N_{ij})_{ab}-\frac{L_i(a,\cdot,\cdot):L_j(b,\cdot,\cdot)}{2t}.
\]
On diagonal blocks this is $\delta I+O(1/p)$ by \eqref{c:N}, since $A_{ii}=v_i v_i^\top+O(1/p)$ in operator norm, by substituting the tensor formula with its traces removed into its two-index contraction. On distinct rows it is
\[
       \frac{4\alpha^2}{2t}
         \left((A_{ij})_{ba}-\frac{2}{p}\langle H_i,H_j\rangle\delta_{ab}\right).
\]
Lemma~\ref{c:random} bounds the off-diagonal operator by $(\log n)^{O(1)}\rho_0$, including the trace subtraction via the Gram norm. Thus the mixed block dominates $(\delta/2)I$ because its fluctuation is negligible compared with the residual under the compatible choices in Section~\ref{sec:parameters}.

\smalltitle{The pair block.}
Use matrices $\mathcal A,\mathcal T,\mathcal C$ with columns $A_{ij}+A_{ji}$, $T_{ij}+T_{ji}$ and the coordinates of $C_{ij}$ in the chosen orthonormal basis of matrices with zero trace, respectively, indexed by unordered distinct pairs. The coefficient-coordinate convention preserves the Frobenius Gram matrix. Let $E$ denote the symmetric error matrix on the pair index set. Then
\begin{equation}\label{c:pair}
 (F_{ijkl})_{i<j,k<l}=\delta^2 I+
       \frac M2\left(\mathcal A^\top\mathcal A+
                                  \mathcal T^\top\mathcal T\right)+E,
          \qquad \|E\|\lesssim_{\log}(1+M)\rho_0^2 .
\end{equation}
The first index inequality chooses one orientation of each unordered row pair; the second does the same for each column pair. The matrix identity separates its two Gram contributions from the diagonal and error; the error inequality follows from the distinct-row and intersecting-pair estimates proved next. To see the identity on disjoint pairs, name the matching $(ij)(kl)$ the internal matching. The two terms in \eqref{c:F} with $e$ internal give $A_{ij}:A_{kl}+A_{ij}:A_{lk}$, exactly half the first Gram entry. Those with $f$ internal give $T_{ij}:T_{kl}+T_{ij}:T_{lk}$, half the second. The two terms with neither internal have all contractions across the partition, so Lemma~\ref{c:random} gives the stated bound for their restriction to four distinct indices.

On intersecting pairs the true entries minus $\delta^2 I$ satisfy the estimate by \eqref{c:repF}. The restrictions of the two Gram matrices to intersecting pairs have norms $\lesssim_{\log}\rho_0^2$ by the fixed-$i$ bounds of Lemma~\ref{c:random}. To justify these simultaneous norm assertions, for each $i$ compress to all pairs containing $i$ and sum the embedded compressions. Each pair occurs twice, so for a coefficient vector $w$ indexed by unordered row pairs the sum of squared restricted norms is $2\|w\|^2$. This bounds the norm of the sum by twice the largest compressed norm, and subtracting the duplicated diagonal costs at most that largest norm again. This proves \eqref{c:pair}.

The block elimination subtracts $\mathcal C^\top\mathcal C/(2t)$ from \eqref{c:pair}. Since $\mathcal C$ is a bounded scalar times $\Pi_0\mathcal A$, that term is absorbed by the first Gram. We obtain a lower bound
\begin{equation}\label{c:remaining}
           \tfrac34\delta^2 I+(M/2)\mathcal T^\top\mathcal T
\end{equation}
The first Gram term absorbs the subtraction because orthogonal projection is a contraction. The remaining identity error is at most one quarter of the positive identity term for large $n$, by the parameter choice below. This gives the displayed lower matrix bound.

\smalltitle{The cross block.}
Let $\mathcal B$ be the block coupling mixed monomials to residual pairs after the block elimination. For distinct $i,j,k$,
\[
 \mathcal B_{kb,ij}
   =\frac{C_{ik}:L_j(b,\cdot,\cdot)+C_{jk}:L_i(b,\cdot,\cdot)}{2t}.
\]
The equality is the off-diagonal block-elimination formula: the term with $C_{ij}$ in \eqref{c:D} is exactly subtracted by the product of the two couplings to quadratic forms whose matrices have zero trace. The remaining expression factors through $\mathcal T$. For a deterministic fourth-order tensor $Q$ on the subspace coordinates, define the linear map $\mathcal J$ by
\[
             (\mathcal J Q)_{kb}=\sum_{c,d,e}H_{k,cde} Q_{cdeb}.
\]
The equality defines contraction of the first three input indices against the cubic row tensor, with output indexed by a row and one coordinate. Its norm is $\lesssim_{\log}1$ by the first assertion of Lemma~\ref{c:random}. Define $c_\alpha=2(-2\alpha)^3/(2t)^2$, the coefficient obtained by multiplying the three mixed cubic factors and the two inverse quadratic covariances. The preceding cross entry equals that of $c_\alpha\mathcal J\mathcal T$. Indeed the trace subtraction vanishes on $L_j(b,\cdot,\cdot)$ and the two orientations of $A_{ik}$ have equal contraction with this symmetric matrix. The remaining product of three tensors is
\[
        \sum_{c,d,e,f}H_{k,cde} H_{i,cdf} H_{j,ebf}
\]
and its $i,j$ interchange.

This factorization extends up to an error of norm $\lesssim_{\log}\rho_0$ on coincident indices, by the forced-entry and fixed-row estimates detailed next. When the output row coincides with the first input row and the other input row is distinct, the true block is formed from $D_{iij}$ and the block-elimination subtraction $C_{ij}:L_i(b,\cdot,\cdot)/(2t)$. Both have the claimed bound by \eqref{c:repD}, Lemma~\ref{c:random} and the bounded Frobenius norm of $L_i$. The factorized block has the bound by the fixed-$i$ estimate for $T$ and the norm of $\mathcal J$. Coincidence with the second input row is symmetric. The output blocks are indexed by $k$ and each input pair belongs to just two restrictions, so summing squared norms costs at most a factor two. For every coefficient vector $w$ on the unordered row pairs and a fixed positive logarithmic exponent $C_2$, we have proved
\[
 \|\mathcal B w\|^2
     \le (\log n)^{C_2}
         \left(\|\mathcal T w\|^2+\rho_0^2\|w\|^2\right).
\]
The inequality follows by writing the cross block as its factorized part and the coincidence error, then applying the squared triangle inequality. Taking the mixed block elimination costs at most $2\|\mathcal B w\|^2/\delta$, because the mixed block dominates half of $\delta$ times the identity. This fits inside \eqref{c:remaining}. Indeed choose $J_1$ to dominate the fixed logarithms in the cross estimate, and then $3J$ larger than $J_1$ plus all the fixed logarithmic losses, so $(1+M)(\log n)^{O(1)}\rho_0^2=o(\delta^2)$ by substituting the definitions of $M$ and $\delta$ and the strict ordering of logarithmic exponents. Thus the full degree-four functional is positive on squares.

\paragraph{AI Use Statement.}
Gemini 4 Neon and ChatGPT 6.3 Astra were used to assist with the organization, exposition, literature checks, and revision of this manuscript. ChatGPT also assisted in developing and checking extensions of the supplied arguments. No claim of formal verification is made.
\bibliographystyle{alpha}
\bibliography{Random_Subspace_Certification}
\end{document}